\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage{tikz}
\usetikzlibrary{positioning,calc,decorations.pathreplacing}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\sharedtheorem{maintheorem}{Theorem}
\sharedtheorem{maincorollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{assumption}{Assumption}
\sharedtheorem{example}{Example}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\crefname{maintheorem}{Theorem}{Theorems}
\crefname{maincorollary}{Corollary}{Corollaries}
\crefname{appendix}{Appendix}{Appendices}
\crefname{assumption}{Assumption}{Assumptions}
\crefname{example}{Example}{Examples}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Cd}{\mathbb{C}^2_{\mathrm{d}}}
\newcommand{\Cr}{\mathbb{C}^2_{\mathrm{r}}}
\newcommand{\PPd}{\mathbb{P}^2_{\mathrm{d}}}
\newcommand{\PPr}{\mathbb{P}^2_{\mathrm{r}}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\tX}{\widetilde{X}}
\newcommand{\hX}{\widehat{X}}
\newcommand{\hf}{\hat{f}}
\newcommand{\hL}{\widehat{L}}
\newcommand{\tL}{\widetilde{L}}
\newcommand{\tl}{\tilde{l}}
\newcommand{\tD}{\widetilde{D}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Pic}{Pic}
\newcommand{\sg}[1]{\langle #1\rangle}
\DeclareMathOperator{\mult}{mult}
\newcommand{\gR}{\gamma_R}
\newcommand{\gD}{\gamma_D}
\newcommand{\gQ}{\gamma_Q}
\newcommand{\gtwo}{\gamma_2}

\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother

\newcommand{\OBbranch}{2.1}          %
\newcommand{\OBpairs}{2.2}           %
\newcommand{\OBrange}{2.3}           %
\newcommand{\OBrangerel}{4.6}        %
\newcommand{\OBcompactification}{2.4} %
\newcommand{\OBnormalized}{2.8}      %
\newcommand{\OBclass}{2.9}           %
\newcommand{\OBshape}{2.10}           %
\newcommand{\OBFseven}{2.11}         %
\newcommand{\OBshapeprop}{5.12}      %
\newcommand{\OBdata}{5.17}           %
\newcommand{\OBrelations}{6.1}      %
\newcommand{\OBpositive}{6.2}       %
\newcommand{\OBopen}{10}             %
\newcommand{\OBcoordinates}{8.1}    %
\newcommand{\OBdegrees}{8.2}        %
\newcommand{\OBdet}{3.1}             %
\newcommand{\OBdual}{3.2}            %
\newcommand{\OBproclaim}{3.5}        %
\newcommand{\OBcommon}{3.9}          %
\newcommand{\OBtoricstep}{4.1}       %
\newcommand{\OBminsub}{4.2}          %
\newcommand{\OBfirststage}{4.4}      %
\newcommand{\OBsecondstage}{4.5}     %
\newcommand{\OBtoric}{5.6}           %
\newcommand{\OBneighborhoods}{5.7}   %
\newcommand{\OBlocalboundary}{5.10}  %
\newcommand{\OBcanonical}{5.11}      %
\newcommand{\OBnaming}{5.20}         %
\newcommand{\OBlemY}{8.5}            %
\newcommand{\OBtwopoints}{8.7}       %
\newcommand{\OBnotation}{1.3}        %
\newcommand{\OBearlier}{1.2}         %
\newcommand{\OBsplice}{4.7}          %
\newcommand{\PEseries}{3.1}         %
\newcommand{\PEcollapse}{3.7}       %
\newcommand{\PEcontraction}{5}      %
\newcommand{\PExprime}{2}           %
\newcommand{\PEelliptic}{4.3}       %
\newcommand{\PEconditions}{4.1}     %
\newcommand{\PEplane}{5.2}          %
\newcommand{\PEcoords}{5.2}         %
\newcommand{\PEmain}{1.1}           %
\newcommand{\PEordersplane}{5.1}    %
\newcommand{\PEJ}{5.5}              %
\newcommand{\PEggv}{5.8}            %

\title{A pencil at infinity for Orevkov maps}
\author{Ryosuke Adachi}
\date{December 11, 2026}

\begin{document}

\begin{abstract}
Orevkov maps are possible counterexamples to the plane Jacobian conjecture of the kind that
Orevkov considered. A companion paper proves the relations that Orevkov stated between the
numerical data of these Keller maps. We show that the numerical data of an Orevkov map
$F=(P,Q)$ satisfy three coprimality conditions, which the relations do not imply. Under two
conditions on the numerical data, we construct a pencil on a compactification of the
domain whose fiber over infinity lies in the boundary. On the general fiber of this pencil, $P$ and
$Q$ have poles at only one point at infinity. When the general fiber has positive genus, its
limit at infinity bounds the orders of these poles from below. This excludes infinitely many numerical
data, among them a two-parameter family that contains those of Orevkov's example. From two facts
that Orevkov states about this example, we also prove again that no polynomial map realizes it.
Part of the arithmetic of the proofs is formalized in Lean~4.
\end{abstract}

\maketitle
{\hypersetup{linkcolor=black}\enlargethispage{2pt}\tableofcontents}

\section{Introduction}\label{sec:intro}

A \emph{Keller map} is a polynomial map from a complex affine space to itself whose Jacobian
determinant is a non-zero constant. The Jacobian conjecture asserts that every Keller map is injective
\cite{BCW1982,vandenEssen2000,Keller1939}. In 2026, Alp\"oge gave a Keller map $\C^3\to\C^3$
that is not injective \cite{AlpogeX}. Its products with identity maps show that the conjecture is
false in every dimension at least three. The case of dimension two, the plane Jacobian
conjecture, remains open.

This paper continues \cite{PaperI} on possible counterexamples in the plane, that is,
non-injective Keller maps $F=(P,Q)\colon\Cd\to\Cr$, where the domain $\Cd$ and the range $\Cr$
are two copies of $\C^2$. We write $N$ for the topological degree of
$F$. The points over which $F$ is not proper form a curve $D\subset\Cr$, the \emph{branch curve}
of $F$. Compactify the domain and the range so that $F$ extends to a morphism.
The \emph{boundary} of a compactification of a plane is the complement of the plane. On the side
of the domain, the components of the boundary are the \emph{boundary curves} \textup{(}\cref{def:compactification}\textup{)}. A
\emph{dicritical component} of $F$ is a boundary curve of the domain that this morphism maps onto
a component of the closure of $D$.

Orevkov \cite[\S2.4]{Orevkov2001} considered the maps that have one dicritical component and whose
branch curve has one place at infinity and two characteristic pairs there
\cite[Definition~\OBpairs]{PaperI}. The \emph{Orevkov
maps} are the maps of this kind for which, in addition, exactly one boundary curve of the domain
lies over a certain curve at infinity of the range. This condition is stated without coordinates
in \cite[Definition~\OBclass]{PaperI}, and \cref{ass:class} recalls the definition. Orevkov
stated the shape of the boundary of a compactification of the domain and relations between
numbers attached to its curves. These numbers are the \emph{numerical data}
\textup{(}\cref{def:data}\textup{)}. Besides $N$, they are integers attached to a compactification of the domain
that depends only on $F$.
On the compactifications that we use, the boundary curves form a tree of smooth rational curves
\textup{(}\cref{lem:common}, \cref{subsec:determinants}\textup{)}. A \emph{chain} is a sequence of
such curves in which each curve meets the next one and no other curve of the chain. The
\emph{determinant} of a curve is that of minus the intersection matrix of its components. A
\emph{branch} of the tree at a curve $t$ is the closure of a connected component of the
complement of $t$ in the tree, and it is \emph{attached} to $t$ at the point where it meets $t$.
Both the shape and the
relations are proved in \cite[Propositions~\OBshapeprop{} and~\OBrelations]{PaperI}.
The numerical data include
\[
  n,\quad m,\quad d_H,\quad k_R,\quad k_D,\quad \tilde d_D,\quad \tilde d_2,\quad \tilde d_Q,\quad \tilde d_1',\quad d_\Lambda .
\]
Here, $n$ is the ramification index of the map along the dicritical component $\tD$ and $m$ is
the degree of $\tD$ over the branch curve. The integer $d_H$ is the determinant of the chain of
boundary curves that are mapped to a point of $\Cr$. Two boundary curves $\tL_1$ and $\tL_2$ are
mapped onto curves of the boundary of the compactification of the range
\textup{(}\cref{def:shape}\textup{)}, and $k_R$ and $k_D$ count certain points of $\tL_1$ over
two given points of that boundary. The integers $\tilde d_D$ and $\tilde d_2$ are the determinants of a
chain of boundary curves attached to $\tL_1$ and of one attached to $\tL_2$. The integers $\tilde d_Q$ and
$d_\Lambda$ are the determinants of the chains between $\tL_1$ and $\tL_2$ and between $\tL_2$ and
$\tD$. The boundary curves mapped into the boundary of the range form a tree, and $\tilde d_1'$ is the
determinant of its branch at $\tL_1$ that contains $\tL_2$.

\subsection{Results}

A \emph{pencil at infinity} is a morphism to $\PP^1$ from the contracted compactification $\tX_0$ of
the domain, which depends only on $F$ \textup{(}\cref{def:reduced}\textup{)}, whose fiber over
infinity is supported on the boundary (\cref{thm:pencil}). Its restriction to the domain is a
polynomial function. The \emph{limit curve} is the limit of its general fiber at the fiber over infinity, taken after a base change (\cref{thm:limit}).

\begin{maintheorem}[Coprimality]\label{thm:coprime}
For an Orevkov map, the numbers
\[
  d^{\,0}_A=\frac{d_\Lambda-d_H\tilde d_2}{d_H+n},\qquad \tilde d^{\,0}_1=\tilde d_D\tilde d_2d^{\,0}_A-\tilde d_Q
\]
are integers, and
\[
  \gcd(\tilde d_D,\tilde d^{\,0}_1)=\gcd(\tilde d_2,d^{\,0}_A)=\gcd(d_H,n)=1 .
\]
\end{maintheorem}

Orevkov's relations \cite[(8)--(15)]{Orevkov2001} do not imply these conditions.
Of their $857$ positive integer solutions with $N\le120$, $270$ violate them (\cref{sec:examples}). These include the solutions
with the degrees $(72,48)$ and $(96,72)$, for which $d^{\,0}_A=0$. They are two of the four solutions
for which the degrees given by \cite[(16)]{Orevkov2001} are less than $100$.
The four solutions give the degrees $(64,48)$, $(72,48)$, $(96,72)$ and $(99,66)$. No counterexample
has the degrees $(72,48)$ or $(96,72)$, since Moh's result covers all degrees up to $100$
\cite[p.~211]{Moh1983}. Neither pair is among the four pairs below $100$ that Heitmann lists for a
minimal counterexample \cite[Corollary~2.26]{Heitmann1990}. What \cref{thm:coprime} adds is a reason at infinity.

\begin{maintheorem}[The pencil]\label{thm:pencil}
Let $F$ be an Orevkov map, and assume that
\begin{equation}\label{eq:hyp}
  \tilde d_1'\in\{1,2\}\qquad\text{and}\qquad d_H+n<\tilde d_D .
\end{equation}
Then there is a polynomial function $\rho$ on the domain $\Cd$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The general fiber of $\rho$ is irreducible. Its smooth projective model $\Phi$ has genus
\[
  g=\tfrac12(\tilde d_2-1)(d_\Lambda-1)
\]
and has exactly $\tilde d_2+1$ points at infinity, that is, points of $\Phi$ that do not lie on the fiber.
\item The restrictions of $P$ and $Q$ to $\Phi$ are regular at $\tilde d_2$ of these points, and
at the remaining point $\infty_\Phi$ they have poles of order $\tilde d_1'k_R$ and $\tilde d_1'k_D$.
\item On the compactification $\tX_0$ of the domain defined in \cref{sec:boundary}, the polar
divisor $G$ of $\rho$, its divisor of poles, is supported on the boundary and satisfies $G\cdot C=0$ for each of its
components $C$. One boundary component $U$ is a section of $\rho$ and carries the points
$\infty_\Phi$. For a boundary component $C$, let $C^*$ be the dual divisor supported on the boundary,
with $C^*\cdot C=1$ and $C^*\cdot C'=0$ for the other boundary components $C'$. Then $G=U^*+\tilde d_2\,\tD^*$ \textup{(}\cref{thm:pencil-one,thm:pencil-two}\textup{)}.
\item In polynomial coordinates $(x_1,x_2)$ of the domain in which $P$ has two points at
infinity, that is, the closure of a fiber of $P$ meets the line at infinity in two points, $\rho$ is a polynomial of degree $\tilde d_2(2d_H+n)$. Such coordinates exist
\textup{(}\cref{thm:coordinates}\textup{)}.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[The limit curve]\label{thm:limit}
In the situation of \cref{thm:pencil}, assume
$g\ge1$, that is, $d_\Lambda\ge2$ \textup{(}one always has $\tilde d_2\ge2$, see
\cref{prop:relations}\textup{)}. Then $d_\Lambda$ and $\tilde d_2$ are coprime and:
\begin{enumerate}[label=\textup{(\alph*)}]
\item After a base change over a disc around $\rho=\infty$, the family of the curves $\Phi$
can be completed to a smooth proper family whose central fiber is the smooth projective model
$\Gamma$ of the curve $y_\Gamma^{\tilde d_2}=x_\Gamma^{d_\Lambda}+1$. The points $\infty_\Phi$ extend to a section through the
point at infinity of $\Gamma$.
\item Let $\sg{d_\Lambda,\tilde d_2}$ be the numerical semigroup generated by $d_\Lambda$ and $\tilde d_2$. For
all but finitely many fibers $\Phi$ and all $j\ge0$,
\[
  h^0\bigl(\Phi,\cO(j\,\infty_\Phi)\bigr)\le\#\bigl(\sg{d_\Lambda,\tilde d_2}\cap[0,j]\bigr).
\]
\item Consequently
$\#\bigl(\sg{\tilde d_1'k_R,\tilde d_1'k_D}\cap[1,j]\bigr)\le\#\bigl(\sg{d_\Lambda,\tilde d_2}\cap[1,j]\bigr)$
for all $j\ge1$. In particular,
\[
  \tilde d_1'\cdot\min(k_R,k_D)\ \ge\ \min(\tilde d_2,d_\Lambda).
\]
\end{enumerate}
\end{maintheorem}

\begin{maincorollary}\label{cor:exclusion}
There is no Orevkov map whose numerical data satisfy \eqref{eq:hyp},
$d_\Lambda\ge2$ and $\tilde d_1'\cdot\min(k_R,k_D)<\min(\tilde d_2,d_\Lambda)$. In particular,
if $\tilde d_1'=1$, $d_H+n<\tilde d_D$ and $k_D=1$, then $d_\Lambda=1$.
\end{maincorollary}

Of the $587$ solutions with $N\le120$ that satisfy \cref{thm:coprime}, $276$ satisfy
\eqref{eq:hyp}. For $90$ of these the genus $g$ is positive, and \cref{cor:exclusion} excludes
$86$ \textup{(}\cref{tab:solutions}\textup{)}. For genus $0$, \cref{thm:limit} gives no
condition. This is the case of the family of $\gcd 16$, a family of solutions of Orevkov's
relations with $N=6j+3$, $j\ge1$ \textup{(}\cref{subsec:genus-zero}\textup{)}.

The pencil generalizes the auxiliary polynomial of degree $30$ that Orevkov uses for his example
\textup{(}\cref{subsec:earlier}\textup{)}.
Under \eqref{eq:hyp}, the divisor $U^*+\tilde d_2\,\tD^*$ is effective, and the pencil is its
linear system. On a general fiber $\Phi$, the functions $P$ and $Q$
are regular except at $\infty_\Phi$. So the pole orders at $\infty_\Phi$ of the polynomials in $P$
and $Q$ form the semigroup generated by $\tilde d_1'k_R$ and $\tilde d_1'k_D$, and all of them are
pole orders of functions on $\Phi$ that are regular elsewhere. As $\rho$ tends to infinity, the
curves $\Phi$ degenerate to the curve $\Gamma$, whose semigroup at its point at infinity is
$\sg{d_\Lambda,\tilde d_2}$, and the number of such pole orders up to $j$ can only grow in the
limit. Comparing the two semigroups gives \cref{thm:limit}.

\Cref{cor:family} uses the ramification indices $n_1$ and $n_2$ along $\tL_1$ and $\tL_2$ and the
determinants $d_R$, $d_D$, $d_2$ of three chains of the boundary of the range
\textup{(}\cref{def:data}\textup{)}.

\begin{maincorollary}\label{cor:family}
Let $d_2\ge2$ and $d_R\ge2$. There is no Orevkov map with numerical data
\begin{gather*}
  N=(2d_2+1)d_R,\quad n=4,\quad m=1,\quad n_1=1,\quad n_2=2,\quad d_D=N-1,\quad d_H=2d_2-3 .
\end{gather*}
\end{maincorollary}

For $d_2=d_R=3$, these are the numerical data of Orevkov's example, with $N=21$.
For all $d_2,d_R\ge2$, these data solve Orevkov's relations. For even $d_2$, \cref{thm:coprime}
already excludes them, since $\gcd(\tilde d_2,d^{\,0}_A)=\gcd(d_2,2)$. The corollary
follows from the last statement of \cref{cor:exclusion} \textup{(}\cref{subsec:family}\textup{)}.

Following \cite{Orevkov2001}, a
\emph{$(+1)$-pair} is a smooth complex surface together with a smooth rational curve in it of
self-intersection $+1$. A \emph{meromorphic immersion} of it into $\C^2$ is a pair of meromorphic
functions on the surface that are holomorphic off the curve and define an immersion of its
complement into $\C^2$ \cite[Definition~0.1]{Orevkov2001}. A polynomial map $\C^2\to\C^2$
\emph{realizes} such an immersion if an isomorphism of the pair onto a neighborhood of a line in
$\PP^2$ takes the curve to the line and the immersion to the restriction of the map
\cite[\S0]{Orevkov2001}.

\Cref{cor:family} excludes the Orevkov maps with the numerical data of Orevkov's example. A
polynomial map that realizes his immersion is not assumed to be an Orevkov map.
\Cref{cor:orevkov} takes as input, without proof, two facts from \cite[\S4.1]{Orevkov2001}. The
first is that the weighted tree of \cite[Fig.~17]{Orevkov2001} is the boundary of a
compactification of the domain.
Here, a \emph{weighted tree} is the dual graph of a tree of smooth rational curves
\textup{(}\cref{subsec:determinants}\textup{)}, with the self-intersection numbers of the curves as
weights. The second gives the intersection numbers of the closure of a
general fiber of $Q$ with the components of this boundary. \Cref{subsec:orevkov} states them as
\ref{inp:orevkov-tree} and \ref{inp:orevkov-fiber}.

\begin{maincorollary}\label{cor:orevkov}
Assume \ref{inp:orevkov-tree} and \ref{inp:orevkov-fiber}. Then there is no polynomial map
$\C^2\to\C^2$ realizing the meromorphic immersion constructed in \cite[\S3]{Orevkov2001}
\textup{(}\cite[Proposition~4.1]{Orevkov2001}\textup{)}.
\end{maincorollary}

\subsection{Coordinates}

The numerical data, the compactification $\tX_0$ of \cref{sec:boundary}, and the statements of
\cref{thm:coprime}, of \cref{thm:pencil} except its last item, of \cref{thm:limit} and of
\cref{cor:exclusion,cor:family} do not depend on polynomial coordinates of the domain. The
statements that do are the degree of $\rho$ in \cref{thm:pencil} and the degrees of $P$ and $Q$
\textup{(}\cref{rem:degrees}\textup{)}. They are stated for polynomial coordinates in which $P$ has
two points at infinity, which exist by \cref{thm:coordinates}. In the range, $P$ and $Q$ are the
components of $F$ in the affine coordinates $(u,v)$ fixed in \cref{subsec:range}. The pole orders
in \cref{thm:pencil} and the degrees of $P$ and $Q$ refer to these coordinates.

\subsection{Relation to earlier work}\label{subsec:earlier}

\emph{Orevkov's restrictions.} Orevkov studies the extension $f\colon\tX\to X$ of $F$ to
compactifications of the domain and the range, whose boundaries $\tL$ and $L$ are trees of
rational curves.
Their \emph{splice diagrams} in the sense of \cite[\S1.1]{Orevkov2001}, a variant of those of
Eisenbud and Neumann \cite[\S8]{EisenbudNeumann1985} \textup{(}\cite[Remark~\OBsplice]{PaperI}\textup{)},
replace the linear chains of the dual graph by single edges. At each end of an edge, they record
the determinant of the branch in the direction of the edge. Orevkov restricts these numbers by properties of trees of curves \cite[\S2.3]{Orevkov2001}. For the results for
topological degree at most $4$, see \cite[\S\OBearlier]{PaperI}.

\emph{Orevkov's relations.} For the maps of \cite[\S2.4]{Orevkov2001}, Orevkov states that the splice diagrams have the form of
\cite[Fig.~4--6]{Orevkov2001}. He lists the relations (8)--(15) between the integers attached to
the diagrams, together with a formula (16) for the degrees of $P$ and $Q$ of a polynomial map
with these integers. We derive the degrees from the boundary in \cref{rem:degrees}, for the polynomial
coordinates described above. For $m=1$, the result is
(16). For $m\ge2$, the printed formula (16) lacks a factor $m$ in two of its terms. For a given
topological degree $N$, the relations have finitely many solutions
\cite[Proposition~2.5]{Orevkov2001}. Orevkov's computer search
\cite[\S2.4]{Orevkov2001} finds exactly four solutions with $\max(\deg P,\deg Q)<100$, which he
matches with the four difficult cases of Moh's paper \cite{Moh1983}.

\emph{Orevkov's immersion.} The relations concern only the behavior at infinity, and a solution
of them can be the numerical data of a meromorphic immersion of a $(+1)$-pair. In
\cite[\S3]{Orevkov2001}, Orevkov constructs such an immersion into $\C^2$ for one solution with $N=21$. The \emph{index} of such an immersion is the degree of the Gauss map
of the boundary of a tubular neighborhood of the curve \cite[\S0]{Orevkov2001}. His ``Jacobian
conjecture at infinity'' states that every meromorphic immersion of index $1$ of a $(+1)$-pair
into $\C^2$ is an embedding. The immersion of \cite[\S3]{Orevkov2001} has index $1$ and is not an
embedding, so it is a counterexample to this conjecture \cite[Proposition~0.2]{Orevkov2001}. No
polynomial map realizes this immersion \cite[Proposition~4.1]{Orevkov2001}.

\emph{Coprimality.} Orevkov's relation (8) is the coprimality of the determinants of the branches at two vertices
of the boundary $L$ of the compactification of the range. The corresponding conditions at the vertices of the
boundary of the domain are not among the relations (8)--(15).
That the numbers on the edges around a vertex of valency at least $3$ are pairwise coprime is a standard property of the splice diagrams of links in integral homology
spheres \cite[\S8, p.~69]{EisenbudNeumann1985}. The proof of \cref{thm:coprime} adapts the usual proof of this
property to trees of determinant $\pm1$.
We know of no work that applies the conditions of
\cref{thm:coprime} to the solutions of Orevkov's relations.

\emph{The pencil.} In the proof of \cite[Proposition~4.1]{Orevkov2001}, Orevkov uses an auxiliary
polynomial of degree $30$, denoted $\rho$ there \cite[\S4.2, Fig.~23]{Orevkov2001}. For the
numerical data of his example, the pencil of \cref{thm:pencil} is also given by a polynomial of
degree $30$, in the polynomial coordinates described above
(\cref{subsec:a3}). The fibers of his polynomial are members of the pencil that our proof of \cite[Proposition~4.1]{Orevkov2001} uses
(\cref{rem:orevkov}). \cite[Theorem~8.12]{GGV} assumes that the smallest value of
$\gcd(\deg P,\deg Q)$ over all counterexamples $(P,Q)$ is $16$. It then brings a counterexample
with this $\gcd$, in the normal form used there, to a pair whose degrees are those of the
counterexample divided by $16$.
These are the degrees of the family of $\gcd 16$ \textup{(}\cref{subsec:genus-zero}\textup{)}. By
the remark that follows that theorem, its first step, the division of the degrees by $4$,
corresponds to Moh's reduction for the degrees $(48,64)$ \cite[Propositions~6.3 and~6.4]{Moh1983}. Some numbers of that pair agree with those of \cref{thm:pencil}
(\cref{tab:gcd16}), but no fibration appears there. Borisov \cite[\S6]{Borisov2019} uses
Hirzebruch fibrations, the fibrations by rational curves of the Hirzebruch surfaces viewed as
compactifications of $\C^2$. The proof of \cite[Theorem~7]{Borisov2019} uses a fiber that
consists of curves at infinity. By \cite[Corollary~10]{Borisov2019}, an irreducible curve of
self-intersection $0$ on the compactification of the range that is not at infinity is a fiber of
such a fibration. The general fiber of the pencil of \cref{thm:pencil} has $\tilde d_2+1\ge3$ points
at infinity and can have positive genus. Heitmann's reformulation of the conjecture \cite[Theorem~2.5]{Heitmann1990} involves the genus
of the general fiber of a component of the map. It states that a certain differential on the
generic curve of a polynomial in two variables is exact only if the curve has genus zero. The
pencil of \cref{thm:pencil} differs from the pencil used there. Apart from the fibers of Orevkov's polynomial (\cref{rem:orevkov}), we know of no
earlier pencil of this kind on the compactification of the domain of a Keller map.

\emph{The limit curve.} Numerical semigroups enter the study of plane curves with one place at
infinity through the Abhyankar--Moh semigroup theorem \cite[(7.2)]{AbhyankarMoh1973}
(see also \cite{Sathaye1983}). The semigroup of \cref{thm:limit} is of a different kind. It is the
semigroup of the limit curve $\Gamma$ at its point at infinity, and it bounds the non-gaps of the
general fiber. We know of no work that uses
Weierstrass semigroups, or the limit of a pencil, to exclude Keller maps.

\emph{Orevkov's example.} Orevkov proves \cite[Proposition~4.1]{Orevkov2001} by reducing it to
conditions on the Newton polygons of $P$ and $Q$ in several coordinate systems
\cite[\S\S4.1--4.2, Lemmas~4.1 and~4.2]{Orevkov2001} and deriving a contradiction from them. He
states that he proceeds as Heitmann does in \cite[\S3]{Heitmann1990}.
He also gives a second
argument, which he describes as simple but not rigorous \cite[\S4.3]{Orevkov2001}. The proof of
\cref{cor:orevkov} uses neither argument. It constructs, from the boundary of \cite[Fig.~17, 20]{Orevkov2001}, a pencil of the kind of
\cref{thm:pencil} \textup{(}\cref{subsec:orevkov}\textup{)}.

\subsection{Computations and formalization}

No proof in this paper depends on a computer beyond the verification of finitely many identities
between integers. The counts of \cref{subsec:table,sec:open} come from a machine enumeration of the solutions of
Orevkov's relations \eqref{eq:O8}--\eqref{eq:O15}, with the weighted tree of
\cref{rem:with-line} constructed from each. The scripts and a formalization in Lean~4 with
Mathlib are in the public repository \cite{LeanRepo}, which also contains the files of
\cite{PaperI}. Its folder \texttt{scripts} contains \texttt{orevkov\_splice\_solutions.py}, which
lists the solutions, \texttt{domain\_boundary\_from\_splice.py}, which constructs the trees and
computes \cref{tab:solutions}, \texttt{boundary\_scan.py} and \texttt{limit\_curve\_check.py},
which compute the numbers of \cref{sec:examples,sec:open}, and \texttt{check\_pencil\_family.py},
which checks the family of \cref{cor:family}. \Cref{sec:computations} describes the
formalization and matches its theorems with the statements of this paper.

\subsection{Notation}\label{subsec:notation}

We use the notation of \cite[\S\OBnotation]{PaperI}. An object of the range is written with a
plain letter, and the corresponding object of the domain with the same letter and a tilde. A
letter that names a space, a curve, a point, a map or a coordinate is used on one side only. The
letter $D$ denotes the branch curve, its closure in $\PPr$ and its proper transforms.
\Cref{subsec:genus-zero} also uses the rational elliptic surface $S_0$ of \cite{PaperII}, which is
neither the domain nor the range, and its names.
\Cref{subsec:determinants} defines the determinant, the branches and the twigs of a tree of curves.
\Cref{tab:notation,tab:conventions} list the
objects, accents and letters, and \cite[Definition~\OBdata]{PaperI} Orevkov's names.

\begin{table}[H]
\small
\begin{tabular}{@{}lll@{}}
\toprule
Object & Domain & Range\\\midrule
affine and projective plane & $\Cd\subset\PPd$ & $\Cr\subset\PPr$\\
line at infinity & $\tl$ & $l$\\
compactification & $\tX$, with $f\colon\tX\to X$ & $X$\\
normalization of $X$ in $\C(\Cd)$ & $\bar X$, with $\bar f\colon\bar X\to X$ & \\
minimal compactification & $\hX$, with $\hf\colon\hX\to X$ & \\
contracted compactification & $\tX_0$, with $\pi\colon\hX\to \tX_0$; $\partial \tX_0$ & \\
compactification of \cref{lem:Y} & $Y$, with $\pi_Y\colon Y\to \tX_0$ & \\
boundary & $\tL=\tX\setminus\Cd$, $\hL=\hX\setminus\Cd$ & $L=X\setminus\Cr$\\
named curves & $\tL_1$, $\tL_2$, $\tD$ & $L_1$, $L_2$, $D$\\
chains & $\tilde\gamma_Q$, $\tilde\gamma_D$, $\tilde\gamma_2$, $\Lambda$, $H$ & $\gQ$, $\gD$, $\gtwo$\\
chains of $\partial\tX_0$ & $\tilde\gamma^0_Q$, $\tilde\gamma^0_D$, $\tilde\gamma^0_2$, $\Lambda^0$, $H^0$ & \\
chains of $\partial\tX_0^l$ \textup{(}\cref{rem:with-line}\textup{)} & also $\Lambda^l_{\tL_2}$, $\Lambda^l_{\tD}$ & \\
determinants & $\tilde d_Q$, $\tilde d_D$, $\tilde d_2$ & $d_Q$, $d_D$, $d_2$\\
points & $z$ with an index & $p$, $p_R$, $p_D$, $p_Q$, $q_Q$, $q_2$\\
the pencil \textup{(}\cref{thm:pencil}\textup{)} & $\rho\colon \tX_0\to\PP^1$, its fiber $\Phi$ & \\
\bottomrule
\end{tabular}
\caption{The notation for the two sides. The objects are defined in \cref{sec:setting}, and $\tX_0$,
$\tilde\gamma_D$, $\tilde\gamma_2$ and the chains of $\partial\tX_0$ and $\partial\tX_0^l$ in \cref{sec:boundary}.}
\label{tab:notation}
\end{table}

\begin{table}[H]
\small
\begin{tabular}{@{}lp{0.45\textwidth}l@{}}
\toprule
Symbol & Meaning & Example\\\midrule
bar & normalization, on the domain side & $\bar X$, $\bar f$\\
hat & minimal compactification, on the domain side & $\hX$, $\hL$\\
superscript $0$ & a chain of $\partial\tX_0$ or the determinant of a branch of $\partial\tX_0$ & $\tilde\gamma^0_D$, $\tilde d^{\,0}_1$\\
check & a curve over a named curve of $S_0$ & $\check\Theta_0$\\
$d$ with an index & determinant of the chain or branch of that name & $d_R=\det\gR$, $\tilde d_Q=\det\tilde\gamma_Q$\\
prime & the other branch at a vertex, also for the end of a chain & $d_2'$, $\tilde d^{\,0\prime}_D=\det(\tilde\gamma^0_D\setminus w_1)$\\
index $1$, $2$ & the curve $L_1$, $L_2$, or $\tL_1$, $\tL_2$ & $\gtwo$, the twig of $L$ at $L_2$\\
$n$ & ramification index along a curve & $n_2$, along $\tL_2$\\
$\iota$ with an index & ramification index at the point where the chain of that name is attached & $\iota_D$, at $\tilde\gamma_D$\\
$m$ & degree of the restriction of $f$ to a curve & $m_2$, on $\tL_2$\\
$k$ with an index & number of points of $\tL_1$ or $\tL_2$ over the point where the chain of that name is attached & $k_R$, over $p_R$\\
$C$, $E$ & a curve of the boundary of the domain, a curve of the range & $C_j$, $E_R$\\
$\mult_C$ & coefficient of a divisor at the curve $C$ & $\mult_C(h)_\infty$\\
$\mu_C$ & coefficient at $C$ of the divisor $G$ of \cref{thm:pencil} & $\mu_{\tL_2}$\\
\bottomrule
\end{tabular}
\caption{Accents and letters. The accents have no other meaning.}
\label{tab:conventions}
\end{table}

\subsection{AI disclosure}

The proofs, the computations, the Lean formalization and the text were produced with Claude
Fable~5.2 and Claude Opus~5.5.
The author directed the research, chose the problems and the standards for publication, and
edited the manuscript. The author is responsible for the submission.

\section{Orevkov maps}\label{sec:setting}

This section recalls, without proofs, the definitions and results of \cite{PaperI} that this
paper uses. Throughout, $F=(P,Q)\colon\Cd\to\Cr$
is a non-injective Keller map, and $N$ is its topological degree. The restated statements keep the letters of the first
paper.
Inside them, $s$ and $t$ are components of a tree and $G$ is a polynomial. Outside this section,
these letters mean other things.

\subsection{Trees and determinants}\label{subsec:determinants}

The boundaries of the compactifications in this paper are trees of rational curves, and we use
the following terms for them. Let $\Gamma$ be a compact curve on a smooth surface whose components are smooth rational curves,
any two of which meet transversally in at most one point, no three through one point, and whose
dual graph is a tree. We identify components with vertices of the dual graph. The
\emph{determinant} $\det\Gamma$ of $\Gamma$ is the determinant of minus the intersection matrix
of its components, and the empty curve has determinant $1$ \cite[\S1.1]{Orevkov2001}. A
\emph{branch} of $\Gamma$ at a vertex $t$ is the closure of a connected component of
$\Gamma\setminus t$ \cite[\S1.1]{Orevkov2001}. It meets $t$ in exactly one point, at which we
say it is \emph{attached}. The \emph{valency} $\operatorname{val}t$ is the number of branches at
$t$. We write $[b_1,\dots,b_r]$ for a linear chain $t_1,\dots,t_r$ with $t_i^2=-b_i$, $t_i$
meeting $t_{i+1}$. A \emph{twig} at $t$ is a branch at $t$ that is a linear chain attached to $t$
at one of its ends.

\begin{lemma}[{\cite[Lemma~\OBdet]{PaperI}}]\label{lem:det}
Let $\Gamma$ be a curve as in \cref{subsec:determinants}.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:det:a} \emph{Vertex formula.} Let $t$ be a vertex with $t^2=-b$, let
$\Gamma_1,\dots,\Gamma_r$ be the branches at $t$, and let $w_i$ be the vertex of $\Gamma_i$ that meets $t$.
Then
\[
  \det\Gamma=b\prod_i\det\Gamma_i-\sum_i\det(\Gamma_i\setminus w_i)\prod_{j\ne i}\det\Gamma_j .
\]
\item\label{lem:det:b} \emph{Edge formula.} Let $t$ and $w$ be vertices that meet, and let
$\Gamma_t\ni t$ and $\Gamma_w\ni w$ be the two parts of $\Gamma$ obtained by removing the edge
$tw$. Then $\det\Gamma=\det\Gamma_t\det\Gamma_w-\det(\Gamma_t\setminus t)\det(\Gamma_w\setminus w)$.
\item\label{lem:det:c} \emph{Edge formula across a chain}
\cite[Proposition~1.1]{Orevkov2001}. Let $s$ and $t$ be vertices joined by a linear chain
$\Gamma'$ \textup{(}not containing $s$, $t$; possibly empty\textup{)}, and let $\Gamma_s\ni s$ and
$\Gamma_t\ni t$ be the two parts of $\Gamma$ obtained by removing $\Gamma'$ \textup{(}the edge $st$
if $\Gamma'$ is empty\textup{)}. Then
\[
  \det\Gamma\cdot\det\Gamma'=\det(\Gamma_t\cup\Gamma')\det(\Gamma_s\cup\Gamma')
  -\det(\Gamma_s\setminus s)\det(\Gamma_t\setminus t).
\]
Here, $\Gamma_t\cup\Gamma'$ is the branch at $s$ that contains $\Gamma'$, and
$\det(\Gamma_s\setminus s)$ is the product of the determinants of the other branches at $s$. The
same holds with $s$ and $t$ exchanged.
\item\label{lem:det:d} \emph{Blow-ups.} Blowing up a point of $\Gamma$ and adding the exceptional
curve to the total transform does not change the determinant.
\item\label{lem:det:e} \emph{Chains.} For a chain $[b_1,\dots,b_r]$ with $r\ge1$ and all
$b_i\ge2$, we have $\det[b_1,\dots,b_r]>\det[b_2,\dots,b_r]\ge1$ and
\[
  \frac{\det[b_1,\dots,b_r]}{\det[b_2,\dots,b_r]}=b_1-\cfrac{1}{b_2-\cfrac{1}{\ \ddots\ }} .
\]
The chain is determined by the pair $(\det[b_1,\dots,b_r],\det[b_2,\dots,b_r])$. In particular,
$\det[b_1,\dots,b_r]\ge2$, and a chain
of determinant $1$ all of whose self-intersections are at most $-2$ is empty.
\end{enumerate}
\end{lemma}

The following rule is not in \cite{PaperI}.

\begin{lemma}[Multiplicities]\label{lem:multiplicity}
Let $\pi$ be a contraction of curves on a smooth surface, and $t_1,\dots,t_r$ a linear chain that
is a connected component of the union of the curves contracted by $\pi$ and is mapped to a smooth
point. Let $C$ be a curve that is not contracted by $\pi$, such that $t_1$ is the only component
of the chain that meets $C$, in one point and transversally. Then the coefficient of $t_i$ in $\pi^*(\pi(C))$ is $\det[t_{i+1},\dots,t_r]$,
which is $1$ for $i=r$.
\end{lemma}

\begin{proof}
Write $\pi^*(\pi(C))=C+\sum_i\mu_it_i$ and $t_i^2=-b_i$. From $\pi^*(\pi(C))\cdot t_i=0$, with
$\mu_0=1$ and $\mu_{r+1}=0$, we get $\mu_{i-1}-b_i\mu_i+\mu_{i+1}=0$.
Given $\mu_{r+1}=0$, these equations give $\mu_i=\det[t_{i+1},\dots,t_r]\,\mu_r$ for
$0\le i\le r$, by the vertex formula of \cref{lem:det} for the chains $[t_i,\dots,t_r]$. Hence
$\mu_0=1$ determines the solution
\[
  \mu_i=\det[t_{i+1},\dots,t_r]/\det[t_1,\dots,t_r].
\]
A chain that is contracted to a smooth point has determinant
$1$ by \cref{lem:det}\ref{lem:det:d}.
\end{proof}

For components $s$, $t$ of $\Gamma$, let $\ell(s,t)$ be the product of the determinants of the
connected components of what remains of $\Gamma$ after removing the vertices of the path from $s$
to $t$. For $s=t$, the path is $s$, and $\ell(s,s)=\det(\Gamma\setminus s)$. If $\det\Gamma=-1$,
the intersection matrix of the components of $\Gamma$ is unimodular, so for each component $s$
there is a unique integral divisor $s^*$ supported on $\Gamma$ with $s^*\cdot w=\delta_{sw}$ for
all components $w$, the \emph{dual} of $s$.

\begin{lemma}[{\cite[Lemma~\OBdual]{PaperI}}]\label{lem:dual}
Let $\Gamma$ be a curve as in \cref{subsec:determinants} with $\det\Gamma=-1$, and let $s$, $t$ be components of $\Gamma$. The
coefficient of $s^*$ at $t$ is $\ell(s,t)$.
\end{lemma}

\begin{proposition}[{\cite[Proclaim~1.3]{Orevkov2001}; \cite[Proposition~\OBproclaim]{PaperI}}]\label{prop:O-proclaim}
Let $M\to\PP^2$ be a composition of blow-ups at points of a line $\Gamma_0\subset\PP^2$ and at points
infinitely near to them, and let $\Gamma$ be the total transform of $\Gamma_0$. We write $\Gamma_0$ also for
its proper transform in $M$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{prop:O-proclaim:a} The components of $\Gamma$ are rational curves, and
$\det\Gamma=-1$.
\item\label{prop:O-proclaim:b} The determinant of every branch of $\Gamma$ at $\Gamma_0$ is $1$.
\end{enumerate}
\end{proposition}

\subsection{The compactification of the range}\label{subsec:range}

The \emph{branch curve} $D\subset\Cr$ of $F$ is the union of the images in the range of the
\emph{dicritical components} of $F$, the boundary curves of a compactification of the domain on which $F$ extends
that are mapped onto curves other than the line at infinity \cite[Definition~\OBbranch]{PaperI}.
Suppose that $D$ has one place at infinity and two characteristic pairs there
\cite[Definition~\OBpairs]{PaperI}. Let $l$ be the line at infinity of $\PPr$, and $p_\infty$
the point of the closure of $D$ on $l$. As in \cref{subsec:notation}, we write $D$ also for this
closure and for its proper transforms. Choose affine coordinates
$(u',v')$ of the range such that the level curves of $v'$ pass through $p_\infty$ and those of
$u'$ do not, and let $r'<r''$ be the numbers of points in which $D$ meets a general level curve of
$v'$ and of $u'$. Then $(\xi_\infty,\eta_\infty)=(1/u',v'/u')$ are local coordinates of $\PPr$
at $p_\infty$, in which $l=\{\xi_\infty=0\}$. Let $X\to\PPr$ be the shortest composition of blow-ups at $p_\infty$ and at
points infinitely near to it after which the union of the proper transform of $D$ and of the
total transform $L$ of $l$ has normal crossings near $L$. We keep the notation $D$ and $l$
for the proper transforms in $X$.

The curves $L_1$, $L_2$, the chains $\gQ$, $\gtwo$, the point $p$ and the surface $X_1$ are those of
\cite[Proposition~\OBrange]{PaperI}.
We write $\gR$ and $\gD$ for the two twigs of $L$ at $L_1$ and $d_R$, $d_D$ for their
determinants. Either twig may be called $\gR$. For Orevkov maps, \cref{prop:shape} fixes
the choice when $\tilde d_D\ge2$, and both choices are allowed when $\tilde d_D=1$
\cite[Remark~\OBnaming]{PaperI}. We write $p_R$, $p_D$, $p_Q$ for the points of $L_1$ where $\gR$, $\gD$, $\gQ$ are
attached, and $q_Q$, $q_2$ for the points of $L_2$ where $\gQ$ and $\gtwo$ are attached. Let $d_2'$ be the
determinant of the branch of $L$ at $L_2$ that contains $L_1$. \Cref{fig:range} shows the
determinants of the branches at $L_1$ and $L_2$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  v/.style={circle,fill,inner sep=0pt,minimum size=4pt},
  br/.style={decorate,decoration={brace,amplitude=4pt,raise=4pt}},
  sm/.style={font=\scriptsize},
]
\coordinate (L1) at (0,0);
\coordinate (L2) at (4.8,0);
\coordinate (ER) at (-2.2,1.9);
\coordinate (ED) at (-2.2,-1.9);
\coordinate (G2) at (7.8,0);
\coordinate (Db) at (4.8,-1.6);

\draw (L1) -- ($(L1)!0.3!(ER)$);
\draw[dashed] ($(L1)!0.3!(ER)$) -- (ER);
\draw (L1) -- ($(L1)!0.3!(ED)$);
\draw[dashed] ($(L1)!0.3!(ED)$) -- (ED);
\draw (L1) -- ($(L1)!0.2!(L2)$);
\draw[dashed] ($(L1)!0.2!(L2)$) -- ($(L1)!0.8!(L2)$);
\draw ($(L1)!0.8!(L2)$) -- (L2);
\draw (L2) -- ($(L2)!0.3!(G2)$);
\draw[dashed] ($(L2)!0.3!(G2)$) -- (G2);
\draw[->,>=stealth] (L2) -- (Db);

\node[v] at (L1) {};
\node at (0.2,-0.42) {$L_1$};
\node[v,label={[label distance=1pt]above:$L_2$}] at (L2) {};
\node[v,label=left:$E_R$] at (ER) {};
\node[v,label=left:$E_D$] at (ED) {};
\node[v] at (G2) {};
\node[below] at (Db) {$D$};

\draw[br] (ER) -- ($(L1)!0.4!(ER)$) node[midway,above right=5pt and 3pt] {$\gR$};
\draw[br] ($(L1)!0.4!(ED)$) -- (ED) node[midway,below right=5pt and 3pt] {$\gD$};
\draw[br] ($(L1)!0.25!(L2)$) -- ($(L1)!0.83!(L2)$)
  node[midway,above=8pt] {$\gQ$\quad($\det\gQ=d_Q$)};
\draw[br] ($(L2)!0.25!(G2)$) -- (G2) node[midway,above=8pt] {$\gtwo$};

\node[sm] at (-0.78,0.28) {$p_R$};
\node[sm] at (-0.25,0.62) {$d_R$};
\node[sm] at (-0.78,-0.28) {$p_D$};
\node[sm] at (-0.25,-0.62) {$d_D$};
\node[sm] at (0.8,-0.2) {$p_Q$};
\node[sm] at (0.8,0.2) {$1$};
\node[sm] at ($(L2)+(-0.5,-0.2)$) {$q_Q$};
\node[sm] at ($(L2)+(-0.5,0.2)$) {$d_2'$};
\node[sm] at ($(L2)+(0.5,-0.2)$) {$q_2$};
\node[sm] at ($(L2)+(0.5,0.2)$) {$d_2$};
\node[sm] at ($(L2)+(-0.2,-0.5)$) {$p$};
\end{tikzpicture}
\caption{The boundary $L$ of $X$ and the curve $D$. A vertex is a component of $L$, an edge
an intersection point, and a dashed segment a linear chain, named by the brace. The chain $\gQ$
may be empty. The arrow is $D$. At the ends of the edges at $L_1$ and $L_2$ are written the
point of attachment and the determinant of the branch in that direction.}
\label{fig:range}
\end{figure}

The following relations are \cite[(8), (9)]{Orevkov2001}. They concern only the range, so they
hold for every branch curve $D$ as in this subsection.

\begin{lemma}[{\cite[Lemma~\OBrangerel]{PaperI}}]\label{lem:range-relations}
Let $D$ have two characteristic pairs at infinity. The determinants of the branches of $L$ at
$L_1$ and $L_2$ satisfy
\begin{gather*}
  \gcd(d_D,d_R)=\gcd(d_2,d_2')=1 , \tag{Or8}\label{eq:O8}\\
  -d_Q=d_2'-d_Rd_Dd_2 . \tag{Or9}\label{eq:O9}
\end{gather*}
\end{lemma}

Once the labeling $\gR$, $\gD$ is chosen, we take the coordinates $(u,v)$ of the range to be
$u'$ and $v'$ in the following order. The level curves of $u$ meet $D$ in $d_Dd_2$ points, and
those of $v$ in $d_Rd_2$ points \textup{(}\cref{lem:first-stage}\ref{lem:first-stage:b}\textup{)}.
We always write $F=(P,Q)$ in these coordinates, that is, $P=u\circ F$ and $Q=v\circ F$. This is
the order of the coordinates in \cite[(16)]{Orevkov2001}. Passing from given affine coordinates of the range
to $(u,v)$ replaces $F$ by its composition with an affine automorphism of the range. This changes
neither the assumptions nor the conclusions of this paper, except that the statements about $P$
and $Q$ refer to these coordinates. By \cref{lem:first-stage}, the closures of the lines
$\{u=c\}$ pass through the curve $E_R$ at the end of $\gR$ away from $L_1$, and those of the lines $\{v=c\}$ through the curve
$E_D$ at the end of $\gD$ away from $L_1$. If $d_D>d_R$, then $u=u'$, $E_R=l$ and $E_D=E_X$. If $d_D<d_R$, then
$u=v'$, $E_R=E_X$ and $E_D=l$.

The function $v'$ is a morphism from $X$ to $\PP^1$. Its level curves form the pencil of
the lines through $p_\infty$, whose only base point is $p_\infty$. The first blow-up of $X\to\PPr$
is the blow-up of $p_\infty$ \textup{(}\cref{lem:first-stage}\ref{lem:first-stage:a}\textup{)},
and on the blow-up of $\PPr$ at $p_\infty$ this pencil has no base point.

Finally, we put
\[
  \kappa=d_Q-d_2(d_R+d_D) .
\]

\subsection{Toric modifications}\label{subsec:toric}

We write $(i,j)\wedge(i',j')=ij'-ji'$ as in \cite[\S1.4]{Orevkov2001}. A unimodular fan in the
cone spanned by $(1,0)$ and $(0,1)$ defines a toric modification with respect to local
coordinates $(\xi_y,\eta_y)$ at a point $y$ of a smooth surface. The divisor of a ray $(i,j)$ is
the curve along which $\xi_y$ and $\eta_y$ vanish to the orders $i$ and $j$
\cite[\S3.3]{Fulton1993}.

Let $\mathbf w$ be a primitive vector in the cone spanned by $(1,0)$ and $(0,1)$. Subdivide
repeatedly the cone that contains $\mathbf w$ in its interior by the sum of its two generators,
until $\mathbf w$ is a ray. The \emph{toric modification for $\mathbf w$} is the one defined by the
resulting fan. Its properties are in \cite[Lemma~\OBtoricstep]{PaperI}.

Toric surfaces with respect to a sublattice of $\Z^2$ are used in \cref{lem:toric}. Let
$\Xi\subset\Z^2$ be a sublattice of index $N'$. For $\mathbf u,\mathbf w\in\Xi$, we write
$\mathbf u\wedge_\Xi\mathbf w=(\mathbf u\wedge\mathbf w)/N'$, the exterior product with respect to
a basis of $\Xi$. It is an integer. A sequence of vectors of $\Xi$ that are primitive in $\Xi$ is
a fan that is \emph{unimodular with respect to $\Xi$} if $\mathbf r\wedge_\Xi\mathbf r'=1$ for any
two consecutive vectors $\mathbf r$, $\mathbf r'$. Its toric surface with respect to $\Xi$ is
smooth, and the divisors of consecutive rays meet transversally in one point.

\begin{definition}[{\cite[Definition~\OBminsub]{PaperI}}]\label{def:minimal-subdivision}
Let $\mathbf u,\mathbf w\in\Xi$ be primitive in $\Xi$ with $\mathbf u\wedge\mathbf w>0$. A
\emph{unimodular subdivision} of the cone spanned by $\mathbf u$ and $\mathbf w$ is a fan
$\mathbf u=\mathbf r_0,\mathbf r_1,\dots,\mathbf r_{k+1}=\mathbf w$, unimodular with respect to $\Xi$,
whose vectors lie in the cone. Then $\mathbf r_i\wedge\mathbf r_j>0$ for $i<j$. The rays
$\mathbf r_1,\dots,\mathbf r_k$ are its \emph{inner rays}, and for an inner ray $\mathbf r_i$ we
put $b_i=\mathbf r_{i-1}\wedge_\Xi\mathbf r_{i+1}$. The subdivision is \emph{minimal} if $b_i\ge2$
for every inner ray.
\end{definition}

\begin{lemma}[{\cite[Lemma~\OBfirststage]{PaperI}}]\label{lem:first-stage}
Let $D$ have two characteristic pairs at infinity. The resolution of $D$ at infinity
\textup{(}\cref{subsec:range}\textup{)} consists of two toric modifications.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:first-stage:a} The first modification is toric with respect to $(\xi_\infty,\eta_\infty)$,
that is, it is a subdivision of the cone spanned by $(1,0)$ and $(0,1)$. It creates the vertex $L_1$ of
$L$, with primitive ray $(r'',r''-r')/\gcd(r',r'')$. The branch of $L$ at $L_1$ on the side of
$(0,1)$ ends with the exceptional curve $E_X$ of the first blow-up at $p_\infty$
\textup{(}ray $(1,1)$\textup{)}, and the branch on the side of $(1,0)$ ends with $l$. Both are
twigs of $L$ at $L_1$.
\item\label{lem:first-stage:b} The determinant of the twig that ends with $E_X$ is
$r''/\gcd(r',r'')$, and that of the twig that ends with $l$ is $r'/\gcd(r',r'')$. By
\cref{lem:second-stage}\ref{lem:second-stage:b}, $\gcd(r',r'')$ is the determinant $d_2$ of the
twig $\gtwo$ of $L$ at $L_2$. Hence
$\{r',r''\}=\{d_Rd_2,d_Dd_2\}$, where $d_R$ and $d_D$ denote the determinants of the two twigs.
\item\label{lem:first-stage:c} For every $c\in\C$, the closure of the line $\{v'=c\}$ meets $L$
in a single point. It is a point of $E_X$ that lies on no other component of $L$, and the
intersection is transversal. The closures of the lines $\{u'=c\}$ all pass through the point
$q_\infty$ of $l$ on the closure of $\{u'=0\}$, transversally to $l$ and with pairwise distinct
tangents, and meet $L$ in no other point. The point $q_\infty\ne p_\infty$ lies on no other
component of $L$.
\end{enumerate}
\end{lemma}

\begin{lemma}[{\cite[Lemma~\OBsecondstage]{PaperI}}]\label{lem:second-stage}
Let $D$ have two characteristic pairs at infinity, let $h_2$ be as in \cite[Definition~\OBpairs]{PaperI}, and let $p_Q$ be the point of $L_1$ through which the proper
transform of $D$ passes on $X_1$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:second-stage:a} There are local coordinates $(\xi_Q,\eta_Q)$ at $p_Q$ with
$L_1=\{\xi_Q=0\}$ in which the proper transform of $D$ has a parametrization
\[
  \xi_Q=\tau^{\gcd(r',r'')},\qquad \eta_Q=\sum_{i\ge q}c_i'\tau^i,\qquad c_q'\ne0,\qquad
  q=h_2-(r''-r'),
\]
and $\gcd(r',r'',q)=1$.
\item\label{lem:second-stage:b} The surface $X$ is obtained from the surface of the first modification by
the toric modification of \cref{subsec:toric} with respect to $(\xi_Q,\eta_Q)$, for the ray
$(\gcd(r',r''),q)$. This is the second modification. It creates the divisor $L_2$ of this ray, the linear
chain $\gQ$ between $L_1$ and $L_2$, and the linear chain $\gtwo$ between $L_2$ and the proper
transform of $\{\eta_Q=0\}$, which is a twig of $L$ at $L_2$. Their determinants are $d_Q=q$ and
$d_2=\gcd(r',r'')\ge2$.
\item\label{lem:second-stage:c} The curve $D$ meets $L$ in a single point $p$. It lies on
$L_2$ and on no other component of $L$, and $D$ is smooth at $p$ and transversal to $L_2$.
\item\label{lem:second-stage:d} The branch $\gQ\cup L_2\cup\gtwo$ of $L$ at $L_1$ is the
exceptional curve of the second modification. It can be contracted to the smooth point $p_Q$, and its
determinant is $1$.
\end{enumerate}
\end{lemma}

\subsection{Compactifications of the domain}\label{subsec:domain}

On the side of the domain, we use the compactifications of \cite{PaperI}.

\begin{definition}[{\cite[Definition~\OBcompactification]{PaperI}}]\label{def:compactification}
A \emph{compactification of $F$} is a triple $(\tX,X,f)$, where $\tX$ is a smooth projective
surface that contains the domain $\Cd$ as an open subset and $f\colon\tX\to X$ is a morphism
that extends $F$. Its \emph{boundary} $\tL=\tX\setminus\Cd$ must be a curve with simple normal
crossings. Let $(x_1,x_2)$ be polynomial coordinates of the domain, and
$\PPd\supset\Cd$ the corresponding projective plane. A compactification $(\tX,X,f)$ of $F$ is
\emph{regular with respect to $(x_1,x_2)$} if the identity of $\Cd$ extends to a morphism
$\sigma\colon\tX\to\PPd$.
\end{definition}

We write $\tL_\infty=f^{-1}(L)$, and $\tL_{FC}$ for the closure of $\tL\setminus\tL_\infty$. Let $\bar X$ be the
normalization of $X$ in the function field of the domain and $\bar f\colon\bar X\to X$ the induced
finite morphism, of degree $N$. The domain is an open subset of $\bar X$, and $\bar f$ is branched only
over $L\cup D$.

\begin{definition}[{\cite[Definition~\OBnormalized]{PaperI}}]\label{def:normalized}
Let $\hX\to\bar X$ be the minimal resolution of the singularities of $\bar X$
\cite[Chapter~III, (6.2)]{BHPV}, and $\hf\colon\hX\to X$ its composition with $\bar f$. The
\emph{minimal compactification} of $F$ is the triple $(\hX,X,\hf)$.
\end{definition}

We write $\hL=\hX\setminus\Cd$ and $\hL_\infty=\hf^{-1}(L)$. A component $E$ of $L$ is
\emph{unsplit} under $F$ if exactly one curve of $\bar X$ lies over $E$.

\begin{lemma}[The boundary, {\cite[Lemma~\OBcommon]{PaperI}}]\label{lem:common}
Let $(\tX,X,f)$ be a compactification of $F$. Then its boundary $\tL$ is a curve as in
\cref{subsec:determinants} \textup{(}a tree of smooth rational curves\textup{)}, and $\det\tL=-1$.
\end{lemma}

\begin{definition}[Orevkov maps, {\cite[Definition~\OBclass]{PaperI}}]\label{ass:class}
A non-injective Keller map $F$ is an \emph{Orevkov map} if the following conditions hold:
\begin{enumerate}[label=\textup{(\roman*)}, ref=\textup{(\roman*)}]
\item\label{ass:class:D} its branch curve $D$ has one place at infinity and two characteristic
pairs there, so that $X$, $L$ and the notation of \cref{subsec:range} are defined;
\item\label{ass:class:dic} $F$ has exactly one dicritical component, that is, exactly one of
the curves of $\bar X\setminus\Cd$ does not lie over $L$;
\item\label{ass:class:L1} $L_1$ is unsplit under $F$.
\end{enumerate}
\end{definition}

\begin{definition}[The shape of Orevkov's figures, {\cite[Definition~\OBshape]{PaperI}}]\label{def:shape}
For a compactification $(\tX,X,f)$ of $F$, we consider the following properties.
\begin{enumerate}[label=\textup{(Sh\arabic*)}, ref=\textup{(Sh\arabic*)}]
\item\label{ass:F1} \emph{The dicritical component.} The only component of $\tL_{FC}$ on which
$f$ is not constant is $\tD$. The map $f$ ramifies along $\tD$ with index $n$, and
$f|_{\tD}\colon\tD\to D$ has degree $m$. The curve $\tL_{FC}$ is a linear chain with end
$\tD$. The rest $H$ of it \textup{(}of determinant $d_H$, possibly empty\textup{)} is mapped to a
single point of $\Cr$. The curve $\tD$ meets $\tL_\infty$ in one point.
\item\label{ass:F2} \emph{Over $L_1$.} The only component of $\tL$ mapped onto $L_1$ is $\tL_1$.
The map $f$ ramifies along $\tL_1$ with index $n_1$, and $f|_{\tL_1}$ has degree $m_1$. Hence
$N=m_1n_1$.
\item\label{ass:F3} \emph{The points of $\tL_1$.} The points of $\tL_1$ over $p_R$, $p_D$, $p_Q$
and the ramification indices of $f|_{\tL_1}$ at them are the following. Over $p_R$, there are
$k_R$ points, all of index $d_R$. Over $p_D$, there are one point of index $\iota_D$ and $k_D$ points
of index $d_D$. Over $p_Q$, there are one point of index $\iota_Q$ and $k_Q$ points of index $1$.
\item\label{ass:F4} \emph{The branches at $\tL_1$.} At each point of \ref{ass:F3}, exactly one
branch of $\tL$ at $\tL_1$ is attached, and there are no other branches. The branches at the
points over $p_R$ and $p_D$ are linear chains, of determinant $\tilde d_D$ for the point of index
$\iota_D$ and of determinant $1$ for the others. The $k_Q$ branches at the points of index $1$
over $p_Q$ are linear chains of determinant $1$. The branch at the point of index $\iota_Q$, the
\emph{dicritical branch}, contains $\tL_2$ and $\tD$.
\item\label{ass:F5} \emph{Over $L_2$.} The only component of the dicritical branch mapped onto $L_2$
is $\tL_2$. The map $f$ ramifies along $\tL_2$ with index $n_2$, and $f|_{\tL_2}$ has degree
$m_2$. The part $\tilde\gamma_Q$ of $\tL$ between $\tL_1$ and $\tL_2$ is a linear chain of
determinant $\tilde d_Q$. The restriction $f|_{\tL_2}$ has ramification index $m_2$ at the point where
$\tL_2$ meets this chain, and this point is the only point of $\tL_2$ over $q_Q$.
\item\label{ass:F6} \emph{The branches at $\tL_2$.} The points of $\tL_2$ over $q_2$ are one
point of index $\iota_2$ and $k_2$ points of index $d_2$. The branches attached at them are linear
chains, of determinants $\tilde d_2$ and $1$ respectively. Among the points of $\tL_2$ over $p$,
exactly one \textup{(}of index $\iota_\Lambda$\textup{)} carries a branch, and this branch contains
$\tD$. The branches of $\tL$ at $\tL_2$ are these and the branch containing $\tL_1$.
\end{enumerate}
\begin{enumerate}[label=\textup{(Sh7$'$)}, ref=\textup{(Sh7$'$)}]
\item\label{ass:F7prime} \emph{The shape of the tree.} The part $\Lambda$ of $\tL$ between
$\tL_2$ and $\tD$ is a linear chain \textup{(}possibly empty\textup{)}, and the only vertices of
$\tL$ of valency at least $3$ are $\tL_1$ and $\tL_2$.
\end{enumerate}
\end{definition}

Properties \ref{ass:F1}--\ref{ass:F7prime} do not involve polynomial coordinates of the domain.
For a suitable labeling $\gR$, $\gD$ of the two twigs, the minimal compactification of an Orevkov map has all of them \textup{(}\cref{prop:shape}\textup{)}. The position of the line at infinity
depends on the coordinates, and so does whether the following property holds
\textup{(}\cref{thm:coordinates}\textup{)}.

\begin{definition}[{\cite[Definition~\OBFseven]{PaperI}}]\label{def:F7}
A compactification $(\tX,X,f)$ of $F$ has the property
\begin{enumerate}[label=\textup{(Sh7)}, ref=\textup{(Sh7)}]
\item\label{ass:F7} \emph{the position of $\tl$,} if it is regular with respect to polynomial
coordinates $(x_1,x_2)$ of the domain, it satisfies \ref{ass:F7prime}, and the proper transform
$\tl$ of the line at infinity is a component of the chain $\Lambda$.
\end{enumerate}
\end{definition}

\begin{lemma}[{\cite[Lemma~\OBtoric]{PaperI}}]\label{lem:toric}
Let $\mathcal F=(\mathbf v_0,\dots,\mathbf v_{r+1})$, $r\ge0$, be a fan that is unimodular with respect to $\Z^2$
\textup{(}\cref{subsec:toric}\textup{)}, $X_{\mathcal F}$
its toric surface and $E_0,\dots,E_{r+1}$ the divisors of its rays. The curves $E_1,\dots,E_r$ form a compact
linear chain of determinant $\mathbf v_0\wedge\mathbf v_{r+1}$
\cite[Proposition~1.5]{Orevkov2001}. Let $V$ be a neighborhood of $E_1\cup\dots\cup E_r$ and of
the points $E_0\cap E_1$, $E_r\cap E_{r+1}$ \textup{(}of the point $E_0\cap E_1$ if
$r=0$\textup{)} that is invariant under the action of the compact torus and meets $E_0$ and
$E_{r+1}$ in connected sets. Suppose that the
inclusion of $V^\circ=V\setminus(E_0\cup\dots\cup E_{r+1})$ into the torus $(\C^*)^2$ induces an
isomorphism of fundamental groups. Let $W$ be a connected normal surface and
$\varphi\colon W\to V$ a finite morphism of degree $N'$, unramified outside
$E_0\cup\dots\cup E_{r+1}$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:toric:a} $W$ is an open subset of the toric surface of the same cones with
respect to a sublattice $\Xi\subset\Z^2$ of index $N'$. Over each $E_i$, there is exactly one
curve $\tilde E_i$ of $W$. The ramification index $n_{\tilde E_i}$ of $\varphi$ along $\tilde E_i$ is
the positive integer for which $n_{\tilde E_i}\mathbf v_i$ generates $\langle\mathbf v_i\rangle\cap\Xi$,
and $\tilde E_i\to E_i$ has degree $N'/n_{\tilde E_i}$.
\item\label{lem:toric:d} The singular points of $W$ lie over the points $E_i\cap E_{i+1}$. The
minimal resolution of the singularities of $W$ is an open subset of the toric surface, with
respect to $\Xi$, of the fan obtained by subdividing each cone of $\mathcal F$ minimally with
respect to $\Xi$. In it, the proper transforms of $\tilde E_0,\dots,\tilde E_{r+1}$ are smooth, the
part between $\tilde E_0$ and $\tilde E_{r+1}$ is a linear chain, and the union of $\tilde E_0$,
of this chain and of $\tilde E_{r+1}$ has simple normal crossings.
\end{enumerate}
\end{lemma}

\begin{proposition}[The shape of the boundary, {\cite[Proposition~\OBshapeprop]{PaperI}}]\label{prop:shape}
Let $F$ be an Orevkov map. Then the boundary $\hL$ of the minimal compactification
$(\hX,X,\hf)$ has simple normal crossings, so that $(\hX,X,\hf)$ is a compactification of $F$.
It satisfies \ref{ass:F1} and \ref{ass:F2}. For a suitable labeling $\gR$, $\gD$ of the two twigs
of $L$ at $L_1$, it satisfies \ref{ass:F3}--\ref{ass:F6} and
\ref{ass:F7prime}.
\end{proposition}

\begin{definition}[{\cite[Definition~\OBdata]{PaperI}}]\label{def:data}
The \emph{numerical data} of an Orevkov map are the topological degree $N$ and the following
integers, attached to the minimal compactification $(\hX,X,\hf)$.
\begin{itemize}
\item $n$, $m$, $d_H$ in \ref{ass:F1}; $n_1$, $m_1$ in \ref{ass:F2}; $k_R$, $\iota_D$, $k_D$, $\iota_Q$,
$k_Q$ in \ref{ass:F3}; $n_2$, $m_2$ in \ref{ass:F5}; $\iota_2$, $k_2$, $\iota_\Lambda$ in \ref{ass:F6}.
\item The determinants $d_R$, $d_D$, $d_2'$, $d_2$, $d_Q$ of $\gR$, of $\gD$, of the branch of
$L$ at $L_2$ containing $L_1$, of $\gtwo$, and of $\gQ$ (\cref{subsec:range}).
\item The determinants $\tilde d_D$, $\tilde d_2$, $\tilde d_Q$ in \ref{ass:F4}, \ref{ass:F6}, \ref{ass:F5}.
\item The determinant $\tilde d_1'$ of the branch of $\hL_\infty$ at $\tL_1$ that contains $\tL_2$,
and the determinant $d_\Lambda$ of the chain $\Lambda$ between $\tL_2$ and $\tD$, both in
\ref{ass:F7prime}.
\item The determinant $d_\infty=\det\hL_\infty$.
\end{itemize}
\end{definition}

\begin{lemma}[{\cite[Lemma~\OBpositive]{PaperI}}]\label{lem:positive}
The numerical data of an Orevkov map other than $d_\infty$ are positive integers, and $d_\infty$ is a
negative integer. Moreover, $k_D\ge1$, $k_Q\ge1$, $k_2\ge1$, $d_R\ge2$, $d_D\ge2$ and $d_\infty\le-2$.
\end{lemma}

\begin{proposition}[{\cite[Proposition~\OBrelations]{PaperI}}]\label{prop:relations}
Let $F$ be an Orevkov map.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{prop:relations:a} The numerical data satisfy the relations
\cite[(8)--(15)]{Orevkov2001}: the relations \eqref{eq:O8} and \eqref{eq:O9} of
\cref{subsec:range}, and
\begin{gather}
  d_\infty\tilde d_Q=\tilde d_1'-d_\Lambda\tilde d_D\tilde d_2 , \tag{Or10}\label{eq:O10}\\
  d_D=\iota_D\tilde d_D,\quad d_2=\iota_2\tilde d_2,\quad
  \frac{\tilde d_Q}{d_Q}=\frac{n_1}{m_2}=\frac{n_2}{\iota_Q},\quad
  d_\Lambda=\frac{n_2}{m}=\frac{n}{\iota_\Lambda} , \tag{Or11}\label{eq:O11}\\
  k_Rd_R=\iota_D+k_Dd_D=\iota_Q+k_Q=m_1,\qquad \iota_2+k_2d_2=m_2 , \tag{Or12}\label{eq:O12}\\
  \iota_Q=k_D+k_R;\qquad \iota_\Lambda=k_2+1 , \tag{Or13}\label{eq:O13}\\
  -\frac{\tilde d_D\tilde d_1'}{d_\infty}=\frac{n_1}{m_1}\cdot\frac{d_Rd_D}{1},\qquad
  \frac{\tilde d_2\tilde d_Qd_\Lambda}{\tilde d_1'}=\frac{n_2}{m_2}\cdot\frac{d_Qd_2}{1} , \tag{Or14}\label{eq:O14}\\
  -d_\infty=d_H+n . \tag{Or15}\label{eq:O15}
\end{gather}
\item\label{prop:relations:D2} $\tilde d_2\ge2$.
\item\label{prop:relations:T} The branch of $\hL$ at $\tL_2$ that contains $\tL_1$ has
determinant $d_T=1$.
\item\label{prop:relations:kappa} $\kappa=d_Q-d_2(d_R+d_D)\le-1$. The determinant $d_A$ of the
branch of $\hL$ at $\tL_2$ that contains $\tD$ is
\[
  d_A=-\tilde d_2-n_2\kappa=\frac{d_\Lambda-d_H\tilde d_2}{n+d_H}\le0 .
\]
\end{enumerate}
\end{proposition}

\subsection{The line at infinity of the domain}\label{subsec:line-setting}

Let $(x_1,x_2)$ be polynomial coordinates of the domain and $\tl$ the line at infinity of the
corresponding projective plane $\PPd$. We write $\tl$ also for its proper transform in a
compactification of $F$ that is regular with respect to $(x_1,x_2)$. Let $G\in\C[x_1,x_2]$ be a non-constant polynomial. The \emph{points at infinity} of $G$ with
respect to $(x_1,x_2)$ are the points in which the closure in $\PPd$ of a fiber of $G$ meets
$\tl$. They are the zeros on $\tl$ of the homogeneous part of highest degree of $G$, so they do not
depend on the fiber. Thus $G$ has \emph{two points at infinity} if its part of highest degree is
a product of powers of two linear forms that are not proportional, and \emph{one point at
infinity} if it is a power of a linear form. This is the terminology of
\cite[(11.22), (18.14)]{Abhyankar1977}.

\begin{theorem}[The line at infinity, {\cite[Theorem~\OBcoordinates]{PaperI}}]\label{thm:coordinates}
Let $F=(P,Q)$ be an Orevkov map. There are polynomial coordinates of the domain with respect to
which $P$ has two points at infinity, for instance coordinates in which the degree of $P$ is
minimal.
\end{theorem}

\begin{lemma}[The compactification associated with the coordinates, {\cite[Lemma~\OBlemY]{PaperI}}]\label{lem:Y}
Let $F$ be an Orevkov map and $(x_1,x_2)$ polynomial coordinates of the domain. Blow up the
center of the valuation $\ord_{\tl}$ on $\hX$ if it is a point, then its center on the new
surface if it is a point, and so on.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:Y:a} This process stops after finitely many steps, at a surface $Y$ on which the
center of $\ord_{\tl}$ is a curve $\tl$. With the composition $f_Y\colon Y\to X$ of $Y\to\hX$
and $\hf$, the triple $(Y,X,f_Y)$ is a compactification of $F$ that is regular with respect to
$(x_1,x_2)$. Every compactification of $F$ that is regular with respect to $(x_1,x_2)$ is
obtained from $Y$ by blow-ups at points of the boundary.
\item\label{lem:Y:b} Each center of the blow-ups that compose $Y\to\hX$ is a point of $\Lambda$,
or the point $\tL_2\cap\tD$ if $\Lambda$ is empty, or a point of an exceptional curve over such a
point. The exceptional curves of $Y\to\hX$ are contracted by $f_Y$ to the point $p$. If
$Y=\hX$, then $\tl$ is a component of $\Lambda$.
\item\label{lem:Y:c} The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every center of the blow-ups that compose $Y\to\hX$ is an intersection point of two
components of the boundary.
\item The curve $\tl$ lies on the path that joins $\tL_2$ to $\tD$ in the dual graph of the
boundary $\tL_Y$ of $Y$.
\item The triple $(Y,X,f_Y)$ satisfies \ref{ass:F1}--\ref{ass:F7}.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proposition}[{\cite[Proposition~\OBtwopoints]{PaperI}}]\label{prop:two-points}
Let $F=(P,Q)$ be an Orevkov map, $(x_1,x_2)$ polynomial coordinates of the domain, and
$(Y,X,f_Y)$ the associated compactification, with $\sigma\colon Y\to\PPd$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}, start=2]
\item\label{prop:two-points:b} The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}, ref=\textup{(\roman*)}]
\item\label{prop:two-points:i} The polynomial $P$ has two points at infinity.
\item\label{prop:two-points:iii} The triple $(Y,X,f_Y)$ satisfies \ref{ass:F1}--\ref{ass:F7}.
\end{enumerate}
\item\label{prop:two-points:c} If $P$ has only one point at infinity, then $\tl$ has valency $1$
in $\tL_Y$, it does not lie on the path that joins $\tL_2$ to $\tD$, and $\sigma$ has only one
center on $\tl$.
\end{enumerate}
\end{proposition}

The following consequence is not stated in \cite{PaperI}.

\begin{lemma}\label{lem:line-chain}
Let $F=(P,Q)$ be an Orevkov map, let $(x_1,x_2)$ be polynomial coordinates of the domain in which
$P$ has two points at infinity, and let $Y$ be as in \cref{lem:Y}. Then the boundary of $Y$ is
obtained from $\hL$ by replacing $\Lambda$ by a linear chain $\Lambda_Y$ between $\tL_2$ and $\tD$, of
which $\tl$ is a component. The composition $Y\to\hX$ of the blow-ups of \cref{lem:Y} is an
isomorphism outside $\Lambda_Y$.
\end{lemma}

\begin{proof}
By \cref{prop:two-points}\ref{prop:two-points:b}, $(Y,X,f_Y)$ satisfies
\ref{ass:F1}--\ref{ass:F7}. So, by \cref{lem:Y}\ref{lem:Y:b},\,\ref{lem:Y:c}, every center of the
blow-ups that compose $Y\to\hX$ is an intersection point of two components of the boundary. It
lies on $\Lambda$, is $\tL_2\cap\tD$ if $\Lambda$ is empty, or lies on an exceptional curve over
such a point. Let $\Lambda'$ be the linear chain $\tL_2\cup\Lambda\cup\tD$. By \ref{ass:F7prime}, a
component of $\Lambda$ meets only its neighbors in $\Lambda'$. Blowing up the intersection point of
two neighbors in a linear chain inserts the exceptional curve between them. By induction, each
center is such a point, and the boundary of $Y$ is $\hL$ with $\Lambda$ replaced by the linear
chain $\Lambda_Y$ of the proper transform of $\Lambda$ and the exceptional curves. The morphism
$Y\to\hX$ is an isomorphism outside $\Lambda_Y$, and $\tl$ is a component of $\Lambda_Y$ by
\ref{ass:F7}.
\end{proof}

\section{The contracted boundary and its determinants}\label{sec:boundary}

This section studies a contraction of the boundary of the minimal compactification, the contracted
boundary, and draws from it \cref{thm:coprime}, the places where general fibers meet the boundary,
and the degrees in suitable coordinates. Throughout the section, $F$ is an Orevkov map, and
$(\hX,X,\hf)$ is its minimal compactification \textup{(}\cref{def:normalized}\textup{)}.
By \cref{prop:shape}, it is a compactification of $F$ that satisfies \ref{ass:F1}--\ref{ass:F6} and \ref{ass:F7prime}. By \cref{lem:common}, its
boundary $\hL$ is a tree of smooth rational curves with $\det\hL=-1$. Moreover, $-d_\infty=d_H+n$
\eqref{eq:O15}. No polynomial coordinates of the domain are chosen, except in
Subsection~\ref{subsec:line}.

\subsection{The contracted compactification}\label{subsec:reduced}

The contraction of the boundary needs that the curves to be contracted have a negative definite
intersection matrix. The following lemma derives this from the sign of a determinant, without a
birational morphism that contracts the curves.

\begin{lemma}\label{lem:hodge}
Let $W$ be a smooth projective surface, let $C_1,\dots,C_r$ be distinct irreducible curves on
$W$, and suppose that $\det\|-C_i\cdot C_j\|>0$. Then the intersection matrix
$\|C_i\cdot C_j\|$ is negative definite.
\end{lemma}

\begin{proof}
Let $V$ be the $\mathbb{Q}$-vector space with basis $C_1,\dots,C_r$, with the intersection form.
The form is non-degenerate, because its determinant is not zero. Let $\mathcal{A}$ be an ample
divisor on $W$. By the Hodge index theorem \cite[Chapter~V, Theorem~1.9]{Hartshorne1977}, a divisor
$\mathcal D$ with $\mathcal D\cdot\mathcal{A}=0$ is numerically equivalent to zero or satisfies
$\mathcal D^2<0$. In both cases, $\mathcal D^2\le0$, and this extends to divisors with rational
coefficients.

Suppose that some $\mathcal D\in V$ has $\mathcal D^2>0$. Then $\mathcal D\cdot\mathcal{A}\ne0$,
and $V$ is the orthogonal direct sum of $\mathbb{Q}\mathcal D$ and $\mathcal D^\perp$. For
$\mathcal D'\in\mathcal D^\perp$, put $\lambda=(\mathcal D'\cdot\mathcal{A})/(\mathcal D\cdot\mathcal{A})$
and $\mathcal D''=\mathcal D'-\lambda\mathcal D$. Then $\mathcal D''\cdot\mathcal{A}=0$, so
$0\ge\mathcal D''^2=\mathcal D'^2+\lambda^2\mathcal D^2\ge\mathcal D'^2$. Hence the form is negative
semidefinite on $\mathcal D^\perp$. It is non-degenerate there, so it is negative definite on
$\mathcal D^\perp$. Thus the form on $V$ has one positive and $r-1$ negative squares, and the sign of
$\det\|C_i\cdot C_j\|$ is $(-1)^{r-1}$. Then $\det\|-C_i\cdot C_j\|=(-1)^r\det\|C_i\cdot C_j\|<0$,
contrary to the assumption. Therefore $\mathcal D^2\le0$ for all $\mathcal D\in V$, and a negative semidefinite
form that is non-degenerate is negative definite.
\end{proof}

We state the construction of the contracted compactification for a surface with a chosen set of
boundary curves, the named curves below, because we apply it to the minimal compactification
\textup{(}\cref{def:reduced}\textup{)} and, in \cref{rem:with-line}, to a regular one. Let $W_0$ be
a smooth projective surface that contains the domain $\Cd$ as an open subset and whose
\emph{boundary} $\partial W_0=W_0\setminus\Cd$ is a curve as in \cref{subsec:determinants}
\textup{(}a tree of smooth rational curves\textup{)} with $\det\partial W_0=-1$. Suppose that some
components of $\partial W_0$, at least one, are called \emph{named} and the others \emph{unnamed},
and that
\begin{enumerate}[label=\textup{(Rd\arabic*)}, ref=\textup{(Rd\arabic*)}]
\item\label{hyp:R1} every unnamed component has valency at most $2$ in $\partial W_0$;
\item\label{hyp:R2} every connected component of the union of the unnamed components has positive
determinant.
\end{enumerate}
By \ref{hyp:R1}, a connected component $\mathsf U$ of the union of the unnamed components is a linear
chain, and the components of $\partial W_0$ outside $\mathsf U$ that meet $\mathsf U$ are named. As
$\partial W_0$ is a tree that contains a named curve, there are one or two such components. Hence
either $\mathsf U$ is a branch of $\partial W_0$ at a named curve $t$, attached to $t$ at one of its
ends, or $\mathsf U$ is the linear chain that joins two named curves $s$ and $t$ \textup{(}without
$s$ and $t$\textup{)}. If $W$ is obtained from $W_0$ by contracting unnamed components of the
boundary, its \emph{boundary} $\partial W$ is the image of $\partial W_0$. We keep the names of the
named curves for their images and call the other components of $\partial W$ unnamed.

\begin{lemma}\label{lem:reduced}
Let $W_0$ and its named curves be as above. Starting from $W_0$, contract unnamed $(-1)$-curves
of the boundary one at a time, as long as there is one, and let $\pi\colon W_0\to \tX_0$ be the
composite of these contractions. Put $\partial \tX_0=\pi(\partial W_0)$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:reduced:a} $\tX_0$ is a smooth projective rational surface, and
$\tX_0\setminus\partial \tX_0=\Cd$. The components of $\partial \tX_0$ are smooth rational curves,
any two of which meet transversally in at most one point, no three through one point, and the
dual graph is a tree. Its unnamed components have valency at most $2$.
\item\label{lem:reduced:b} Let $\mathsf U$ be one of the following: $\partial W_0$; a branch of
$\partial W_0$ at a curve $t$ that is not contracted by $\pi$ \textup{(}for instance at a named
curve\textup{)}; a linear chain of unnamed curves of $\partial W_0$ that joins two named curves
$s$, $t$, without $s$ and $t$.
Then the curves of $\mathsf U$ not contracted by $\pi$ form, respectively, $\partial \tX_0$; a branch of
$\partial \tX_0$ at $t$, or the empty curve; the chain of $\partial \tX_0$ joining $s$ and $t$,
possibly empty. This curve has determinant $\det\mathsf U$. Every branch of $\partial \tX_0$ at a named
curve arises in this way. In particular, $\det\partial \tX_0=-1$.
\item\label{lem:reduced:c} On $W_0$, on $\tX_0$ and on every surface $W$ in between, the
intersection form is negative definite on the span of the unnamed components of the boundary.
The unnamed components of $\partial \tX_0$ have self-intersection at most $-2$. If $\mathsf U$ as in
\ref{lem:reduced:b} is a linear chain of unnamed curves with $\det\mathsf U=1$, then $\pi$
contracts all curves of $\mathsf U$.
\item\label{lem:reduced:d} $\tX_0$ and $\pi$ do not depend on the order of the contractions.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:reduced:a} For $W_0$, the properties of \ref{lem:reduced:a} hold by assumption and by
\ref{hyp:R1}. Let $C$ be an unnamed $(-1)$-curve of $\partial W$. By Castelnuovo's theorem
\cite[Chapter~V, Theorem~5.7]{Hartshorne1977}, its contraction is a smooth projective surface, and
it is an isomorphism outside $C\subset\partial W$. As $\partial W$ is connected and contains a
named curve, $C$ has one or two neighbors, and their images are smooth. If there are two, they
meet transversally at the image point of $C$, through which no other component passes, and they
did not meet before, because the dual graph is a tree. So the image of $\partial W$ is again a
tree as in \ref{lem:reduced:a}, and no valency increases. The surface $\tX_0$ contains $\Cd$ as
an open subset, hence is rational.

\ref{lem:reduced:b} In each of the three cases, no component of $\partial W_0$ that is not in
$\mathsf U$ but meets $\mathsf U$ is contracted by $\pi$. Indeed, there is no such component if
$\mathsf U=\partial W_0$, only $t$ for a branch at $t$, and only $s$ and $t$ for a chain joining them.
We follow $\mathsf U$ along the sequence of contractions and show that this property passes to its
images. Let $C$ be the next curve to be contracted. If $C\notin\mathsf U$, then $C$ does not meet
$\mathsf U$, because $C$ is contracted by $\pi$. So the contraction is an isomorphism near $\mathsf U$.
If $C\in\mathsf U$, a curve outside $\mathsf U$ that meets the image of $\mathsf U$ after the contraction of
$C$ met a curve of $\mathsf U$ before, possibly $C$. So the property persists. If $C\in\mathsf U$ and
$C$ meets another curve of $\mathsf U$, then $\mathsf U$ is the blow-up of its image at the image point
of $C$, which lies on one or two curves of the image, with $C$ added. By
\cref{lem:det}\ref{lem:det:d}, the determinant does not change. If $C\in\mathsf U$ meets no other
curve of $\mathsf U$, then $\mathsf U=C$ and the image is empty, of determinant $1=\det C$. A branch at
$t$ stays connected and attached to $t$ at one point, and a linear chain stays a linear chain,
because $C$ has valency at most $2$. Every branch of $\partial \tX_0$ at a named curve $t$ contains
the image of a curve of $\partial W_0$ that lies in a branch of $\partial W_0$ at $t$. For
$\mathsf U=\partial W_0$, we get $\det\partial \tX_0=\det\partial W_0=-1$.

\ref{lem:reduced:c} Let $W$ be $W_0$, $\tX_0$ or a surface in between. Let $\mathsf U$ be a connected
component of the union of the unnamed components of $\partial W_0$. As shown before
\cref{lem:reduced}, it is a branch at a named curve or a linear chain joining two named curves. By
the proof of \ref{lem:reduced:b}, applied to the contractions that lead from $W_0$ to $W$, the
curves of $\mathsf U$ that are not contracted in $W$ form a connected curve $\mathsf U_W$ with
$\det\mathsf U_W=\det\mathsf U$, or the empty curve. Moreover, $\det\mathsf U>0$ by \ref{hyp:R2}.
Only unnamed curves are contracted, so every unnamed component of $\partial W$ lies in one of the
curves $\mathsf U_W$. Different curves $\mathsf U_W$ are disjoint. Indeed, a contraction makes two
curves meet only if both met the contracted curve, and this curve meets only curves of its own
$\mathsf U_W$ and named curves. By \cref{lem:hodge}, the intersection matrix of each $\mathsf U_W$ is negative
definite, and the spans of different $\mathsf U_W$ are orthogonal. This proves the first statement.
In particular, every unnamed component of $\partial \tX_0$ has negative self-intersection. Its
self-intersection is not $-1$, since no unnamed $(-1)$-curve is left, so it is at most $-2$. If
$\mathsf U$ is a linear chain of unnamed curves with $\det\mathsf U=1$, then by \ref{lem:reduced:b} the
curves of $\mathsf U$ not contracted by $\pi$ form a linear chain of unnamed curves of determinant
$1$ in $\partial \tX_0$, whose self-intersections are at most $-2$. By
\cref{lem:det}\ref{lem:det:e}, this chain is empty.

\ref{lem:reduced:d} On every intermediate surface $W$, two distinct unnamed $(-1)$-curves $C$,
$C'$ of $\partial W$ are disjoint, since otherwise $(C+C')^2\ge0$, against \ref{lem:reduced:c}. So
the image of $C'$ after contracting $C$ is an unnamed $(-1)$-curve, and contracting $C$ and then
$C'$ gives the same surface over $W$ as the other order. Each contraction lowers the number of
components of the boundary. By induction on this number, all maximal sequences of contractions
from $W$ end at the same surface over $W$. Indeed, two of them that start with $C$ and $C'$ can
both be continued through the surface obtained by contracting $C$ and $C'$. For $W=W_0$, this
is \ref{lem:reduced:d}.
\end{proof}

We apply \cref{lem:reduced} to the minimal compactification $W_0=\hX$, with boundary $\hL$. The
curves $\tL_1$, $\tL_2$ and $\tD$ are called \emph{named}, and the other components of $\hL$ are
\emph{unnamed}. The line at infinity of the domain plays no role. Condition \ref{hyp:R1} is part of
\ref{ass:F7prime}. By \ref{ass:F1}, \ref{ass:F4}--\ref{ass:F6} and \ref{ass:F7prime}, the
connected components of the union of the unnamed curves of $\hL$, as far as they are not empty,
are the following:
\begin{itemize}
\item the branches of $\hL$ at $\tL_1$ other than the dicritical branch, which are linear
chains of determinants $1$ and $\tilde d_D$;
\item the chain between $\tL_1$ and $\tL_2$, of determinant $\tilde d_Q$;
\item the branches at $\tL_2$ that contain neither $\tL_1$ nor $\tD$, which are linear chains
of determinants $\tilde d_2$ and $1$;
\item the chain $\Lambda$ between $\tL_2$ and $\tD$, of determinant $d_\Lambda$;
\item the chain $H$, of determinant $d_H$.
\end{itemize}
These numbers are positive \textup{(}\cref{lem:positive}\textup{)}, so \ref{hyp:R2} holds.

\begin{definition}\label{def:reduced}
The surface $\tX_0$ obtained from the minimal compactification $\hX$ by \cref{lem:reduced}, with
the named curves $\tL_1$, $\tL_2$, $\tD$, is the \emph{contracted compactification} of the domain,
and $\partial \tX_0=\pi(\hL)$ is its boundary. We have $\tX_0\setminus\partial \tX_0=\Cd$. The surface
depends only on $F$. The boundary $\partial \tX_0$ has the shape
\[
  \tilde\gamma^0_D-\tL_1-\tilde\gamma^0_Q-\tL_2-\Lambda^0-\tD-H^0,\qquad \tL_2-\tilde\gamma^0_2 ,
\]
where $\tilde\gamma^0_D$, $\tilde\gamma^0_Q$, $\tilde\gamma^0_2$, $\Lambda^0$, $H^0$ are linear chains of unnamed curves, possibly
empty, whose self-intersections are at most $-2$. The chain $\tilde\gamma^0_D$ is a twig at $\tL_1$, $\tilde\gamma^0_Q$
joins $\tL_1$ and $\tL_2$, $\tilde\gamma^0_2$ is a twig at $\tL_2$, $\Lambda^0$ joins $\tL_2$ and $\tD$, and $H^0$
is a twig at $\tD$. Moreover, the following hold.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{def:reduced:a} $\det\tilde\gamma^0_D=\tilde d_D$, $\det\tilde\gamma^0_Q=\tilde d_Q$, $\det\tilde\gamma^0_2=\tilde d_2$, $\det H^0=d_H$.
\item\label{def:reduced:b} The branches of $\partial \tX_0$ at $\tL_1$ are $\tilde\gamma^0_D$ \textup{(}if it is
not empty\textup{)} and the branch containing $\tL_2$. We write $\tilde d^{\,0}_1$ for the determinant of the
latter.
\item\label{def:reduced:c} The branches at $\tL_2$ are the chain $\tilde\gamma^0_D\cup\tL_1\cup\tilde\gamma^0_Q$, of
determinant $1$, the chain $\tilde\gamma^0_2$, and the branch $\Lambda^0\cup\tD\cup H^0$ containing $\tD$. We write
$d^{\,0}_A$ for the determinant of the latter.
\item\label{def:reduced:d} The branches at $\tD$ are the branch containing $\tL_2$, of determinant
$d_\infty$, and $H^0$ \textup{(}if it is not empty\textup{)}, of determinant $d_H$.
\item\label{def:reduced:e} $\det\partial \tX_0=-1$, and the chain $\Lambda^0$ joining
$\tL_2$ and $\tD$ has determinant $d_\Lambda$.
\end{enumerate}
A chain of unnamed curves in $\partial \tX_0$ is empty if and only if its determinant is $1$
(\cref{lem:det}\ref{lem:det:e}). In particular, $\Lambda^0$ is empty if and only if $d_\Lambda=1$, and
then $\tL_2$ meets $\tD$. If $\tilde\gamma^0_D$ is not empty, we write $w_1,\dots,w_s$ for its vertices,
numbered from the side of $\tL_1$, so that $w_s$ is its end, and $\tilde d^{\,0\prime}_D=\det(\tilde\gamma^0_D\setminus w_1)$
\textup{(}$\tilde d^{\,0\prime}_D=1$ if $s=1$\textup{)}.
\end{definition}

\begin{proof}[Proof of the statements in \cref{def:reduced}]
By \ref{ass:F3} and the list before \cref{def:reduced}, $\hL$ has the shape of the statement with
$\tilde\gamma_D$, $\tilde\gamma_Q$, $\tilde\gamma_2$, $\Lambda$, $H$ in place of $\tilde\gamma^0_D$,
$\tilde\gamma^0_Q$, $\tilde\gamma^0_2$, $\Lambda^0$, $H^0$. It also has $k_R+k_Q+k_D$ further chains of
determinant $1$ at $\tL_1$ and $k_2$ at $\tL_2$. Here, $\tilde\gamma_D$ and $\tilde\gamma_2$ are the chains attached at
the points of index $\iota_D$ over $p_D$ and $\iota_2$ over $q_2$, and $H$ is a twig at $\tD$ by
\ref{ass:F1}. Each chain at $\tL_1$ or $\tL_2$ is attached at one of its ends, since an inner
vertex that also met $\tL_1$ or $\tL_2$ would have valency $3$, against \ref{ass:F7prime}. All
these chains consist of unnamed curves.

By \cref{lem:reduced}\ref{lem:reduced:c}, applied to the branches of determinant $1$ at $\tL_1$
and $\tL_2$, these branches are contracted by $\pi$. By \cref{lem:reduced}\ref{lem:reduced:b},
applied to the branches $\tilde\gamma_D$, $\tilde\gamma_2$, $H$ and to the chains
$\tilde\gamma_Q$, $\Lambda$, the remaining curves form chains $\tilde\gamma^0_D$, $\tilde\gamma^0_Q$, $\tilde\gamma^0_2$, $\Lambda^0$,
$H^0$ of the stated shape, with $\det\tilde\gamma^0_D=\tilde d_D$, $\det\tilde\gamma^0_Q=\tilde d_Q$, $\det\tilde\gamma^0_2=\tilde d_2$,
$\det H^0=d_H$. Their self-intersections are at most $-2$ by
\cref{lem:reduced}\ref{lem:reduced:c}. This proves the shape and \ref{def:reduced:a}, and
\ref{def:reduced:b} follows.

\ref{def:reduced:c} The branch of $\partial \tX_0$ at $\tL_2$ containing $\tL_1$ is what remains of
the branch of $\hL$ at $\tL_2$ containing $\tL_1$, that is, $\tilde\gamma^0_D\cup\tL_1\cup\tilde\gamma^0_Q$. Its
determinant is $1$ by \cref{prop:relations}\ref{prop:relations:T} and
\cref{lem:reduced}\ref{lem:reduced:b}.

\ref{def:reduced:d} The branch of $\hL$ at $\tD$ containing $\tL_2$ is $\hL_\infty$, of
determinant $d_\infty$ (\cref{def:data}), and the other is $H$.

\ref{def:reduced:e} The equality $\det\partial \tX_0=-1$ is \cref{lem:reduced}\ref{lem:reduced:b}.
The chain $\Lambda$ of $\hL$ joining $\tL_2$ and $\tD$ has determinant $d_\Lambda$
(\cref{def:data}), and \cref{lem:reduced}\ref{lem:reduced:b} preserves this determinant.

The surface $\tX_0$ depends only on $F$, because $\hX$ does and, by
\cref{lem:reduced}\ref{lem:reduced:d}, the order of the contractions does not matter.
\end{proof}

By \cref{prop:relations}\ref{prop:relations:D2}, $\det\tilde\gamma^0_2=\tilde d_2\ge2$, so the chain $\tilde\gamma^0_2$ is not
empty. The determinants of the branches of $\partial \tX_0$ at $\tL_1$ and $\tL_2$ that are not
among the numerical data are determined by them as follows.

\begin{lemma}\label{lem:weights}
The integers $\tilde d^{\,0}_1$ and $d^{\,0}_A$ satisfy
\begin{equation}\label{eq:weights}
  d_\infty d^{\,0}_A=d_H\tilde d_2-d_\Lambda,\qquad \tilde d^{\,0}_1=\tilde d_D\tilde d_2d^{\,0}_A-\tilde d_Q,\qquad d_\infty\tilde d^{\,0}_1=d_H\tilde d_D\tilde d_2^2-\tilde d_1' .
\end{equation}
\end{lemma}

\begin{proof}
We apply \cref{lem:det}\ref{lem:det:c} in $\partial \tX_0$, whose determinant is $-1$, to two pairs
of vertices joined by a linear chain. The determinants of the branches are those of
\cref{def:reduced}.
\begin{itemize}
\item $\tL_2$ and $\tD$, joined by the chain $\Lambda^0$ of determinant $d_\Lambda$. At $\tL_2$, the
branch containing $\Lambda^0$ has determinant $d^{\,0}_A$, and the others have determinants $1$ and
$\tilde d_2$. At $\tD$, the branch containing $\Lambda^0$ has determinant $d_\infty$, and the other has
determinant $d_H$. Hence $-d_\Lambda=d^{\,0}_Ad_\infty-\tilde d_2\,d_H$, that is, $d_\infty d^{\,0}_A=d_H\tilde d_2-d_\Lambda$.
\item $\tL_1$ and $\tL_2$, joined by the chain $\tilde\gamma^0_Q$ of determinant $\tilde d_Q$. At $\tL_1$, the
branch containing $\tilde\gamma^0_Q$ has determinant $\tilde d^{\,0}_1$, and the other has determinant $\tilde d_D$ (if
$\tilde\gamma^0_D$ is empty, $\tilde d_D=1$ and there is no other branch). At $\tL_2$, the branch containing
$\tilde\gamma^0_Q$ has determinant $1$, and the others have determinants $\tilde d_2$ and $d^{\,0}_A$. Hence
$-\tilde d_Q=\tilde d^{\,0}_1-\tilde d_D\tilde d_2d^{\,0}_A$.
\end{itemize}
Finally, by \eqref{eq:O10}, $d_\infty\tilde d_Q=\tilde d_1'-d_\Lambda\tilde d_D\tilde d_2$, so
\[
  d_\infty\tilde d^{\,0}_1=\tilde d_D\tilde d_2\,d_\infty d^{\,0}_A-d_\infty\tilde d_Q=\tilde d_D\tilde d_2(d_H\tilde d_2-d_\Lambda)-\tilde d_1'+d_\Lambda\tilde d_D\tilde d_2
  =d_H\tilde d_D\tilde d_2^2-\tilde d_1' . \qedhere
\]
\end{proof}

\begin{remark}\label{rem:named-curves}
The unnamed components of $\partial \tX_0$ have self-intersection at most $-2$, but the named
curves need not have negative self-intersection. For instance, if $d_\Lambda=1$ and $d_H=1$, then
$\Lambda^0$ and $H^0$ are empty, the branch of $\partial \tX_0$ at $\tL_2$ that contains $\tD$ is $\tD$
itself, and $\tD^2=-d^{\,0}_A=(\tilde d_2-1)/(n+1)>0$ by \eqref{eq:weights}. Nothing below uses the sign
of the self-intersection numbers of $\tL_2$ and $\tD$.
\end{remark}

\subsubsection*{Notation on $\tX_0$}
For a component $C$ of $\partial \tX_0$, let $C^*$ be its dual
\textup{(}\cref{subsec:determinants}, as $\det\partial\tX_0=-1$\textup{)}. Its coefficient at a
component $t$ is $\ell(C,t)$ (\cref{lem:dual}). Since $\tX_0\setminus\partial \tX_0=\Cd$ has
trivial Picard group, the components of $\partial \tX_0$ generate $\Pic \tX_0$
\cite[Chapter~II, Proposition~6.5]{Hartshorne1977}, and they are linearly independent, because
their intersection matrix is unimodular. So every divisor class of $\tX_0$ is a unique integral
combination of the components of $\partial \tX_0$.

Let $K$ be a canonical divisor of $\tX_0$. Every component $C$ of $\partial \tX_0$ is a smooth
rational curve (\cref{def:reduced}), so $K\cdot C=-2-C^2$ by adjunction.

Since the Jacobian determinant of $F$ is a non-zero constant, $dP$ and $dQ$ vanish nowhere on
$\Cd$, so every fiber of $P$ and of $Q$ is a smooth curve. For general $c\in\C$, the function
$Q-c$ does not vanish identically on any component of $\partial \tX_0$. So its divisor on $\tX_0$ is
\[
  \operatorname{div}(Q-c)=Z_Q-(Q)_\infty,\qquad (Q)_\infty=\sum_C\mult_C(Q)_\infty\,C,
\]
where $Z_Q$ is the closure in $\tX_0$ of the fiber $Q^{-1}(c)$ and $(Q)_\infty$, the \emph{polar divisor} of
$Q$, is an effective divisor supported on $\partial \tX_0$ that does not depend on $c$. Its coefficient
$\mult_C(Q)_\infty$ at a component $C$ is $\max(0,-\ord_CQ)$. In the same
way, $\operatorname{div}(P-c)=Z_P-(P)_\infty$ with $(P)_\infty=\sum_C\mult_C(P)_\infty\,C$. In particular, $Z_Q$ and $(Q)_\infty$,
and $Z_P$ and $(P)_\infty$, are linearly equivalent.

\subsection{Proof of \texorpdfstring{\cref{thm:coprime}}{Theorem 1.1}}\label{subsec:coprime}

The proof applies \cref{lem:det}\ref{lem:det:b} to the edge at which each twig of the contracted
boundary is attached.

\begin{proof}[Proof of \cref{thm:coprime}]
The numbers $d^{\,0}_A$ and $\tilde d^{\,0}_1$ are determinants of branches, hence integers, and by
\eqref{eq:weights} and \eqref{eq:O15} they are given by the formulas of \cref{thm:coprime}.

Let $\mathsf Y$ be one of the twigs $\tilde\gamma^0_D$, $\tilde\gamma^0_2$, $H^0$ of $\partial \tX_0$, attached to the named
curve $t=\tL_1$, $\tL_2$, $\tD$ respectively, and assume that $\det\mathsf Y\ge2$, so that
$\mathsf Y$ is not empty. Let $y$ be the vertex of $\mathsf Y$ that meets $t$ and
$d'_{\mathsf Y}=\det(\mathsf Y\setminus y)$. \Cref{lem:det}\ref{lem:det:b}, applied to the edge joining $t$ and
$y$, gives
\[
  -1=\det\mathsf Y\cdot\det(\partial \tX_0\setminus\mathsf Y)-d'_{\mathsf Y}\cdot\Pi_t ,
\]
where $\Pi_t$ is the product of the determinants of the branches at $t$ other than $\mathsf Y$. By
\cref{def:reduced}, $\Pi_t$ is $\tilde d^{\,0}_1$ for $t=\tL_1$, $1\cdot d^{\,0}_A=d^{\,0}_A$ for $t=\tL_2$, and $d_\infty$
for $t=\tD$. Hence $\det\mathsf Y$ and $\Pi_t$ are coprime, which gives the following.
\begin{itemize}
\item If $\tilde d_D\ge2$, then $\gcd(\tilde d_D,\tilde d^{\,0}_1)=1$. Since $\tilde d^{\,0}_1\equiv-\tilde d_Q\pmod{\tilde d_D}$ by
\eqref{eq:weights}, this is the same as $\gcd(\tilde d_D,\tilde d_Q)=1$.
\item If $\tilde d_2\ge2$, then $\gcd(\tilde d_2,d^{\,0}_A)=1$.
\item If $d_H\ge2$, then $\gcd(d_H,d_\infty)=1$. Since $-d_\infty=d_H+n$, this is the same as $\gcd(d_H,n)=1$.
\end{itemize}
If $\tilde d_D=1$, $\tilde d_2=1$ or $d_H=1$, the corresponding greatest common divisor is $1$, because one of
its arguments is.
\end{proof}

\subsection{The places of the fibers of \texorpdfstring{$P$}{P} and \texorpdfstring{$Q$}{Q}}\label{subsec:places}

The following lemma determines where the closures of general fibers of the two components of the
Orevkov map meet the boundary of the contracted compactification, and with which intersection
numbers.

\begin{lemma}\label{lem:places}
Assume that the chain $\tilde\gamma^0_D$ is not empty, with end $w_s$. For general $c\in\C$, the
following hold.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:places:a} $Z_Q$ meets $\partial \tX_0$ in one point of $w_s$, with $Z_Q\cdot w_s=1$,
in $k_D$ distinct points of $\tL_1$, transversally, and in $md_Rd_2$ distinct points of $\tD$,
transversally, and nowhere else.
\item\label{lem:places:b} $Z_P$ meets $\partial \tX_0$ in $k_R$ distinct points of $\tL_1$,
transversally, and in $md_Dd_2$ distinct points of $\tD$, transversally, and nowhere else.
\item\label{lem:places:c} The points of $Z_Q\cap w_s$, of $Z_Q\cap\tL_1$, of $Z_P\cap\tL_1$, of
$Z_Q\cap\tD$ and of $Z_P\cap\tD$ lie
on no other component of $\partial \tX_0$. In particular, the points of $Z_Q\cap\tL_1$ and of
$Z_P\cap\tL_1$ are different from the points where $\tilde\gamma^0_D$ and $\tilde\gamma^0_Q$ \textup{(}$\tL_2$ if $\tilde\gamma^0_Q$
is empty\textup{)} meet $\tL_1$.
\end{enumerate}
\end{lemma}

We recall from \cref{sec:setting} the facts on the range that the proof uses. Let $\bar X$,
$\bar f$ and $\psi\colon\hX\to\bar X$ be as in \cref{def:normalized} and the paragraph after
\cref{def:compactification}, so that $\hf=\bar f\circ\psi$. The map $\psi$ contracts exactly the
curves contracted by $\hf$. The curve $D$ meets $L$ only in the point $p$ of $L_2$
\textup{(}\cref{lem:second-stage}\ref{lem:second-stage:c}\textup{)}. For $E\in\{E_R,E_D\}$, let $q_E$ be the
only point where $E$ meets another component of $L$. It does not lie on $D$. By
\cref{lem:first-stage}\ref{lem:first-stage:c} and the choice of $(u,v)$ in \cref{subsec:range}, the
closure in $X$ of the line $\{v=c\}$ meets $L$ in one point $p_c$ of $E_D\setminus \{q_{E_D}\}$. This point
lies on no other component of $L$, and the closure is smooth and transversal to $E_D$ there. The same holds for
$\{u=c\}$ and $E_R$. The lines $\{v=c\}$ meet $D$ in $d_Rd_2$ points and the lines $\{u=c\}$ in
$d_Dd_2$ points \textup{(}\cref{lem:first-stage}\ref{lem:first-stage:b}\textup{)}.

\begin{proof}[Proof of \cref{lem:places}]
\emph{Step 1 (the curves over $E_R$ and $E_D$).} Let $\gamma$ be $\gR$ or $\gD$, attached at
$p_\gamma\in\{p_R,p_D\}$, with end curve $E$. Let $\mathbf v_0,\dots,\mathbf v_{r+1}$ be the
rays of the toric neighborhood $V_\gamma$ of $\gamma$ \cite[Definition~\OBneighborhoods]{PaperI},
so that $E$ is the divisor of $\mathbf v_r$, and let $E'$ be the divisor of $\mathbf v_{r+1}$,
which is not a component of $L$. A point $q$ of $E\setminus\{q_E\}$ lies on no other component of
$L$ and is different from $p$. By \cite[Lemma~\OBlocalboundary\,(b)]{PaperI}, $\bar X$ is smooth
over $q$, and no curve of $\hX$ is contracted to a point over $q$. Each point $\zeta$ of $\bar X$
over $q$ lies on exactly one curve $C$ of $\bar X$ over $L$, which is smooth at $\zeta$, and
$\bar f|_C$ is unramified at $\zeta$. Let $V_q$ be a small bidisc around $q$ with coordinates
$(\xi,\eta)$ in which $E=\{\eta=0\}$. As $q\notin D$, the map $\bar f$ is unramified over
$V_q\setminus E$, and $\pi_1(V_q\setminus E)=\Z$. The connected component of $\bar f^{-1}(V_q)$
that contains $\zeta$ is normal, so its part over $V_q\setminus E$ is connected. By the uniqueness
of the normalization, this component is a bidisc on which
$\bar f(\tilde\xi,\tilde\eta)=(\tilde\xi,\tilde\eta^{n_C})$, with $C=\{\tilde\eta=0\}$, where $n_C$ is
the ramification index of $\bar f$ along $C$. Hence $\psi$ is an isomorphism over a neighborhood of
$\bar f^{-1}(E\setminus\{q_E\})$. Moreover, every curve $C$ of $\bar X$ over $E$ is unramified over
$E\setminus\{q_E\}\cong\C$. As $\C$ is simply connected, $\bar f|_C\colon C\to E$ has degree $1$.

By \cite[Lemma~\OBcanonical\,(b)]{PaperI}, a point $z$ of $\tL_1$ over $p_\gamma$ lies over exactly
one connected component $W$ of $\bar f^{-1}(V_\gamma)$. The branch $\Psi$ of $\hL$ at $z$ consists
of the curves of $\hX$ over the components of $\gamma$ in $W$ and of the exceptional curves of
$\psi$ over the singular points of $W$. By \cref{lem:toric}\ref{lem:toric:a}, $W$ contains exactly
one curve over $E$. Every curve of $\hL$ mapped onto $E$ lies over some $W$. By
\cref{lem:toric}\ref{lem:toric:a} and \ref{ass:F2}, this $W$ contains the germ of $\psi(\tL_1)$ at a
point $z'$ over $p_\gamma$, so the curve lies in the branch at $z'$. Hence $\Psi$ contains exactly one
curve $C_\Psi$ mapped onto $E$, the map $\hf|_{C_\Psi}\colon C_\Psi\to E$ is an isomorphism, and no
other curve of $\hL$ is mapped onto $E$. Over $W$, the surface $\hX$ is the minimal resolution of
$W$. By \cref{lem:toric}\ref{lem:toric:d}, it lies in the toric surface of a fan that
subdivides the cones of $\mathbf v_0,\dots,\mathbf v_{r+1}$, and the divisors of consecutive rays
of this fan meet \textup{(}\cref{subsec:toric}\textup{)}. So the curves of $\Psi$ beyond $C_\Psi$
are the divisors of the rays strictly between $\mathbf v_r$ and $\mathbf v_{r+1}$. They are
exceptional curves of $\psi$ over the point of $W$ over $E\cap E'$, which is a point of
$E\setminus\{q_E\}$. There are no such curves, so $C_\Psi$ is the end of $\Psi$ away from $\tL_1$.

We apply this with \ref{ass:F3} and \ref{ass:F4}. Over $E_D$, we get one curve
$C_0\subset\tilde\gamma_D$ and one curve $C_j$ in each of the $k_D$ branches $\Psi_j$ of
determinant $1$ attached at the points of index $d_D$ over $p_D$. Over $E_R$, we get one curve
$C_j^R$ in each of the $k_R$ branches $\Psi_j^R$ of determinant $1$ attached at the
points over $p_R$. In particular, no curve of $\tilde\gamma_D$ is mapped onto $E_R$.

\emph{Step 2 (the closures of the fibers).} We consider $Q$. Let $\ell_c$ be the closure in $X$ of the line
$\{v=c\}$, so that the closure $Z'$ of the fiber $Q^{-1}(c)$ in $\hX$ is the closure of
$\hf^{-1}(\ell_c)\cap\Cd$. Since $\ell_c\cap L=\{p_c\}$,
\[
  Z'\cap\hL\subset \hf^{-1}(p_c)\cup\bigl(Z'\cap(\tD\cup H)\bigr).
\]
For general $c$, $\ell_c$ does not pass through the point $\hf(H)\in\Cr$ by \ref{ass:F1}, so
$Z'\cap H=\emptyset$.

Let $\zeta\in\bar X$ be a point over $p_c$. By Step 1, $\bar X$ is smooth at $\zeta$, and $\zeta$
lies on exactly one curve $C$ of $\bar X$ over $L$, which lies over $E_D$. As $p_c\notin D$, no
other curve of $\bar f^{-1}(L\cup D)$ passes through $\zeta$. Again by Step 1,
$\bar f(\tilde\xi,\tilde\eta)=(\tilde\xi,\tilde\eta^{n_C})$ near $\zeta$ with $C=\{\tilde\eta=0\}$. In the coordinates $(\xi,\eta)$, the
curve $\ell_c$ is near $p_c$ a smooth curve $\{\xi=h(\eta)\}$, transversal to $E_D=\{\eta=0\}$. Its
preimage $\{\tilde\xi=h(\tilde\eta^{n_C})\}$ is a smooth local branch transversal to $C$. Hence the closure $\psi(Z')$ of the fiber in $\bar X$ is, near
each point over $p_c$, one smooth local branch meeting the curve over $E_D$ transversally. Since
$\bar f|_{C}$ has degree $1$, each curve over $E_D$ contains exactly one point over $p_c$.

Now consider $Z'\cap\tD$.
The curve $\ell_c$ meets $D$ in the $d_Rd_2$ points in which the line $\{v=c\}$ meets the branch
curve. None of them lies on $L$, since $D\cap L=\{p\}$ and $p\notin E_D$. The map
$\hf|_{\tD}\colon\tD\to D$ is a finite map of degree $m$ between curves by \ref{ass:F1}, and we
are in characteristic $0$, so it is unramified over all but finitely many points of $D$. The
points of $\tD$ that lie on another component of $\hL$, on a curve contracted by $\hf$ or on another
component of $\hf^{-1}(D)$, or at which $\hf|_{\tD}$ is ramified, are finitely many, and so are
their images. For general $c$, the $d_Rd_2$ points of $\ell_c\cap D$ avoid these images, they are
distinct smooth points of $D$, and $\ell_c$ is transversal to $D$ at them. Over each of them, there
are exactly $m$ points of $\tD$.
Near each of these, $\hf$ is finite and ramified only along $\tD$, with index $n$
by \ref{ass:F1}. Moreover, $\hf|_{\tD}$ is a local isomorphism there. So, as in Step 1,
$\hf(\tilde\xi,\tilde\eta)=(\tilde\xi,\tilde\eta^n)$ in suitable coordinates with $\tD=\{\tilde\eta=0\}$. Hence $Z'$ meets $\tD$ in
$md_Rd_2$ distinct points, transversally, and these points lie on no other component of $\hL$ and
on no curve contracted by $\pi$.

\emph{Step 3 (the closure $Z'$ and the boundary).} By Steps 1 and 2,
$Z'$ meets $\hL$ exactly in the following points:
\begin{itemize}
\item one point on each of the curves $C_0,C_1,\dots,C_{k_D}$, where $Z'$ is smooth
and transversal to that curve and no other component of $\hL$ passes;
\item $md_Rd_2$ points of $\tD$, where $Z'$ meets $\tD$ transversally and no other component
of $\hL$ passes.
\end{itemize}
By Step 1, the curves $C_0$ and $C_j$ are the ends of the chains $\tilde\gamma_D$ and
$\Psi_j$. Since $\pi^{-1}(\partial \tX_0)=\hL$, we have
$Z_Q\cap\partial \tX_0=\pi(Z'\cap\hL)$, and for every component $C'$ of $\partial \tX_0$
\[
  Z_Q\cdot C'=Z'\cdot\pi^*C'
\]
by the projection formula, since $\pi^*Z_Q-Z'$ is supported on curves contracted by $\pi$.

\emph{Step 4 (the curves $C_0,\dots,C_{k_D}$).} Let $\Psi$ be $\tilde\gamma_D$ or one of the
chains $\Psi_j$, with end $C_\Psi$, which is $C_0$ or $C_j$. If $\pi$ does not contract $C_\Psi$,
then $\Psi=\tilde\gamma_D$, because $\pi$ contracts the chains $\Psi_j$ of unnamed curves of
determinant $1$ \textup{(}\cref{lem:reduced}\ref{lem:reduced:c}\textup{)}. Then $C_0$ becomes the
end $w_s$ of $\tilde\gamma^0_D$. The point of $Z'\cap C_0$ lies on no other component of $\hL$, so
$\pi$ is an isomorphism near it, and $Z_Q$ meets $w_s$ there transversally. Otherwise, let
$\mathsf T$ be the connected component of the union of the curves contracted by $\pi$ that
contains $C_\Psi$. It does not contain $\tL_1$, so it is a terminal part of $\Psi$, and the curve
$t$ adjacent to it is not contracted. For $\Psi_j$, $t$ is $\tL_1$. For $\tilde\gamma_D$, the
curve $t$ exists because $\tilde\gamma^0_D$ is not empty, and it becomes the end $w_s$ of
$\tilde\gamma^0_D$, because the curves beyond it are contracted. So $\mathsf T$ is mapped to a
smooth point of $\pi(t)$ that lies on no other component of $\partial \tX_0$. The curve of
$\mathsf T$ adjacent to $t$ meets $t$ in one point transversally, and the end of $\mathsf T$ is
$C_\Psi$. By \cref{lem:multiplicity}, the coefficient of $C_\Psi$ in $\pi^*\pi(t)$ is
$\det(\emptyset)=1$. Its coefficient in $\pi^*C'$ is $0$ for every other component $C'$ of
$\partial \tX_0$, since $\pi(\mathsf T)\notin C'$. The points $z_j=\pi(\Psi_j)$ are distinct, and
they differ from the points where $\tilde\gamma^0_D$ and $\tilde\gamma^0_Q$ \textup{(}or
$\tL_2$\textup{)} meet $\tL_1$. Indeed, the branches of $\hL$ at $\tL_1$ are attached at distinct
points, and $\pi$ is injective on $\tL_1$, because it maps the smooth curve $\tL_1$ birationally
onto a smooth curve.

\emph{Step 5 (conclusion).} By Steps 3 and 4, for a component $C'$ of $\partial \tX_0$ the number $Z'\cdot
\pi^*C'$ is the sum of the contributions of the points of $Z'\cap\hL$, each equal to the
coefficient of the curve through the point. This gives $Z_Q\cdot\tL_1=k_D$, with
$Z_Q\cap\tL_1=\{z_1,\dots,z_{k_D}\}$, and $Z_Q\cdot w_s=1$, with $Z_Q\cap w_s$ one point. It also
gives $Z_Q\cdot\tD=md_Rd_2$, with $md_Rd_2$ distinct points of $Z_Q\cap\tD$. No other component of
$\hL$ passes through the corresponding points of $Z'\cap\tD$, so $\pi$ is an isomorphism
near them, and the points of $Z_Q\cap\tD$ lie on no other component of $\partial \tX_0$. Finally,
$Z_Q\cdot C'=0$ for every other component $C'$, which $Z_Q$ therefore does not meet. Since the
local intersection numbers at the $k_D$ points of $Z_Q\cap\tL_1$ are positive and add up to $k_D$,
each is $1$, and $Z_Q$ meets $\tL_1$ transversally. This proves \ref{lem:places:a}, and Step 4
gives \ref{lem:places:c} for $Z_Q$.

For $P$, Steps 2--5 apply with $u$, $E_R$, $d_Dd_2$ and the curves $C_1^R,\dots,C_{k_R}^R$ in
place of $v$, $E_D$, $d_Rd_2$ and $C_0,\dots,C_{k_D}$. No curve of $\tilde\gamma_D$ is mapped onto
$E_R$ \textup{(}Step 1\textup{)}, so the case $\Psi=\tilde\gamma_D$ of Step 4 does not occur. This
proves \ref{lem:places:b} and \ref{lem:places:c} for $Z_P$.
\end{proof}

\subsection{Coordinates in which \texorpdfstring{$P$}{P} has two points at infinity}\label{subsec:line}

This subsection locates the line at infinity of suitable polynomial coordinates relative to the
contracted compactification, and computes the degrees of the components of the Orevkov map in these
coordinates. The surface $\tX_0$ and the divisors on it do not involve polynomial coordinates of the
domain. The degree of a polynomial does. In this subsection, $(x_1,x_2)$ are polynomial coordinates
of the domain in which $P$ has two points at infinity. Such coordinates exist by
\cref{thm:coordinates}. Let $(Y,X,f_Y)$ be as in \cref{lem:Y}, and let
$\pi_Y\colon Y\to \tX_0$ be the composition of the blow-ups $Y\to\hX$ of \cref{lem:Y} with $\pi$. By \cref{lem:line-chain}, the boundary $\partial Y=Y\setminus\Cd$ is obtained from
$\hL$ by replacing $\Lambda$ by a linear chain $\Lambda_Y$ between $\tL_2$ and $\tD$ that contains
the proper transform $\tl$ of the line at infinity, and $Y\to\hX$ is an isomorphism outside
$\Lambda_Y$. Hence the components of $\partial Y$ outside $\Lambda_Y$ are the proper transforms of
the components of $\hL$ outside $\Lambda$. They meet each other as in $\hL$, and those other than
$\tL_2$ and $\tD$ have the same self-intersection numbers as in $\hX$. As $Y$ is regular with
respect to $(x_1,x_2)$, we have $\det\partial Y=-1$, and the two branches of $\partial Y$ at $\tl$
have determinant $1$ \textup{(}\cref{prop:O-proclaim}\ref{prop:O-proclaim:a},
\ref{prop:O-proclaim:b}\textup{)}. One of them contains $\tL_2$, and the other contains $\tD$ and
$H$. For a component $C$ of $\partial \tX_0$, we write $C_Y$ for its proper transform in $Y$,
and we write $\ell_Y(s,t)$ for the numbers $\ell(s,t)$ of \cref{subsec:determinants} in the tree
$\partial Y$. The degree of a polynomial $h\ne0$ in the coordinates $(x_1,x_2)$ is $-\ord_{\tl}(h)$.

\begin{lemma}\label{lem:line}
With the notation of Subsection~\ref{subsec:line}, the following hold.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:line:a} For a component $C$ of $\partial \tX_0$, the divisor $\pi_Y^*(C^*)$ is the dual
$C_Y^*$ of $C_Y$ in $\partial Y$. Hence, for a divisor $\mathcal D$ supported on
$\partial \tX_0$, the coefficient of $\pi_Y^*\mathcal D$ at $\tl$ is
$\sum_C(\mathcal D\cdot C)\,\ell_Y(C_Y,\tl)$, the sum over the components $C$ of $\partial \tX_0$.
\item\label{lem:line:b} $\ell_Y(\tL_1,\tl)=\tilde d_D\tilde d_2$ and $\ell_Y(\tD,\tl)=d_H$. If $\tilde\gamma^0_D$
is not empty, then $\ell_Y(w_{j,Y},\tl)=\tilde d_2\cdot\det[w_{j+1},\dots,w_s]$ for $1\le j\le s$
\textup{(}the determinant is $1$ for $j=s$\textup{)}.
\item\label{lem:line:c} The image $\pi_Y(\tl)$ is contained in the chain $\Lambda^0$ if $\Lambda^0$ is not empty,
and it is the point $\tL_2\cap\tD$ of $\tX_0$ if $\Lambda^0$ is empty.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:line:a} The morphism $\pi_Y$ is birational and restricts to the identity of $\Cd$, so the
preimage of $\partial \tX_0$ is $\partial Y$. Hence $\pi_Y^*(C^*)$ is supported on $\partial Y$. For
a component $C'$ of $\partial Y$, the projection formula gives
$\pi_Y^*(C^*)\cdot C'=C^*\cdot \pi_{Y*}C'$, where $\pi_{Y*}C'$ is the component $\pi_Y(C')$ of
$\partial \tX_0$ if $\pi_Y$ does not contract $C'$, and $0$ otherwise. Hence
$\pi_Y^*(C^*)\cdot C'$ is $1$ for $C'=C_Y$ and $0$ for the other components, and
$\pi_Y^*(C^*)=C_Y^*$, because $\det\partial Y=-1$. A divisor $\mathcal D$ supported on $\partial \tX_0$
equals $\sum_C(\mathcal D\cdot C)\,C^*$, since both sides have the same intersection numbers with the
components of $\partial \tX_0$ and $\det\partial \tX_0=-1$. The coefficient of $C_Y^*$ at $\tl$ is
$\ell_Y(C_Y,\tl)$ by \cref{lem:dual}.

\ref{lem:line:b} We use the description of $\hL$ in the proof of \cref{def:reduced}, which holds
for $\partial Y$ with $\Lambda_Y$ in place of $\Lambda$. The path from $\tD$ to $\tl$ in
$\partial Y$ consists of $\tD$, of components of $\Lambda_Y$ and of $\tl$. Removing its vertices
leaves $H$, of determinant $d_H$, and the branch of $\partial Y$ at $\tl$ that contains $\tL_2$, of
determinant $1$. Hence $\ell_Y(\tD,\tl)=d_H$.

Let $\tilde\gamma_D=(t_1,\dots,t_r)$, numbered from $\tL_1$. Let $t$ be $\tL_1$ or a curve $t_i$,
and let $\Psi_t$ be $\tilde\gamma_D$ for $t=\tL_1$ and the chain $(t_{i+1},\dots,t_r)$ for
$t=t_i$. The path from $t$ to $\tl$ consists of $t_i,\dots,t_1$ if $t=t_i$, and of $\tL_1$, the
chain $\tilde\gamma_Q$, $\tL_2$, components of $\Lambda_Y$ and $\tl$. Removing its vertices leaves
$\Psi_t$, branches of determinant $1$ at $\tL_1$ and at $\tL_2$, the twig $\tilde\gamma_2$ of
determinant $\tilde d_2$, and the branch at $\tl$ that contains $\tD$, of determinant $1$. Hence
$\ell_Y(t,\tl)=\tilde d_2\det\Psi_t$, which is $\tilde d_D\tilde d_2$ for $t=\tL_1$. For
$w_{j,Y}=t_i$, the chain $\Psi_t$ is a branch of $\hL$ at the curve $t_i$, which $\pi$ does not
contract. By \cref{lem:reduced}\ref{lem:reduced:b}, its determinant is that of the branch
$(w_{j+1},\dots,w_s)$ of $\partial \tX_0$ at $w_j$. Hence
$\ell_Y(w_{j,Y},\tl)=\tilde d_2\cdot\det[w_{j+1},\dots,w_s]$.

\ref{lem:line:c} By \cref{lem:Y}\ref{lem:Y:b}, the image of $\tl$ in $\hX$ is contained in $\Lambda$,
or it is the point $\tL_2\cap\tD$ of $\hX$ if $\Lambda$ is empty. The curves of $\Lambda$ that $\pi$
does not contract form $\Lambda^0$ \textup{(}\cref{def:reduced}\textup{)}, and a connected union of
curves of $\Lambda$ contracted by $\pi$ is mapped to the point in which its two neighbors in the
chain $\tL_2\cup\Lambda^0\cup\tD$ meet. If $\Lambda^0$ is not empty, one of these neighbors is a curve of
$\Lambda^0$, so $\pi(\Lambda)=\Lambda^0$. If $\Lambda^0$ is empty, the two neighbors are $\tL_2$ and $\tD$.
\end{proof}

\begin{remark}[The degrees]\label{rem:degrees}
Assume that the chain $\tilde\gamma^0_D$ is not empty, with end $w_s$. Then the polar divisors of $P$ and $Q$
on $\tX_0$ are
\[
  (P)_\infty=k_R\,\tL_1^*+md_Dd_2\,\tD^*,\qquad (Q)_\infty=w_s^*+k_D\,\tL_1^*+md_Rd_2\,\tD^* .
\]
Indeed, $(P)_\infty\sim Z_P$ has the intersection numbers of \cref{lem:places} with the components
of $\partial \tX_0$, and a divisor $\mathcal D$ supported on $\partial \tX_0$ equals
$\sum_C(\mathcal D\cdot C)\,C^*$, as $\det\partial \tX_0=-1$. The same holds for $Q$. This does
not involve coordinates of the domain.

Now let $(x_1,x_2)$ be polynomial coordinates in which $P$ has two points at infinity, as in this
subsection. Then
\[
  \deg P=k_R\tilde d_D\tilde d_2+m\,d_Hd_Dd_2,\qquad \deg Q=k_D\tilde d_D\tilde d_2+\tilde d_2+m\,d_Hd_Rd_2 .
\]
The divisor of $P-c$ on $Y$ is $\pi_Y^*Z_P-\pi_Y^*(P)_\infty$. By \cref{lem:places}, $Z_P$ meets
$\partial \tX_0$ only in points of $\tL_1$ and of $\tD$ that lie on no other component of
$\partial \tX_0$. So it does not meet $\pi_Y(\tl)$ \textup{(}\cref{lem:line}\ref{lem:line:c}\textup{)},
and $\tl$ is not a component of $\pi_Y^*Z_P$. Hence $\deg P=-\ord_{\tl}(P-c)$ is the coefficient of
$\pi_Y^*(P)_\infty$ at $\tl$, which is $k_R\,\ell_Y(\tL_1,\tl)+md_Dd_2\,\ell_Y(\tD,\tl)$ by
\cref{lem:line}\ref{lem:line:a}. The values of these numbers are given by
\cref{lem:line}\ref{lem:line:b}. The same argument applies to $Q$, with
$\ell_Y(w_{s,Y},\tl)=\tilde d_2$. For $m=1$, these are the formulas \cite[(16)]{Orevkov2001}. For
$m\ge2$, the printed formulas \cite[(16)]{Orevkov2001} lack the factor $m$ in the terms $d_Hd_Dd_2$
and $d_Hd_Rd_2$. By the relations of \cref{prop:relations}\ref{prop:relations:a}, the two degrees
are also $md_Dd_2(n+2d_H)$ and $md_Rd_2(n+2d_H)$ \cite[Proposition~\OBdegrees]{PaperI}. In particular,
$\deg P:\deg Q=d_D:d_R$. In polynomial coordinates in which $P$ has only one point at infinity,
$\tl$ is not a component of the chain between $\tL_2$ and $\tD$
\textup{(}\cref{prop:two-points}\ref{prop:two-points:c}\textup{)}, and this computation does not
apply.
\end{remark}

\begin{remark}[The boundary with the line at infinity]\label{rem:with-line}
In the coordinates of this subsection, \cref{lem:reduced} applies also to $W_0=Y$ with the four
named curves $\tL_1$, $\tL_2$, $\tl$, $\tD$. Condition \ref{hyp:R1} holds because $(Y,X,f_Y)$
satisfies \ref{ass:F7}. The connected components of the union of the unnamed curves of
$\partial Y$ are those listed before \cref{def:reduced}, with $\Lambda$ replaced by the two parts
of $\Lambda_Y$ between $\tL_2$ and $\tl$ and between $\tl$ and $\tD$. The branches of
$\partial Y$ at $\tL_2$ and at $\tD$ that contain $\tl$ are obtained from the corresponding
branches of $\hL$ by blow-ups, so their determinants are $d^{\,0}_A$ and $d_\infty$
\textup{(}\cref{lem:det}\ref{lem:det:d}, \cref{lem:reduced}\ref{lem:reduced:b}\textup{)}. As the
branches at $\tl$ have determinant $1$, \cref{lem:det}\ref{lem:det:c} gives, for the two parts of
$\Lambda_Y$, the determinants
\[
  \tilde d_2-d^{\,0}_A\qquad\text{and}\qquad d_H-d_\infty .
\]
The number $d^{\,0}_A$ is the determinant $d_A\le0$ of
\cref{prop:relations}\ref{prop:relations:kappa}, because \cref{lem:reduced}\ref{lem:reduced:b}
preserves the determinant of the branch at $\tL_2$ that contains $\tD$. So both determinants are at least $2$, and
\ref{hyp:R2} holds. The surface $\tX_0^{l}$ obtained in this way has the boundary
\[
  \tilde\gamma^0_D-\tL_1-\tilde\gamma^0_Q-\tL_2-\Lambda^l_{\tL_2}-\tl-\Lambda^l_{\tD}-\tD-H^0,\qquad \tL_2-\tilde\gamma^0_2 ,
\]
where $\Lambda^l_{\tL_2}$ and $\Lambda^l_{\tD}$ are non-empty linear chains of curves of self-intersection at most $-2$
with $\det\Lambda^l_{\tL_2}=\tilde d_2-d^{\,0}_A$ and $\det\Lambda^l_{\tD}=d_H-d_\infty$.
The two branches at $\tl$ have determinant $1$, because those of $\partial Y$ do and
\cref{lem:reduced}\ref{lem:reduced:b} preserves the determinants of the branches at the named
curve $\tl$.
The other statements of \cref{def:reduced} hold with the same proof, with $\Lambda^l_{\tL_2}\cup\tl\cup\Lambda^l_{\tD}$ in
place of $\Lambda^0$. Only the determinant $d_\Lambda$ of the chain $\Lambda^l_{\tL_2}\cup\tl\cup\Lambda^l_{\tD}$ needs another
argument, because \cref{lem:reduced}\ref{lem:reduced:b} does not apply to a chain that contains
the named curve $\tl$. This chain is obtained from $\Lambda$ by blow-ups and by contractions of
$(-1)$-curves, which do not change the determinant
\textup{(}\cref{lem:det}\ref{lem:det:d}\textup{)}. This is the weighted tree of
\cite[Fig.~6]{Orevkov2001}, including the vertex $\tl$, with the twigs of determinant $1$
contracted.

The surface $\tX_0^{l}$ depends on the coordinates, but $\tX_0$ does not. The surface $\tX_0$ is
obtained from $\tX_0^{l}$ by contracting, as long as there is one, a $(-1)$-curve of the chain
$\Lambda^l_{\tL_2}\cup\tl\cup\Lambda^l_{\tD}$. Indeed, \cref{lem:reduced} applies to $Y$ with the three named curves
$\tL_1$, $\tL_2$, $\tD$ as well, since the chain $\Lambda_Y$ has determinant $d_\Lambda$ by
\cref{lem:det}\ref{lem:det:d}. By \cref{lem:reduced}\ref{lem:reduced:d}, the result does not
depend on the order of the contractions. So one may contract first the exceptional curves of
$Y\to\hX$ and then those of $\pi$, which gives $\tX_0$, or first the curves contracted on the way to
$\tX_0^{l}$. The contractions that remain after $\tX_0^{l}$ take place in the chain
$\Lambda^l_{\tL_2}\cup\tl\cup\Lambda^l_{\tD}$, because the other unnamed curves of $\partial \tX_0^{l}$ have
self-intersection at most $-2$ and do not meet this chain. In particular, the chains $\tilde\gamma^0_D$,
$\tilde\gamma^0_Q$, $\tilde\gamma^0_2$, $H^0$ and the curve $\tL_1$ are the same on $\tX_0^{l}$ and on $\tX_0$, with the same
self-intersection numbers.
\end{remark}

\section{The pencil}\label{sec:pencil}

In this section, we show that, under the hypotheses of \cref{thm:pencil}, the boundary of the
contracted compactification $\tX_0$ carries an effective divisor $G$ with the shape of a fiber. We
then show that $|G|$ is a pencil with a section in the boundary, and that $P$ and $Q$ have a
single pole on its general fiber.

\subsection{Divisors of fiber type in a tree}\label{subsec:fiber-type}

This subsection proves the facts about divisors with the shape of a fiber that do not depend on
the map, and constructs a pencil from such a divisor.
The lemma below on subtrees of $\partial \tX_0$ uses only that $\partial \tX_0$ is a tree of curves
meeting transversally in at most one point. In this subsection, $W$ denotes a smooth
projective surface over $\C$.

\begin{definition}\label{def:fiber-type}
An effective divisor $G\ne0$ on $W$ is \emph{of fiber type} if
\begin{enumerate}[label=\textup{(\roman*)}, ref=\textup{(\roman*)}]
\item the support of $G$ is a tree of smooth rational curves, that is, any two of its components
meet transversally in at most one point, no three of them pass through one point, and the dual
graph is a tree;
\item\label{def:fiber-type:orth} $G\cdot C=0$ for every component $C$ of $G$.
\end{enumerate}
\end{definition}

By \ref{def:fiber-type:orth}, $G^2=0$ for a divisor of fiber type.

We first consider subtrees of the boundary $\partial \tX_0$ of \cref{def:reduced}. For a set
$\mathsf S$ of components of $\partial \tX_0$ we write $V_{\mathsf S}$ for the $\mathbb{Q}$-vector space with basis
$\mathsf S$, equipped with the intersection form.

\begin{lemma}\label{lem:semidefinite}
Let $\mathsf S$ be a connected subtree of $\partial \tX_0$, and let $G$ be a divisor supported on
$\mathsf S$ such that its coefficient $\mu_C$ at every component $C$ of $\mathsf S$ is positive and
$G\cdot C=0$ for every component $C$ of $\mathsf S$. Then every $\mathcal D$ in
$V_{\mathsf S}$ satisfies
\[
  \mathcal D^2=-\sum_{\{C,C'\}}\mu_C\mu_{C'}\Bigl(\frac{\mult_C\mathcal D}{\mu_C}-\frac{\mult_{C'}\mathcal D}{\mu_{C'}}\Bigr)^2 ,
\]
the sum being over the pairs of components of $\mathsf S$ that meet. In particular, the
intersection form on $V_{\mathsf S}$ is negative semidefinite with radical $\mathbb{Q}G$.
\end{lemma}

\begin{proof}
For a component $C$ of $\mathsf S$, the equality $G\cdot C=0$ reads $-C^2\mu_C=\sum_{C'}\mu_{C'}$, the sum
being over the components $C'$ of $\mathsf S$ that meet $C$, since two components of $\partial \tX_0$
meet transversally in at most one point \textup{(}\cref{lem:reduced}\ref{lem:reduced:a}\textup{)}. Multiplying by $(\mult_C\mathcal D)^2/\mu_C$ and summing
over $C$ gives
\[
  -\sum_C(\mult_C\mathcal D)^2C^2=\sum_{\{C,C'\}}\Bigl((\mult_C\mathcal D)^2\frac{\mu_{C'}}{\mu_C}+(\mult_{C'}\mathcal D)^2\frac{\mu_C}{\mu_{C'}}\Bigr).
\]
Since
$\mathcal D^2=\sum_C(\mult_C\mathcal D)^2C^2+2\sum_{\{C,C'\}}\mult_C\mathcal D\cdot\mult_{C'}\mathcal D$, this gives the formula. Its right-hand side is
at most $0$, and it vanishes if and only if $\mult_C\mathcal D/\mu_C=\mult_{C'}\mathcal D/\mu_{C'}$ whenever $C$ and $C'$ meet, that
is, since $\mathsf S$ is connected, if and only if $\mathcal D\in\mathbb{Q}G$. The radical consists of vectors of
square $0$, and it contains $G$.
\end{proof}

The coefficients of the divisors $G$ below are shown to be positive by the following lemma on
chains.

\begin{lemma}\label{lem:arm-positive}
Let $b_1,\dots,b_r\ge2$ be integers, and let $a_0,\dots,a_{r+1}$ be real numbers with
$b_ja_j=a_{j-1}+a_{j+1}$ for $1\le j\le r$. If $a_0>0$ and $a_{r+1}\ge0$, then
$a_j>0$ for $1\le j\le r$.
\end{lemma}

\begin{proof}
Suppose not. Let $j$ be the smallest index $1\le j\le r$ at which $a_j$ is the minimum of
$a_1,\dots,a_r$, so that $a_j\le0$. Then $a_{j-1}>a_j$, because $a_0>0$, and $a_{j+1}\ge a_j$, because
$a_{r+1}\ge0$. Hence $a_{j-1}+a_{j+1}>2a_j\ge b_ja_j$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:normal-trivial}
Let $G$ be a divisor of fiber type on $W$, regarded as a scheme. If a line bundle $\mathcal L$ on $G$ has
degree $0$ on every component of $G$ and a positive tensor power of $\mathcal L$ is isomorphic to
$\cO_G$, then $\mathcal L\cong\cO_G$.
\end{lemma}

\begin{proof}
Let $\mathcal N\subset\cO_G$ be the sheaf of nilpotent elements. The sequence
$1\to1+\mathcal N\to\cO_G^*\to\cO_{G_{\mathrm{red}}}^*\to1$ is exact. Since $G_{\mathrm{red}}$ is
connected and reduced, $H^0(\cO_{G_{\mathrm{red}}}^*)=\C^*$, and the constants come from
$H^0(\cO_G^*)$. Hence the kernel of $\Pic(G)\to\Pic(G_{\mathrm{red}})$ is $H^1(G,1+\mathcal N)$.
In characteristic $0$, the exponential $\exp\colon\mathcal N\to1+\mathcal N$ is an isomorphism of
sheaves of groups, because $\mathcal N$ is nilpotent. Therefore
$H^1(G,1+\mathcal N)\cong H^1(G,\mathcal N)$ is a vector space over $\C$, and in particular it
has no torsion.

The curve $G_{\mathrm{red}}$ is a tree of smooth rational curves meeting transversally. Hence an
element of $\Pic(G_{\mathrm{red}})$ is determined by its degrees on the components. Indeed, the
kernel of the restriction to the normalization is a torus whose dimension is the first Betti
number of the dual graph, which is $0$. Since $\mathcal L$ has degree $0$ on every component,
$\mathcal L$ lies in the kernel $H^1(G,1+\mathcal N)$. As this group has no torsion and a positive
power of $\mathcal L$ is trivial, $\mathcal L$ is trivial.
\end{proof}

\begin{lemma}\label{lem:restrict-one}
Let $G$ be a divisor of fiber type on $W$, and let $J$ be a component of $G$ that is a
$(-1)$-curve and has multiplicity $1$ in $G$. Then exactly one other component $J'$ of $G$ meets
$J$, and its multiplicity in $G$ is $1$. Let $\mathcal D_1$, $\mathcal D_2$ be effective divisors on $W$ that have
no component in common with $G$ and meet the support of $G$ only in points of $J\setminus J'$. If
$\mathcal D_1\cdot J=\mathcal D_2\cdot J$, then $\cO_W(\mathcal D_1-\mathcal D_2)|_G\cong\cO_G$.
\end{lemma}

\begin{proof}
Write $G=J+\sum_{C\ne J}\mu_C C$ with integers $\mu_C\ge1$. Then
$0=G\cdot J=-1+\sum_{C\ne J}\mu_C\,(C\cdot J)$ with $C\cdot J\in\{0,1\}$, so exactly one component
$J'$ meets $J$, and $\mu_{J'}=1$, $J'\cdot J=1$.

Let $\pi_J\colon W\to W_1$ be the contraction of $J$ \cite[Chapter~V, Theorem~5.7]{Hartshorne1977},
$z=\pi_J(J)$ and $G_1=\pi_{J*}G$. The curve $\pi_J(J')$ is smooth at $z$, because $J'$ meets $J$
transversally in one point, and it is the only component of $G_1$ through $z$. Hence $G_1$ has
multiplicity $\mu_{J'}=1$ at $z$, $\pi_J^*G_1=(G-J)+J=G$, and near $z$ the curve $G_1$ is the reduced
smooth curve $\pi_J(J')$.

For an effective divisor $\mathcal D$ without the component $J$, we have $\pi_J^*\pi_{J*}\mathcal D=\mathcal D+(\mathcal D\cdot J)\,J$ (the
coefficient of $J$ is found by intersecting with $J$). Since $\mathcal D_1\cdot J=\mathcal D_2\cdot J$, this gives
$\mathcal D_1-\mathcal D_2=\pi_J^*(\pi_{J*}\mathcal D_1-\pi_{J*}\mathcal D_2)$.

Outside $z$, the map $\pi_J$ is an isomorphism, and $\mathcal D_i$ does not meet the support of $G-J$. So
$\pi_{J*}\mathcal D_i$ meets the support of $G_1$ only at $z$. In particular, by the projection formula and
$\mathcal D_i\cdot J'=0$, the local intersection number of $\pi_{J*}\mathcal D_i$ and $\pi_J(J')$ at $z$ is
\[
  \pi_{J*}\mathcal D_i\cdot\pi_{J*}J'=\pi_J^*\pi_{J*}\mathcal D_i\cdot J'=\bigl(\mathcal D_i+(\mathcal D_i\cdot J)J\bigr)\cdot J'=\mathcal D_i\cdot J .
\]
Let $\alpha_i$ be a local equation of $\pi_{J*}\mathcal D_i$ at $z$. The restrictions of $\alpha_1$ and
$\alpha_2$ to $\pi_J(J')$ have the same order $\mathcal D_1\cdot J=\mathcal D_2\cdot J$ at $z$, so the restriction of
$\alpha_1/\alpha_2$ to $G_1$ is a unit at $z$.

Let $\mathcal L=\cO_{W_1}(\pi_{J*}\mathcal D_1-\pi_{J*}\mathcal D_2)|_{G_1}$, and consider the rational section $1$ of
$\cO_{W_1}(\pi_{J*}\mathcal D_1-\pi_{J*}\mathcal D_2)$, whose divisor is $\pi_{J*}\mathcal D_1-\pi_{J*}\mathcal D_2$. Its restriction to $G_1$ is
regular and nowhere zero on $G_1\setminus\{z\}$. Near $z$, the sheaf is generated by
$\alpha_2/\alpha_1$, and $1=(\alpha_1/\alpha_2)\cdot(\alpha_2/\alpha_1)$ with
$(\alpha_1/\alpha_2)|_{G_1}$ a unit at $z$. Hence the restriction of $1$ is a nowhere vanishing
section of $\mathcal L$, and $\mathcal L\cong\cO_{G_1}$. Since $\pi_J^*G_1=G$, the scheme $G$ is the
inverse image of $G_1$, and $\cO_W(\mathcal D_1-\mathcal D_2)|_G=(\pi_J|_G)^*\mathcal L\cong\cO_G$.
\end{proof}

\begin{lemma}\label{lem:restrict-two}
Let $G$ be a divisor of fiber type on $W$, and let $J$ be a component of $G$ that is a
$(-1)$-curve and has multiplicity $2$ in $G$. Assume that exactly two other components $J'$,
$J''$ of $G$ meet $J$, both of multiplicity $1$ in $G$. Let $\mathcal D_1$, $\mathcal D_2$ be effective divisors on $W$
that have no component in common with $G$ and meet the support of $G$ only in points of
$J\setminus(J'\cup J'')$. If $\mathcal D_1\cdot J=\mathcal D_2\cdot J$, then $\cO_W(\mathcal D_1-\mathcal D_2)|_G\cong\cO_G$.
\end{lemma}

\begin{proof}
Let $\pi_J\colon W\to W_1$ be the contraction of $J$, $z=\pi_J(J)$ and $G_1=\pi_{J*}G$. The curves $J'$
and $J''$ meet $J$ transversally in two distinct points, so $\pi_J(J')$ and $\pi_J(J'')$ are smooth at
$z$ with distinct tangents, and they are the only components of $G_1$ through $z$. Hence $G_1$ has
multiplicity $1+1=2$ at $z$, $\pi_J^*G_1=(G-2J)+2J=G$, and near $z$ the curve $G_1$ is
$\pi_J(J')+\pi_J(J'')$, a reduced curve with an ordinary node at $z$.

As in the proof of \cref{lem:restrict-one}, $\mathcal D_1-\mathcal D_2=\pi_J^*(\pi_{J*}\mathcal D_1-\pi_{J*}\mathcal D_2)$, and the
divisors $\pi_{J*}\mathcal D_i$ meet the support of $G_1$ only at $z$. Let $\alpha_i$ be a local equation of
$\pi_{J*}\mathcal D_i$ at $z$. As there, the restrictions of $\alpha_1$ and $\alpha_2$ to $\pi_J(J')$ have the
same order $\mathcal D_1\cdot J=\mathcal D_2\cdot J$ at $z$, and the same computation gives the same orders on
$\pi_J(J'')$. Hence $\varphi=\alpha_1/\alpha_2$ restricts to a unit at
$z$ on $\pi_J(J')$ and on $\pi_J(J'')$. Let $c'$, $c''\in\C^*$ be the values at $z$ of these
restrictions.

The support of $G$ is a tree and $J$ has exactly two neighbors in it, so removing $J$ leaves two
connected components, one containing $J'$ and one containing $J''$. Since $\pi_J$ is an isomorphism
outside $J$, the scheme $G_1\setminus\{z\}$ is the disjoint union of an open subscheme $G_1'$
containing $\pi_J(J')\setminus\{z\}$ and an open subscheme $G_1''$ containing
$\pi_J(J'')\setminus\{z\}$.

Let $\mathcal L=\cO_{W_1}(\pi_{J*}\mathcal D_1-\pi_{J*}\mathcal D_2)|_{G_1}$. The rational section $1$ is regular and
nowhere zero on $G_1\setminus\{z\}$. Consider the section of $\mathcal L$ that equals $c'^{-1}\cdot1$
on $G_1'$ and $c''^{-1}\cdot1$ on $G_1''$. Near $z$, the sheaf $\mathcal L$ is generated by
$\varphi^{-1}$, and this section is $\varphi^{-1}$ times the function that is $\varphi/c'$ on
$\pi_J(J')$ and $\varphi/c''$ on $\pi_J(J'')$.
Both are units of the local rings of the local branches with
value $1$ at $z$. The local ring of a reduced curve at an ordinary node consists of the pairs of
functions on the two local branches that take the same value at the node. Hence this function is a unit
of $\cO_{G_1,z}$. So the section is nowhere vanishing on all of $G_1$, $\mathcal L$ is trivial,
and so is $\cO_W(\mathcal D_1-\mathcal D_2)|_G=(\pi_J|_G)^*\mathcal L$.
\end{proof}

Finally, we construct the pencil once the normal bundle of $G$ is known to be trivial.

\begin{lemma}\label{lem:pencil-construction}
Let $W$ be a smooth projective surface with $H^1(W,\cO_W)=0$, let $G$ be a divisor of fiber type
on $W$ with $\cO_G(G)\cong\cO_G$, and let $U\subset W$ be a smooth rational curve that is not a
component of $G$ and satisfies $G\cdot U=1$. Then there is a morphism $\rho\colon W\to\PP^1$ with
$\rho^*(\infty)=G$.
Its fibers are connected, and $h^0(\cO_W(G))=2$, so that $|G|$ is the pencil of
the fibers of $\rho$. Moreover, $\rho|_U\colon U\to\PP^1$ is an isomorphism. The general fiber $\Phi$ of
$\rho$ is a smooth connected curve of genus $g$ with $2g-2=G\cdot K_W$.
\end{lemma}

\begin{proof}
From $0\to\cO_W\to\cO_W(G)\to\cO_G(G)\to0$ and $H^1(\cO_W)=0$, the nowhere vanishing section of
$\cO_G(G)\cong\cO_G$ lifts to a section $\rho_0$ of $\cO_W(G)$. Let $\rho_\infty$ be the section of $\cO_W(G)$
with divisor $G$. Then $\rho_0$ does not vanish at any point of the support of $G$, so $\rho_0$ and
$\rho_\infty$ have no common zero, and $\rho=[\rho_0:\rho_\infty]\colon W\to\PP^1$ is a morphism with
$\rho^*(\infty)=\operatorname{div}(\rho_\infty)=G$.

The degree of $\rho|_U$ is $G\cdot U=1$. Let $W\to B\to\PP^1$ be the Stein factorization of
$\rho$ \cite[Chapter~III, Corollary~11.5]{Hartshorne1977}, where $W\to B$ has connected fibers and
$B\to\PP^1$ is finite. Then $\rho|_U$ is the composition of the restriction of $W\to B$
to $U$, which is not constant, with $B\to\PP^1$. So the degree of $B\to\PP^1$ divides $1$, this map
is an isomorphism, and the fibers of $\rho$ are connected.
Then $\rho_*\cO_W=\cO_{\PP^1}$ and $\cO_W(G)=\rho^*\cO_{\PP^1}(1)$, so
$h^0(\cO_W(G))=h^0(\cO_{\PP^1}(1))=2$ by the projection formula. As $U$ is smooth and $\rho|_U$ has
degree $1$, it is an isomorphism. By generic smoothness \cite[Chapter~III,
Corollary~10.7]{Hartshorne1977}, the general fiber $\Phi$ is smooth, and it is connected. Since
$\Phi$ is linearly equivalent to $G$, adjunction gives
$2g-2=\Phi^2+\Phi\cdot K_W=G\cdot K_W$.
\end{proof}

\subsection{The case \texorpdfstring{$\tilde d_1'=1$}{d1' = 1}}\label{subsec:pencil-one}

This subsection computes the orders of $P$ and $Q$ along the boundary and constructs the
pencil in the first of the two cases. From now on, we work in the setting of
\cref{sec:boundary}. Thus $F$ is an Orevkov map (\cref{ass:class}), $(\hX,X,\hf)$ is its minimal compactification, $\tX_0$ is the contracted
compactification of the domain (\cref{def:reduced}), and $-d_\infty=d_H+n$. Orders of functions along a boundary component are the same on $\hX$ and on $\tX_0$,
since they are valuations. Let $u$, $v$ be the coordinates of the range with $P=u\circ F$ and
$Q=v\circ F$.

\begin{lemma}\label{lem:orders}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{lem:orders:a} $(P)_\infty$ and $(Q)_\infty$ have coefficient $0$ at $\tD$ and at the components
of $H^0$.
\item\label{lem:orders:b} $\mult_{\tL_1}(P)_\infty=n_1d_D$ and $\mult_{\tL_1}(Q)_\infty=n_1d_R$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{lem:orders:a} By \ref{ass:F1}, $\hf$ maps $\tD$ onto a curve that meets
$\Cr$, and maps each component of $H^0$ to a point of $\Cr$. Hence $P=u\circ\hf$ and
$Q=v\circ\hf$
have no pole along these components, and the coefficients of $(P)_\infty$, $(Q)_\infty$ vanish there.

\ref{lem:orders:b} By \ref{ass:F2}, $\hf$ ramifies along $\tL_1$ with index $n_1$ and
maps $\tL_1$ onto $L_1$. Hence
\[
  \mult_{\tL_1}(P)_\infty=-n_1\ord_{L_1}u,\qquad \mult_{\tL_1}(Q)_\infty=-n_1\ord_{L_1}v.
\]
The divisor $L_1$ has the primitive ray $(r'',r''-r')/d_2$ with respect to
$(\xi_\infty,\eta_\infty)=(1/u',v'/u')$ \textup{(}\cref{lem:first-stage}\textup{)}. So $u'$ and
$v'$ have poles of orders $r''/d_2$ and $r'/d_2$ along $L_1$. Here, $r''$ and $r'$ count the points
of $D$ on a general level curve of $u'$ and of $v'$ \textup{(}\cref{subsec:range}\textup{)}. As the level curves of $u$ and $v$ meet $D$ in $d_Dd_2$
and $d_Rd_2$ points, $-\ord_{L_1}u=d_D$ and $-\ord_{L_1}v=d_R$, which gives \ref{lem:orders:b}.
\end{proof}

The first case has the following hypotheses:
\begin{enumerate}[label=\textup{(1\alph*)}, ref=\textup{(1\alph*)}]
\item\label{hyp:one-a} $\tilde d_1'=1$;
\item\label{hyp:one-b} $-d_\infty=d_H+n<\tilde d_D$.
\end{enumerate}
Under \ref{hyp:one-b}, $\tilde d_D>-d_\infty\ge2$ (\cref{lem:positive}), so the chain $\tilde\gamma^0_D$ (of determinant $\tilde d_D$) is non-empty
(\cref{lem:det}\ref{lem:det:e}). We number its vertices $w_1,\dots,w_s$ from the side of $\tL_1$
and put $\tilde d^{\,0\prime}_D=\det(\tilde\gamma^0_D\setminus w_1)$. Let
\[
  \mathsf S=\tL_1\cup\tilde\gamma^0_Q\cup\tL_2\cup\tilde\gamma^0_2\cup\Lambda^0 ,
\]
the subtree of $\partial \tX_0$ obtained by removing $\tilde\gamma^0_D$, $\tD$ and $H^0$. It is connected.

\begin{theorem}\label{thm:pencil-one}
Assume \ref{hyp:one-a} and \ref{hyp:one-b}. Then:
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{thm:pencil-one:a} $\tilde d^{\,0\prime}_D=-d_\infty$, and $\tL_1$ is a $(-1)$-curve.
\item\label{thm:pencil-one:b} $G=w_1^*+\tilde d_2\,\tD^*$ is an effective divisor with support $\mathsf S$. Its
coefficients are positive at all components of $\mathsf S$, equal to $1$ at $\tL_1$ and to
$d_\Lambda\tilde d_2$ at $\tL_2$. Moreover, $G\cdot C=0$ for every component $C$ of $\mathsf S$,
$G\cdot w_1=1$, $G\cdot\tD=\tilde d_2$, and $G\cdot C=0$ for the other components $C$ of
$\partial \tX_0$.
\item\label{thm:pencil-one:c} $\mult_{w_1}(Q)_\infty=k_D$ and $\mult_{w_1}(P)_\infty=k_R$. One can write
$(Q)_\infty=n_1d_R\,G+\mathcal T_Q$ and $(P)_\infty=n_1d_D\,G+\mathcal T_P$, where $n_1d_R=\mult_{\tL_1}(Q)_\infty$,
$n_1d_D=\mult_{\tL_1}(P)_\infty$, and $\mathcal T_Q$, $\mathcal T_P$ are effective divisors supported on $\tilde\gamma^0_D$.
\item\label{thm:pencil-one:d} $G\cdot K=(\tilde d_2-1)(d_\Lambda-1)-2$.
\item\label{thm:pencil-one:e} There is a morphism $\rho\colon \tX_0\to\PP^1$ with
$\rho^*(\infty)=G$. Its fibers are connected, and $|G|$ is this pencil. The general fiber $\Phi$ is
smooth, of genus $g$ with $2g-2=G\cdot K$, and $w_1$ is a section of $\rho$.
\item\label{thm:pencil-one:f} For every fiber $\Phi$ of $\rho$ outside a finite set, put
$\infty_\Phi=\Phi\cap w_1$. The restrictions of $P$ and $Q$ to $\Phi$ are regular on $\Phi\setminus\{\infty_\Phi\}$ and
have poles of orders $k_R$ and $k_D$ at $\infty_\Phi$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of \cref{thm:pencil-one}]
\ref{thm:pencil-one:a} In $\partial \tX_0$, the vertex $\tL_1$ has two branches, $\tilde\gamma^0_D$ and the
branch containing $\tL_2$, of determinant $\tilde d^{\,0}_1$ (\cref{def:reduced}). Applying
\cref{lem:det}\ref{lem:det:b} to the edge joining $\tL_1$ and $w_1$ gives
\begin{equation}\label{eq:edge-A}
  -1=\tilde d_D\det(\partial \tX_0\setminus\tilde\gamma^0_D)-\tilde d^{\,0\prime}_D\tilde d^{\,0}_1.
\end{equation}
Hence $\tilde d^{\,0\prime}_D\tilde d^{\,0}_1\equiv1\pmod{\tilde d_D}$. By \ref{hyp:one-a} and \eqref{eq:weights},
$-d_\infty\tilde d^{\,0}_1=1-d_H\tilde d_D\tilde d_2^2\equiv1\pmod{\tilde d_D}$. Since $\tilde d^{\,0}_1$ is prime to $\tilde d_D$
(\cref{thm:coprime}), $\tilde d^{\,0\prime}_D\equiv-d_\infty\pmod{\tilde d_D}$. Both $\tilde d^{\,0\prime}_D$ and $-d_\infty$ lie between $1$ and
$\tilde d_D-1$ (\cref{lem:det}\ref{lem:det:e} and \ref{hyp:one-b}), so $\tilde d^{\,0\prime}_D=-d_\infty$.

The branch of $\partial \tX_0$ at $\tL_2$ that contains $\tL_1$ is the chain
$\tilde\gamma^0_D\cup\tL_1\cup\tilde\gamma^0_Q$, of determinant $1$ (\cref{def:reduced}). Let $\tL_1^2=-b_1$, and let $\tilde d^{\,0\prime}_Q$
be the determinant of $\tilde\gamma^0_Q$ minus its vertex meeting $\tL_1$. The chain $\tilde\gamma^0_Q$ is not empty.
Indeed, by \eqref{eq:O10}, \ref{hyp:one-a} and \ref{hyp:one-b},
$-d_\infty\tilde d_Q=d_\Lambda\tilde d_D\tilde d_2-1\ge(1-d_\infty)\tilde d_2-1>-d_\infty\tilde d_2$, so $\tilde d_Q>\tilde d_2\ge2$, whereas the empty chain has
determinant $1$. \Cref{lem:det}\ref{lem:det:a} at $\tL_1$ gives
\[
  1=b_1\tilde d_D\tilde d_Q+d_\infty\tilde d_Q-\tilde d^{\,0\prime}_Q\tilde d_D .
\]
By \eqref{eq:O10}, $d_\infty\tilde d_Q=\tilde d_1'-d_\Lambda\tilde d_D\tilde d_2$, so by \ref{hyp:one-a},
$1-d_\infty\tilde d_Q=d_\Lambda\tilde d_D\tilde d_2$, and therefore $b_1\tilde d_Q=d_\Lambda\tilde d_2+\tilde d^{\,0\prime}_Q$. Here, $0\le \tilde d^{\,0\prime}_Q<\tilde d_Q$
(\cref{lem:det}\ref{lem:det:e}). By \ref{hyp:one-b}, $d_\Lambda\tilde d_2(\tilde d_D+d_\infty)\ge1$, that is,
$-d_\infty\tilde d_Q=d_\Lambda\tilde d_D\tilde d_2-1\ge-d_\infty d_\Lambda\tilde d_2$. So $d_\Lambda\tilde d_2\le\tilde d_Q$. Hence
$0<b_1\tilde d_Q<2\tilde d_Q$, and $b_1=1$.

\ref{thm:pencil-one:b} By \cref{lem:dual}, the coefficient of $G$ at a vertex $t$ is
$\mu_t=\ell(w_1,t)+\tilde d_2\,\ell(\tD,t)$. The determinants that occur are $\det(\tilde\gamma^0_D\setminus w_1)=-d_\infty$
(by \ref{thm:pencil-one:a}), $\det\tilde\gamma^0_2=\tilde d_2$, $\det H^0=d_H$, $\det(\partial \tX_0\setminus\tD)=d_\infty
d_H$ (the two branches at $\tD$, \cref{def:reduced}), and $\det(\partial \tX_0\setminus\tilde\gamma^0_D)$. By \eqref{eq:edge-A} and the value of
$-d_\infty\tilde d^{\,0}_1$ found in the proof of \ref{thm:pencil-one:a},
$\tilde d_D\det(\partial \tX_0\setminus\tilde\gamma^0_D)=-d_\infty\tilde d^{\,0}_1-1=-d_H\tilde d_D\tilde d_2^2$, so
$\det(\partial \tX_0\setminus\tilde\gamma^0_D)=-d_H\tilde d_2^2$. The coefficients are computed as follows.
\begin{itemize}
\item $t=\tD$: $\mu_{\tD}=-d_\infty\tilde d_2d_H+\tilde d_2\,d_\infty d_H=0$.
\item $t$ a vertex of $H^0$: if $H^0_t$ is the part of $H^0$ beyond $t$, then
$\mu_t=-d_\infty\tilde d_2\det H^0_t+\tilde d_2\,d_\infty\det H^0_t=0$.
\item $t=w_j$: $\mu_{w_j}=\det[w_{j+1},\dots,w_s]\cdot\bigl(\det(\partial \tX_0\setminus\tilde\gamma^0_D)+\tilde d_2\cdot\tilde d_2\,d_H\bigr)=0$.
\item $t=\tL_1$: $\mu_{\tL_1}=-d_\infty\tilde d^{\,0}_1+\tilde d_2\cdot\tilde d_D\tilde d_2\,d_H=1$.
\item $t=\tL_2$: off the path from $w_1$ to $\tL_2$ lie $\tilde\gamma^0_D\setminus w_1$, $\tilde\gamma^0_2$ and the branch
at $\tL_2$ containing $\tD$, of determinant $d^{\,0}_A$. Off the path from $\tD$ to $\tL_2$ lie $H^0$,
$\tilde\gamma^0_2$ and the branch at $\tL_2$ containing $\tL_1$, of determinant $1$ \textup{(}\cref{def:reduced}\textup{)}. By
\eqref{eq:weights}, $\mu_{\tL_2}=-d_\infty\tilde d_2d^{\,0}_A+\tilde d_2\cdot d_H\tilde d_2=\tilde d_2(d_H\tilde d_2-d_\infty d^{\,0}_A)=d_\Lambda\tilde d_2$.
\end{itemize}
Hence $G$ is supported on $\mathsf S$, and $G\ne0$. By the definition of the dual divisors,
$G\cdot w_1=1$, $G\cdot\tD=\tilde d_2$, and $G\cdot C=0$ for every other component $C$ of
$\partial \tX_0$, in particular for every component of $\mathsf S$.
It remains to show that the coefficients of $G$ on $\mathsf S$ are positive. Fix one of the chains
$\tilde\gamma^0_Q$, $\tilde\gamma^0_2$, $\Lambda^0$, with vertices $t_1,\dots,t_r$ numbered from the side of $\tL_2$. Let
$t_j^2=-b_{t_j}$, where $b_{t_j}\ge2$ \textup{(}\cref{def:reduced}\textup{)}. We apply \cref{lem:arm-positive}
with $b_j=b_{t_j}$ to $a_j=\mu_{t_j}$ for $1\le j\le r$, to $a_0=\mu_{\tL_2}=d_\Lambda\tilde d_2>0$, and to the coefficient
$a_{r+1}$ at the component after $t_r$, namely $\mu_{\tL_1}=1$ for $\tilde\gamma^0_Q$ and $\mu_{\tD}=0$ for
$\Lambda^0$. For $\tilde\gamma^0_2$, which ends at $t_r$, put $a_{r+1}=0$. Since $G\cdot t_j=0$, we have
$b_{t_j}a_j=a_{j-1}+a_{j+1}$, so the coefficients $\mu_{t_j}$ are positive by \cref{lem:arm-positive}.

\ref{thm:pencil-one:c} By \cref{lem:orders}\ref{lem:orders:a}, $(Q)_\infty$ vanishes at $\tD$ and on
$H^0$. Since $(Q)_\infty$ and $Z_Q$ are linearly equivalent, $(Q)_\infty\cdot G=Z_Q\cdot G$. By
\cref{lem:places}\ref{lem:places:a}, $Z_Q$ meets $\mathsf S$ only in $k_D$ points of $\tL_1$, transversally
and outside the other components. So $Z_Q\cdot G=k_D$ by \ref{thm:pencil-one:b}. On the other hand,
$(Q)_\infty\cdot G=\sum_C \mult_C(Q)_\infty\,(C\cdot G)=\mult_{w_1}(Q)_\infty+\tilde d_2\,\mult_{\tD}(Q)_\infty=\mult_{w_1}(Q)_\infty$. Hence $\mult_{w_1}(Q)_\infty=k_D$.

Let $\mathcal T_Q$ be the part of $(Q)_\infty$ supported on $\tilde\gamma^0_D$, so that $(Q)_\infty-\mathcal T_Q$ is
supported on $\mathsf S$. For a component $C$ of $\mathsf S$,
$((Q)_\infty-\mathcal T_Q)\cdot C=Z_Q\cdot C-\mult_{w_1}(Q)_\infty\,(w_1\cdot C)$, which is $k_D-k_D=0$ for $C=\tL_1$ and $0$ otherwise.
By \cref{lem:semidefinite}, $(Q)_\infty-\mathcal T_Q$ is a multiple of $G$. As $G$ has the coefficient
$1$ at $\tL_1$, comparing the coefficients at $\tL_1$ shows that the factor is
$\mult_{\tL_1}(Q)_\infty$, which equals $n_1d_R$ by \cref{lem:orders}\ref{lem:orders:b}. The divisor
$\mathcal T_Q$ is effective because $(Q)_\infty$ is.

The same argument applies to $P$. By \cref{lem:places}\ref{lem:places:b}, $Z_P$ meets $\mathsf S$ only in
$k_R$ points of $\tL_1$, so $\mult_{w_1}(P)_\infty=Z_P\cdot G=k_R$, and $(P)_\infty=n_1d_D\,G+\mathcal T_P$ with
$n_1d_D=\mult_{\tL_1}(P)_\infty$.

\ref{thm:pencil-one:d}
The chain $\tilde\gamma^0_2$ is not empty, since $\det\tilde\gamma^0_2=\tilde d_2\ge2$
\textup{(}\cref{prop:relations}\ref{prop:relations:D2}\textup{)}. Let $t_r$ be its end away from
$\tL_2$. By \ref{thm:pencil-one:b}, $\mu_{\tL_2}=d_\Lambda\tilde d_2$, and
$\mu_t=\ell(w_1,t)+\tilde d_2\,\ell(\tD,t)$ is the coefficient of $G$ at a component $t$. The
components off the path from $w_1$ to $t_r$ are $\tilde\gamma^0_D\setminus w_1$ (of determinant $\tilde d^{\,0\prime}_D=-d_\infty$ by
\ref{thm:pencil-one:a}) and the branch at $\tL_2$ containing $\tD$ (of determinant $d^{\,0}_A$). Those
off the path from $\tD$ to $t_r$ are $H^0$ and the branch at $\tL_2$ containing $\tL_1$ (of
determinant $1$, \cref{def:reduced}). By \eqref{eq:weights}, $\mu_{t_r}=-d_\infty d^{\,0}_A+\tilde d_2\,d_H=d_\Lambda$.
Let $\operatorname{val}C$ be the valency of a component $C$ in $\partial \tX_0$
\textup{(}\cref{subsec:determinants}\textup{)}. For every component $C$, $K\cdot C=-2-C^2$
(\cref{sec:boundary}) and $G\cdot C=\mu_CC^2+\sum_{C'}\mu_{C'}$, the sum being over the
neighbors $C'$ of $C$. Summing over all components $C$ of $\partial \tX_0$ gives
\[
  G\cdot K=\sum_C\mu_C\,(-2-C^2)=\sum_C(\operatorname{val}C-2)\,\mu_C-\sum_CG\cdot C .
\]
By \ref{thm:pencil-one:b}, $\sum_CG\cdot C=G\cdot w_1+G\cdot\tD=1+\tilde d_2$. The only vertex of $\partial \tX_0$ of valency
$3$ is $\tL_2$. The vertices of valency $1$ are $t_r$, the end $w_s$ of $\tilde\gamma^0_D$ and the end of the
chain $\tD\cup H^0$, and $G$ vanishes at the last two. Hence
$G\cdot K=d_\Lambda\tilde d_2-d_\Lambda-1-\tilde d_2=(\tilde d_2-1)(d_\Lambda-1)-2$.

\ref{thm:pencil-one:e} Since $\cO_{\tX_0}(Z_Q-(Q)_\infty)\cong\cO_{\tX_0}$, item \ref{thm:pencil-one:c} gives
$\cO_G(n_1d_R\,G)\cong\cO_{\tX_0}(Z_Q-\mathcal T_Q)|_G$. We apply \cref{lem:restrict-one} with $J=\tL_1$,
$\mathcal D_1=Z_Q$, $\mathcal D_2=\mathcal T_Q$. The divisor $G$ is of fiber type, because its support $\mathsf S$ is a subtree of
$\partial \tX_0$, whose components are smooth rational curves meeting as in
\cref{def:fiber-type} (\cref{def:reduced}), and $G\cdot C=0$ for its components by
\ref{thm:pencil-one:b}. The curve $\tL_1$ is a $(-1)$-curve by \ref{thm:pencil-one:a} and has
multiplicity $1$ in $G$. The divisors $Z_Q$ and $\mathcal T_Q$ have no component in common with $G$. They
meet the support of $G$ only in points of $\tL_1$ that lie on no other component of $G$, that
is, in points of $J\setminus J'$. For $Z_Q$, this holds by \cref{lem:places}, which gives points
that lie on no other component of $\partial \tX_0$. For $\mathcal T_Q$, it holds because $\mathcal T_Q$ is supported on
$\tilde\gamma^0_D$, which meets $\mathsf S$ only in the point $w_1\cap\tL_1$, and $w_1$ is not a component of $G$. Finally,
$Z_Q\cdot\tL_1=k_D=\mult_{w_1}(Q)_\infty=\mathcal T_Q\cdot\tL_1$. Hence $\cO_G(n_1d_R\,G)$ is trivial.

The line bundle $\cO_G(G)$ has degree $G\cdot C=0$ on every component $C$ of $G$, and its
$n_1d_R$-th power is trivial, where $n_1d_R\ge1$ (\cref{lem:positive}). So $\cO_G(G)\cong\cO_G$ by
\cref{lem:normal-trivial}. The surface $\tX_0$ is rational, so $H^1(\cO_{\tX_0})=0$. The curve $w_1$ is
a smooth rational curve, not a component of $G$, with $G\cdot w_1=1$. Therefore
\cref{lem:pencil-construction} gives the morphism $\rho$ with $\rho^*(\infty)=G$ and connected
fibers, shows that $|G|$ is the pencil of its fibers, that the general fiber $\Phi$ is smooth with
$2g-2=G\cdot K$, and that $w_1$ is a section.

\ref{thm:pencil-one:f} The chain $\tilde\gamma^0_D\setminus w_1=\{w_2,\dots,w_s\}$ is not empty, since its
determinant is $\tilde d^{\,0\prime}_D=-d_\infty\ge2$ by \ref{thm:pencil-one:a}. It is a connected compact
curve that does not meet $\mathsf S$, the support of $G=\rho^*(\infty)$. So it lies in one fiber of $\rho$. Let $\Phi$ be a fiber of $\rho$ other than
$G$ and other than the fiber containing $\tilde\gamma^0_D\setminus w_1$. Then $\Phi$ is disjoint from $\mathsf S$ and
from $w_2,\dots,w_s$. Moreover,
$\Phi\cdot w_1=G\cdot w_1=1$, and $w_1$ is not a component of $\Phi$ because it is a section. So
$\Phi$ meets $w_1$ transversally in a single point $\infty_\Phi$, which is a smooth point of $\Phi$ and lies on
no boundary component other than $w_1$. The polar divisor $(Q)_\infty$ is supported on $\mathsf S\cup\tilde\gamma^0_D$, so on
$\Phi$ the function $Q$ can have a pole only at $\infty_\Phi$. By \cref{lem:places}, for general $c$ the curve
$Z_Q$ meets $\partial \tX_0$ only in $w_s\ne w_1$, in $\tD$, and in points of $\tL_1$ that lie on no
other boundary component. So $Z_Q$ does not meet $w_1$. Near $\infty_\Phi$, the divisor of $Q-c$ is therefore
$-\mult_{w_1}(Q)_\infty\,w_1=-k_Dw_1$. Since $\Phi$ meets $w_1$ transversally at $\infty_\Phi$, the restriction $Q|_\Phi$
has a pole of order $k_D$ at $\infty_\Phi$. For $P$, the same argument applies with $Z_P$, which does not
meet $\tilde\gamma^0_D$, and with $\mult_{w_1}(P)_\infty=k_R$.
\end{proof}

\subsection{The case \texorpdfstring{$\tilde d_1'=2$}{d1' = 2}}\label{subsec:pencil-two}

This subsection constructs the pencil in the second of the two cases. We keep the setting of
Subsection~\ref{subsec:pencil-one}. In place of
\ref{hyp:one-a} and \ref{hyp:one-b}, we assume the following.
\begin{enumerate}[label=\textup{(2\alph*)}, ref=\textup{(2\alph*)}]
\item\label{hyp:two-a} $\tilde d_1'=2$;
\item\label{hyp:two-b} $s\ge2$, the curve $w_1$ is a $(-2)$-curve, and
$\det[w_3,\dots,w_s]=-d_\infty$.
\end{enumerate}
Since $-d_\infty\ge2$ (\cref{lem:positive}) and the empty chain has determinant $1$, \ref{hyp:two-b} implies $s\ge3$. The
condition \ref{hyp:two-b} is equivalent to $\tilde d^{\,0\prime}_D=(\tilde d_D-d_\infty)/2$. Indeed, if $w_1^2=-b$ and
$r=\det[w_3,\dots,w_s]$ (with $r=0$ if $s=1$), then $\tilde d_D=b\,\tilde d^{\,0\prime}_D-r$ with $0\le r<\tilde d^{\,0\prime}_D$
(\cref{lem:det}\ref{lem:det:a},~\ref{lem:det:e}), and $b$ and $r$ are determined by $\tilde d_D$ and
$\tilde d^{\,0\prime}_D$. Under \ref{hyp:two-b}, $\tilde d_D=2\tilde d^{\,0\prime}_D+d_\infty$. Conversely, if $2\tilde d^{\,0\prime}_D=\tilde d_D-d_\infty$, then $\tilde d^{\,0\prime}_D<\tilde d_D$ gives
$-d_\infty<\tilde d^{\,0\prime}_D$, so $\tilde d_D=2\tilde d^{\,0\prime}_D+d_\infty$ with $0\le-d_\infty<\tilde d^{\,0\prime}_D$. Hence $b=2$ and $r=-d_\infty$, and $\tilde d^{\,0\prime}_D>-d_\infty\ge2$ forces
$s\ge2$. We put
\[
  \mathsf S^+=\mathsf S\cup\{w_1\},\qquad U=w_2 .
\]

\subsubsection*{Consequences of the relations}
We derive from the relations of \cref{prop:relations} the identities used in the rest of this
subsection. By \eqref{eq:O11},
$\tilde d_D=d_D/\iota_D$, $\tilde d_2=d_2/\iota_2$, $\tilde d_Q/d_Q=n_1/m_2$ and $d_\Lambda=n/\iota_\Lambda=n_2/m$. By
\eqref{eq:O12}, $k_Rd_R=\iota_D+k_Dd_D=m_1$. By \eqref{eq:O13}, $\iota_\Lambda=k_2+1$. Hence
\begin{equation}\label{eq:n-and-k}
  n=d_\Lambda(k_2+1).
\end{equation}
The second relation of \eqref{eq:O14} is $\tilde d_2\tilde d_Qd_\Lambda/\tilde d_1'=(n_2/m_2)\,d_Qd_2$. It gives
\begin{equation}\label{eq:S1-n1}
  \tilde d_1'=(\tilde d_Q/d_Q)(m_2/n_2)(d_\Lambda/\iota_2)=n_1/(m\,\iota_2).
\end{equation}
So \ref{hyp:two-a} means $n_1=2m\,\iota_2$. The first relation of \eqref{eq:O14} reads $-\tilde d_D\tilde d_1'/d_\infty=(n_1/m_1)\,d_Rd_D$. It gives
$m_1=-d_\infty\,m\,\iota_D\iota_2d_R$. With \eqref{eq:O12}, this gives
\begin{equation}\label{eq:k0-two}
  k_R=-d_\infty\,m\,\iota_D\iota_2,\qquad -d_\infty\,m\,\iota_2d_R=1+k_D\tilde d_D .
\end{equation}

\begin{lemma}\label{lem:parity}
Assume \ref{hyp:two-a}. Then $-d_\infty=d_H+n$ and $\tilde d_D$ are odd. Consequently, \ref{hyp:two-b} is
equivalent to $-d_\infty<\tilde d_D$.
\end{lemma}

The proof uses only the relations, the tree $\partial \tX_0$ with the self-intersection numbers of
its components, and
\cref{thm:coprime}.

\begin{proof}
We use \eqref{eq:k0-two}, the identities
$d_\infty\tilde d^{\,0}_1=d_H\tilde d_D\tilde d_2^2-2$ and $d_\infty d^{\,0}_A=d_H\tilde d_2-d_\Lambda$ of \eqref{eq:weights} (the first by
\ref{hyp:two-a}), and $n=d_\Lambda(k_2+1)$ from \eqref{eq:n-and-k}.

Suppose that $d_\infty$ is even. By \eqref{eq:k0-two}, $k_D\tilde d_D=-d_\infty\,m\,\iota_2d_R-1$ is odd, so $\tilde d_D$ is odd.
Then $d_H\tilde d_D\tilde d_2^2=2+d_\infty\tilde d^{\,0}_1$ is even, so $d_H$ or $\tilde d_2$ is even. If $d_H$ is even, then
$\gcd(d_H,d_\infty)\ge2$, contradicting \cref{thm:coprime}. If $d_H$ is odd, then $\tilde d_2$ is even and
$n=-d_\infty-d_H$ is odd. But $d_\Lambda=d_H\tilde d_2-d_\infty d^{\,0}_A$ is even, so $n=d_\Lambda(k_2+1)$ is even, a contradiction.
Hence $d_\infty$ is odd.

If $\tilde d_D=1$, it is odd. Otherwise, $\tilde\gamma^0_D$ is not empty, so $\tilde d^{\,0\prime}_D\tilde d^{\,0}_1\equiv1\pmod{\tilde d_D}$ by
\eqref{eq:edge-A}, and $-d_\infty\tilde d^{\,0}_1\equiv2\pmod{\tilde d_D}$. If $\tilde d_D$ were even, the second congruence would make $d_\infty\tilde d^{\,0}_1$, hence
$\tilde d^{\,0}_1$, even, and the first would make $\tilde d^{\,0}_1$ odd. Hence $\tilde d_D$ is odd.

The two congruences give $2\tilde d^{\,0\prime}_D\equiv-d_\infty\pmod{\tilde d_D}$. If $-d_\infty<\tilde d_D$, then $\tilde\gamma^0_D$ is non-empty and
$0<\tilde d^{\,0\prime}_D<\tilde d_D$, so $2\tilde d^{\,0\prime}_D$ is $-d_\infty$ or $\tilde d_D-d_\infty$. As $2\tilde d^{\,0\prime}_D$ is even and $d_\infty$ is odd, $2\tilde d^{\,0\prime}_D=\tilde d_D-d_\infty$, and
\ref{hyp:two-b} holds. Conversely, \ref{hyp:two-b} gives $\tilde d^{\,0\prime}_D=(\tilde d_D-d_\infty)/2<\tilde d_D$, so $-d_\infty<\tilde d_D$.
\end{proof}

\begin{theorem}\label{thm:pencil-two}
Assume \ref{hyp:two-a} and \ref{hyp:two-b}. Then:
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{thm:pencil-two:a} $G=U^*+\tilde d_2\,\tD^*$ is an effective divisor with support $\mathsf S^+$. Its
coefficients are positive at all components of $\mathsf S^+$, and equal to $2$ at $\tL_1$, to
$d_\Lambda\tilde d_2$ at $\tL_2$ and to $1$ at $w_1$. Moreover,
$G\cdot C=0$ for every component $C$ of $\mathsf S^+$, $G\cdot U=1$, $G\cdot\tD=\tilde d_2$, and $G\cdot C=0$
for the other components $C$ of $\partial \tX_0$.
\item\label{thm:pencil-two:b} $\mult_U(Q)_\infty=2k_D$ and $\mult_U(P)_\infty=2k_R$. Moreover,
$G\cdot K=(d_\Lambda-1)(\tilde d_2-1)-2$. Put $g=\frac12(d_\Lambda-1)(\tilde d_2-1)$.
\item\label{thm:pencil-two:c} $\tL_1$ is a $(-1)$-curve, and the
components of $G$ other than $\tL_1$ that meet $\tL_1$ are $w_1$ and the vertex of $\tilde\gamma^0_Q$ that
meets $\tL_1$; both have multiplicity $1$ in $G$.
\item\label{thm:pencil-two:d} $|G|$ is a base-point-free pencil with connected fibers, its general
fiber $\Phi$ is a smooth curve of genus $g$, and $U$ is a section. For every fiber $\Phi$ outside a
finite set, the restrictions of $P$ and $Q$ to $\Phi$ have poles only at $\infty_\Phi=\Phi\cap U$, of orders
$2k_R$ and $2k_D$.
\end{enumerate}
\end{theorem}

\begin{proof}
\ref{thm:pencil-two:a} By \cref{lem:dual}, the coefficient of $G$ at a vertex $t$ is
$\mu_t=\ell(U,t)+\tilde d_2\,\ell(\tD,t)$. By \ref{hyp:two-b}, $\det[w_3,\dots,w_s]=-d_\infty$ and
$\det(\tilde\gamma^0_D\setminus w_1)=\tilde d^{\,0\prime}_D=(\tilde d_D-d_\infty)/2$. By \ref{hyp:two-a} and \eqref{eq:weights},
$-d_\infty\tilde d^{\,0}_1=2-d_H\tilde d_D\tilde d_2^2$. Consider the tree $\partial \tX_0\setminus\{w_2,\dots,w_s\}$.
In this tree, the branches at $\tL_1$ are $w_1$, of determinant $2$, and the branch containing
$\tL_2$, of determinant $\tilde d^{\,0}_1$. Let $\tilde d^{\,0\prime}_1$ be the determinant of the latter
without its vertex meeting $\tL_1$. By \cref{lem:det}\ref{lem:det:a} at $\tL_1$, in this tree and in
$\partial \tX_0$,
\begin{gather*}
  \det\bigl(\partial \tX_0\setminus\{w_2,\dots,w_s\}\bigr)=2b_1\tilde d^{\,0}_1-\tilde d^{\,0}_1-2\tilde d^{\,0\prime}_1,\\
  -1=\det\partial \tX_0=b_1\tilde d_D\tilde d^{\,0}_1-\tilde d^{\,0\prime}_D\tilde d^{\,0}_1-\tilde d_D\tilde d^{\,0\prime}_1 .
\end{gather*}
Eliminating $\tilde d^{\,0\prime}_1$ gives
\[
  \tilde d_D\det\bigl(\partial \tX_0\setminus\{w_2,\dots,w_s\}\bigr)=\tilde d^{\,0}_1(2\tilde d^{\,0\prime}_D-\tilde d_D)-2=-d_\infty\tilde d^{\,0}_1-2=-d_H\tilde d_D\tilde d_2^2,
\]
so $\det(\partial \tX_0\setminus\{w_2,\dots,w_s\})=-d_H\tilde d_2^2$.
The computations of the proof of \cref{thm:pencil-one}\ref{thm:pencil-one:b} apply with $U$,
$w_3,\dots,w_s$ and $\partial \tX_0\setminus\{w_2,\dots,w_s\}$ in place of $w_1$,
$\tilde\gamma^0_D\setminus w_1$ and $\partial \tX_0\setminus\tilde\gamma^0_D$, whose determinants are
again $-d_\infty$ and $-d_H\tilde d_2^2$. They give $\mu_t=0$ for $t=\tD$, for $t$ in $H^0$ and for
$t=w_i$ with $i\ge2$, $\mu_{\tL_2}=d_\Lambda\tilde d_2$, and
$\mu_{\tL_1}=-d_\infty\tilde d^{\,0}_1+d_H\tilde d_D\tilde d_2^2=2$. Finally, $G\cdot U=1$ by the
definition of the dual divisors, and the only component of $\mathsf S^+$ meeting $U$ is $w_1$, so
$\mu_{w_1}=1$.
Thus $G$ is supported on $\mathsf S^+$ and $G\ne0$. By the definition of the dual divisors,
$G\cdot U=1$, $G\cdot\tD=\tilde d_2$, and $G\cdot C=0$ for every other component $C$ of
$\partial \tX_0$.
The coefficients of $G$ on $\mathsf S^+$ are positive. Indeed, $\mu_{\tL_2}=d_\Lambda\tilde d_2$,
$\mu_{\tL_1}=2$ and $\mu_{w_1}=1$ are positive, and along the chains $\tilde\gamma^0_Q$, $\tilde\gamma^0_2$, $\Lambda^0$ the
argument of the proof of \cref{thm:pencil-one}\ref{thm:pencil-one:b} applies, with
$a_0=\mu_{\tL_2}=d_\Lambda\tilde d_2$ and with $a_{r+1}=\mu_{\tL_1}=2$ for $\tilde\gamma^0_Q$.

\ref{thm:pencil-two:b} Since $(Q)_\infty\sim Z_Q$, we have $(Q)_\infty\cdot G=Z_Q\cdot G$. By
\cref{lem:places}\ref{lem:places:a}, $Z_Q$ meets $\mathsf S^+$ only in $k_D$ points of $\tL_1$ (the end
$w_s$ of $\tilde\gamma^0_D$ is not in $\mathsf S^+$ because $s\ge3$, and $\tD\notin \mathsf S^+$). Hence
$Z_Q\cdot G=2k_D$ by \ref{thm:pencil-two:a}. On the other hand, $(Q)_\infty\cdot G=\mult_U(Q)_\infty\,(U\cdot G)+\mult_{\tD}(Q)_\infty\,\tilde d_2=\mult_U(Q)_\infty$ by
\cref{lem:orders}\ref{lem:orders:a}. So $\mult_U(Q)_\infty=2k_D$, and in the same way $\mult_U(P)_\infty=2k_R$.

We compute $G\cdot K$ as in the proof of \cref{thm:pencil-one}\ref{thm:pencil-one:d}, with $U$ in
place of $w_1$. Let $t_r$ be the end of $\tilde\gamma^0_2$ away from $\tL_2$. By \ref{thm:pencil-two:a},
$\mu_{\tL_2}=d_\Lambda\tilde d_2$. The components off the path from $U$ to $t_r$ are $w_3,\dots,w_s$ (of
determinant $-d_\infty$ by \ref{hyp:two-b}) and the branch at $\tL_2$ containing $\tD$. Those off the
path from $\tD$ to $t_r$ are $H^0$ and the branch at $\tL_2$ containing $\tL_1$. So
$\mu_{t_r}=-d_\infty d^{\,0}_A+\tilde d_2 d_H=d_\Lambda$ by \eqref{eq:weights}. By \ref{thm:pencil-two:a},
$\sum_CG\cdot C=1+\tilde d_2$, and $G$ vanishes at $w_s$ and on $\tD\cup H^0$. As in the proof of
\cref{thm:pencil-one}\ref{thm:pencil-one:d},
$G\cdot K=\mu_{\tL_2}-\mu_{t_r}-\sum_CG\cdot C=d_\Lambda\tilde d_2-d_\Lambda-1-\tilde d_2=(d_\Lambda-1)(\tilde d_2-1)-2$.

\ref{thm:pencil-two:c} The chain $\tilde\gamma^0_Q$ is not empty, since $\tilde d_D=2\tilde d^{\,0\prime}_D+d_\infty>-d_\infty$ and \eqref{eq:O10}
give $-d_\infty\tilde d_Q=d_\Lambda\tilde d_2\tilde d_D-2\ge(1-d_\infty)\tilde d_2-2\ge-d_\infty\tilde d_2$, so $\tilde d_Q\ge\tilde d_2\ge2$. The chain
$\tilde\gamma^0_D\cup\tL_1\cup\tilde\gamma^0_Q$ has determinant $1$. So, with $\tilde d^{\,0\prime}_Q$ as in
the proof of \cref{thm:pencil-one}\ref{thm:pencil-one:a}, where $0\le \tilde d^{\,0\prime}_Q<\tilde d_Q$,
\[
  1=b_1\tilde d_D\tilde d_Q-\tilde d^{\,0\prime}_D\tilde d_Q-\tilde d^{\,0\prime}_Q\tilde d_D .
\]
Substituting $\tilde d^{\,0\prime}_D=(\tilde d_D-d_\infty)/2$ and \eqref{eq:O10} in the form $-d_\infty\tilde d_Q=d_\Lambda\tilde d_2\tilde d_D-2$ gives
$(2b_1-1)\,\tilde d_Q=d_\Lambda\tilde d_2+2\tilde d^{\,0\prime}_Q$. The right-hand side is positive, so
$b_1\ge1$. If $b_1\ge2$, then
$3\tilde d_Q\le d_\Lambda\tilde d_2+2\tilde d^{\,0\prime}_Q<d_\Lambda\tilde d_2+2\tilde d_Q$, so $\tilde d_Q<d_\Lambda\tilde d_2$, that is,
$d_\Lambda\tilde d_2(\tilde d_D+d_\infty)<2$. Since $-d_\infty<\tilde d_D$ ($-d_\infty$ is the determinant of a part of the chain $\tilde\gamma^0_D$),
this forces $d_\Lambda\tilde d_2=1$, whereas $d_\Lambda\tilde d_2\ge\tilde d_2\ge2$ by
\cref{prop:relations}\ref{prop:relations:D2}. Hence $b_1=1$.
By \ref{thm:pencil-two:a}, $G\cdot\tL_1=0$ and the coefficient of $G$ at $\tL_1$ is $2$, so the
coefficients of the components of $\mathsf S^+$ meeting $\tL_1$ add up to $2$. These components are $w_1$,
of coefficient $1$, and the vertex of $\tilde\gamma^0_Q$ meeting $\tL_1$. So the vertex of $\tilde\gamma^0_Q$ meeting $\tL_1$ has coefficient $1$ as well.

\ref{thm:pencil-two:d} For general $c$, $c'$, consider the rational function
$\theta=(P-c)^{k_D}/(Q-c')^{k_R}$, whose divisor is $k_DZ_P-k_RZ_Q-(k_D(P)_\infty-k_R(Q)_\infty)$. Let $\mathcal R$ be
the part of $k_D(P)_\infty-k_R(Q)_\infty$ supported on $\mathsf S^+$. For a component $C$ of $\mathsf S^+$,
\[
  \mathcal R\cdot C=(k_DZ_P-k_RZ_Q)\cdot C-\bigl(k_D\mult_U(P)_\infty-k_R\mult_U(Q)_\infty\bigr)\,(U\cdot C),
\]
because the remaining part of $k_D(P)_\infty-k_R(Q)_\infty$ is supported on $w_2,\dots,w_s$ (the coefficients at
$\tD$ and on $H^0$ vanish by \cref{lem:orders}\ref{lem:orders:a}), and among these only $U$ meets
$\mathsf S^+$. By \cref{lem:places}, $Z_P\cdot\tL_1=k_R$, $Z_Q\cdot\tL_1=k_D$, and $Z_P$, $Z_Q$ meet no
other component of $\mathsf S^+$. Together with \ref{thm:pencil-two:b}, this gives $\mathcal R\cdot C=0$ for every
$C$. By \cref{lem:semidefinite}, $\mathcal R$ is a multiple of $G$.

We compare the coefficients at $\tL_1$. By \cref{lem:orders}\ref{lem:orders:b} (which does not use
\ref{hyp:one-a}) and \eqref{eq:O12}, the coefficient of $\mathcal R$ at $\tL_1$ is
$k_D\,n_1d_D-k_R\,n_1d_R=n_1(k_Dd_D-k_Rd_R)=-n_1\iota_D$. The coefficient of $G$ is $2$, so
$\mathcal R=-(n_1\iota_D/2)\,G=-m\,\iota_D\iota_2\,G$, since $n_1=2m\,\iota_2$, and $m\,\iota_D\iota_2\ne0$. The coefficient of $k_D(P)_\infty-k_R(Q)_\infty$ at $U$ is
$0$ by \ref{thm:pencil-two:b}, and it vanishes at $\tD$ and on $H^0$. So the rest of
$k_D(P)_\infty-k_R(Q)_\infty$ is supported on $w_3,\dots,w_s$, which do not meet $\mathsf S^+$. Hence, near the support
of $G$, the divisor of $\theta$ is $k_DZ_P-k_RZ_Q+m\,\iota_D\iota_2\,G$, and
\[
  \cO_G(-m\,\iota_D\iota_2\,G)\cong\cO_{\tX_0}(k_DZ_P-k_RZ_Q)|_G .
\]
We apply \cref{lem:restrict-two} with $J=\tL_1$, $\mathcal D_1=k_DZ_P$ and $\mathcal D_2=k_RZ_Q$. The divisor $G$ is
of fiber type by \ref{thm:pencil-two:a} (as in the proof of
\cref{thm:pencil-one}\ref{thm:pencil-one:e}), and $J$ satisfies the hypotheses by
\ref{thm:pencil-two:c}. By \cref{lem:places}, $Z_P$ and $Z_Q$ meet $\partial \tX_0$ only in points
of $\tL_1$ that lie on no other boundary component, in points of $\tD$, and, for $Z_Q$, in a point
of the end $w_s$ of $\tilde\gamma^0_D$. Here, $\tD\notin \mathsf S^+$, and $w_s\notin \mathsf S^+$ because $s\ge3$. Both
$\mathcal D_1\cdot\tL_1$ and $\mathcal D_2\cdot\tL_1$ equal $k_Rk_D$. Hence the right-hand side is trivial, and so
is $\cO_G(-m\,\iota_D\iota_2\,G)$. Since $\cO_G(G)$ has degree $0$ on every component of $G$ and its
$(m\,\iota_D\iota_2)$-th power is trivial, $\cO_G(G)\cong\cO_G$ by \cref{lem:normal-trivial}.

The rest is as in the proof of \cref{thm:pencil-one}\ref{thm:pencil-one:e},~\ref{thm:pencil-one:f},
with $U$, $\mathsf S^+$, the chain $w_3,\dots,w_s$, $2k_R$ and $2k_D$ in place of $w_1$, $\mathsf S$,
the chain $w_2,\dots,w_s$, $k_R$ and $k_D$. The curve $U$ is a smooth rational curve not in
$\mathsf S^+$ with $G\cdot U=1$ by \ref{thm:pencil-two:a}. The chain $w_3,\dots,w_s$ is not empty
because $s\ge3$, and the polar divisors are supported on $\mathsf S^+\cup\{w_2,\dots,w_s\}$. By
\cref{lem:places}, $Z_P$ and $Z_Q$ meet $\tilde\gamma^0_D$ at most in its end $w_s\ne U$, so they do
not meet $U$. The pole orders are $\mult_U(P)_\infty=2k_R$ and $\mult_U(Q)_\infty=2k_D$ by
\ref{thm:pencil-two:b}, and $2g(\Phi)-2=G\cdot K=(d_\Lambda-1)(\tilde d_2-1)-2$ gives $g(\Phi)=g$.
\end{proof}

\begin{remark}[The coefficient along the line at infinity]\label{rem:pencil-line}
The divisors $G$ of \cref{thm:pencil-one,thm:pencil-two} are divisors on $\tX_0$, where the line at
infinity of the domain is not marked. Let $(x_1,x_2)$ be polynomial coordinates in which $P$ has two points
at infinity, and let $\pi_Y\colon Y\to \tX_0$ and $\tl\subset Y$ be as in \cref{subsec:line}. Then the
coefficient of $\pi_Y^*G$ at $\tl$ is $\tilde d_2(2d_H+n)$. Indeed, $G=U^*+\tilde d_2\,\tD^*$ with $U=w_1$,
respectively $U=w_2$, and the chain of $\tilde\gamma^0_D$ beyond $U$ has determinant $-d_\infty$ by
\cref{thm:pencil-one}\ref{thm:pencil-one:a}, respectively \ref{hyp:two-b}. By \cref{lem:line}, the
coefficient is
\[
  \ell_Y(U_Y,\tl)+\tilde d_2\,\ell_Y(\tD,\tl)=-\tilde d_2\,d_\infty+\tilde d_2\,d_H=\tilde d_2(2d_H+n) .
\]
By the argument of \cref{lem:line}\ref{lem:line:a}, the pull-back to the surface $\tX_0^{l}$ of
\cref{rem:with-line} of a divisor $\mathcal D$ supported on $\partial \tX_0$ is
$\sum_C(\mathcal D\cdot C)\,(C^{l})^*$, where $C^{l}$ is the proper transform of $C$ and the duals
are taken in $\partial \tX_0^{l}$. For $G$, this is $U^*+\tilde d_2\,\tD^*$. Its support is
$\mathsf S$, respectively $\mathsf S^+$, with $\Lambda^l_{\tL_2}\cup\tl\cup\Lambda^l_{\tD}$ in place of
$\Lambda^0$, because the curves contracted by $\tX_0^{l}\to \tX_0$ are mapped to points of
$\tL_2\cup\Lambda^0$. Its coefficients at the proper transforms of the components of
$\partial \tX_0$ are those of $G$. The morphism $\pi_Y$ factors through $\tX_0^{l}$
\textup{(}\cref{rem:with-line}\textup{)}, and pulling back from $\tX_0^{l}$ to $Y$ does not change
the coefficient at the proper transform $\tl$. So the coefficient at $\tl$ of the pull-back of
$\mathcal D$ is the same on $Y$ and on $\tX_0^{l}$, for instance for the polar divisors
$(P)_\infty$ and $(Q)_\infty$ of \cref{rem:degrees}.
\end{remark}

\subsection{Proof of \texorpdfstring{\cref{thm:pencil}}{Theorem 1.2}}\label{subsec:proof-pencil}

We now combine the two cases into the proof of \cref{thm:pencil}.

\begin{proof}[Proof of \cref{thm:pencil}]
If $\tilde d_1'=1$, then \ref{hyp:one-a} and \ref{hyp:one-b} hold, and we take $G$ and $\rho$ from
\cref{thm:pencil-one} and put $U=w_1$. If $\tilde d_1'=2$, then \ref{hyp:two-a} holds, and
\ref{hyp:two-b} holds by \cref{lem:parity} because $-d_\infty=d_H+n<\tilde d_D$. In this case we take $G$ and the
pencil $\rho$ from \cref{thm:pencil-two}\ref{thm:pencil-two:a},~\ref{thm:pencil-two:d} and put $U=w_2$.

In both cases, $\rho\colon \tX_0\to\PP^1$ is a morphism with $\rho^*(\infty)=G$, and $G$ is supported
on $\partial \tX_0$. Hence $\rho$ is regular on $\Cd=\tX_0\setminus\partial \tX_0$, that is, its
restriction to $\Cd$ (still denoted $\rho$) is a polynomial. The surface $\tX_0$, the divisor $G$
and the morphism $\rho$ do not involve polynomial coordinates of the domain.

\emph{Item \textup{(d)}.} By \cref{thm:coordinates}, there are polynomial
coordinates $(x_1,x_2)$ in which $P$ has two points at infinity. Let $\pi_Y\colon Y\to \tX_0$ and
$\tl\subset Y$ be as in \cref{subsec:line}. The degree of
$\rho$ in these coordinates is minus its order along $\tl$. As $\rho\circ\pi_Y\colon Y\to\PP^1$ is a
morphism with $(\rho\circ\pi_Y)^*(\infty)=\pi_Y^*G$, this order is minus the coefficient of $\pi_Y^*G$ at
$\tl$, and the coefficient is $\tilde d_2(2d_H+n)$ by \cref{rem:pencil-line}.

\emph{Item \textup{(c)}.} The polar divisor of $\rho$ is $G$. It is supported on the boundary and
given by \cref{thm:pencil-one}\ref{thm:pencil-one:b} and
\cref{thm:pencil-two}\ref{thm:pencil-two:a}, which also give $G\cdot C=0$ for every component $C$
of $G$. The boundary component $U$ is a section of $\rho$
(\cref{thm:pencil-one}\ref{thm:pencil-one:e}, \cref{thm:pencil-two}\ref{thm:pencil-two:d}), and it
carries the points $\infty_\Phi=\Phi\cap U$.

\emph{Item \textup{(a)}.} A general fiber of $\rho$ on $\tX_0$ is a smooth connected curve $\Phi$
(\cref{thm:pencil-one}\ref{thm:pencil-one:e}, \cref{thm:pencil-two}\ref{thm:pencil-two:d}), hence
irreducible. The corresponding fiber of the polynomial is $\Phi\setminus\partial \tX_0$, which is
therefore irreducible, and $\Phi$ is its smooth projective model. In both cases,
$2g(\Phi)-2=G\cdot K=(d_\Lambda-1)(\tilde d_2-1)-2$
\textup{(}\cref{thm:pencil-one}\ref{thm:pencil-one:d},~\ref{thm:pencil-one:e} and
\cref{thm:pencil-two}\ref{thm:pencil-two:b},~\ref{thm:pencil-two:d}\textup{)}, so
$g(\Phi)=\frac12(\tilde d_2-1)(d_\Lambda-1)$.

The points at infinity of the fiber are the points of $\Phi\cap\partial \tX_0$. Since $\Phi$ is
disjoint from $G$ and $\Phi\cdot C=G\cdot C$ for every boundary component $C$, the curve $\Phi$
meets only $U$, in the single point $\infty_\Phi$, and $\tD$, with $\Phi\cdot\tD=\tilde d_2$
(\cref{thm:pencil-one}\ref{thm:pencil-one:b}, \cref{thm:pencil-two}\ref{thm:pencil-two:a}).
The restriction $\rho|_{\tD}$ has degree $G\cdot\tD=\tilde d_2$ and, in characteristic $0$, is
unramified over a general point $t$, so $\Phi=\rho^{-1}(t)$ meets $\tD$ transversally in
$\tilde d_2$ distinct points. The curves $U\subset\tilde\gamma^0_D$ and $\tD$ are disjoint, so $\infty_\Phi$ is not among
them, and $\Phi$ has exactly $\tilde d_2+1$ points at infinity.

\emph{Item \textup{(b)}.} The $\tilde d_2$ points of $\Phi\cap\tD$ lie on no other boundary component,
and $P$, $Q$ have no pole along $\tD$ (\cref{lem:orders}\ref{lem:orders:a}). So $P|_\Phi$ and
$Q|_\Phi$ are regular there. At $\infty_\Phi$, they have poles of orders $k_R$, $k_D$ if $\tilde d_1'=1$
(\cref{thm:pencil-one}\ref{thm:pencil-one:f}) and $2k_R$, $2k_D$ if $\tilde d_1'=2$
(\cref{thm:pencil-two}\ref{thm:pencil-two:d}), that is, $\tilde d_1'k_R$ and $\tilde d_1'k_D$.
\end{proof}

\section{The genus and the limit curve}\label{sec:limit}

In this section we compute the genus of the general fiber of the pencil of \cref{sec:pencil},
determine the limit of the fibers at the fiber over infinity after a base change, and prove
\cref{thm:limit} and \cref{cor:exclusion}.

Throughout this section, $F$ is an Orevkov map (\cref{ass:class}), and we use the
notation of \cref{sec:boundary,sec:pencil}.
We treat the two cases of \cref{sec:pencil} together, namely $\tilde d_1'=1$ under the hypotheses
of \cref{thm:pencil-one} and $\tilde d_1'=2$ under the hypotheses of \cref{thm:pencil-two}. In both
cases, $G$ and $U$ are as in the proof of \cref{thm:pencil}. The support of $G$ is
$\mathsf S$ if $\tilde d_1'=1$ and $\mathsf S^+=\mathsf S\cup\{w_1\}$ if $\tilde d_1'=2$. It is a connected subtree of
$\partial \tX_0$, so it has simple normal crossings.
For a curve $\Phi$ of the pencil $\rho$, we put $\infty_\Phi=\Phi\cap U$.

\subsection{The genus and the multiplicities}\label{sec:limit:genus}

In both cases, $G\cdot K=(d_\Lambda-1)(\tilde d_2-1)-2$ \textup{(}\cref{thm:pencil-one}\ref{thm:pencil-one:d},
\cref{thm:pencil-two}\ref{thm:pencil-two:b}\textup{)}, so the general fiber of the pencil has genus
$g=\frac12(d_\Lambda-1)(\tilde d_2-1)$ \textup{(}\cref{thm:pencil-one}\ref{thm:pencil-one:e},
\cref{thm:pencil-two}\ref{thm:pencil-two:d}\textup{)}.
Hence $g=0$ if and only if $d_\Lambda=1$ or $\tilde d_2=1$. Since $\tilde d_2\ge2$
(\cref{prop:relations}\ref{prop:relations:D2}), $g=0$ exactly when $d_\Lambda=1$, that is,
$n_2=m$ by \eqref{eq:O11}.

\medskip
By \cref{prop:relations}\ref{prop:relations:D2}, $\tilde d_2\ge2$, so the chain $\tilde\gamma^0_2$ is not empty. The
support of $G$ minus
$\tL_2$ has two or three connected components, all of them chains, which we call the \emph{arms}:
\begin{itemize}
\item arm~1 is $\tilde\gamma^0_Q\cup\tL_1$, ending at $\tL_1$, if $\tilde d_1'=1$, and
$\tilde\gamma^0_Q\cup\tL_1\cup\{w_1\}$, ending at $w_1$, if $\tilde d_1'=2$;
\item arm~2 is $\tilde\gamma^0_2$;
\item arm~3 is $\Lambda^0$, ending at the vertex of $\Lambda^0$ that meets $\tD$. It exists if and only if
$d_\Lambda\ge2$, because $\det\Lambda^0=d_\Lambda$ \textup{(}\cref{def:reduced}\textup{)}.
\end{itemize}
If $d_\Lambda=1$, there is no arm~3, and $\tL_2$ meets $\tD$, which is
not in the support of $G$. Each arm meets $\tL_2$ in one point $z_i$, at one of its vertices,
which we call $C_i$.
As in \cref{sec:pencil}, we write $\mu_C$ for the multiplicity of $G$ at a component $C$. Thus
$\mu_{\tL_2}$ is the multiplicity of $G$ at $\tL_2$, and $\mu_{C_i}$ is its multiplicity at the
vertex $C_i$ of arm~$i$.

\begin{lemma}\label{lem:multiplicities}
Let $\tilde d_1'\in\{1,2\}$, and assume the hypotheses of \cref{thm:pencil-one} if $\tilde d_1'=1$ and
those of \cref{thm:pencil-two} if $\tilde d_1'=2$. Then
\[
  \mu_{\tL_2}=d_\Lambda\tilde d_2,\qquad \gcd(\mu_{\tL_2},\mu_{C_1})=1,\qquad \gcd(\mu_{\tL_2},\mu_{C_2})=d_\Lambda ,
\]
and $d_\Lambda$ and $\tilde d_2$ are coprime. If $d_\Lambda\ge2$, so that arm~3 exists, then
$\gcd(\mu_{\tL_2},\mu_{C_3})=\tilde d_2$.
\end{lemma}

\begin{proof}
We use repeatedly the following consequence of $G\cdot C=0$ for the components $C$ of the
support of $G$ (\cref{thm:pencil-one}\ref{thm:pencil-one:b},
\cref{thm:pencil-two}\ref{thm:pencil-two:a}). Let $t$ be a vertex of one of the arms, with
$t^2=-b_t$. Inside the support of $G$, $t$ meets its neighbors in the chain only (and $\tL_2$
if $t$ is the vertex at $z_i$). Hence the sum of the multiplicities of $G$ at the neighbors of
$t$ in the support of $G$ is $b_t$ times the multiplicity of $G$ at $t$.

\emph{Step 1 ($\mu_{\tL_2}$).} The coefficient $\mu_{\tL_2}$ of $G$ at $\tL_2$ equals
$d_\Lambda\tilde d_2$ by \cref{thm:pencil-one}\ref{thm:pencil-one:b} if $\tilde d_1'=1$, and by
\cref{thm:pencil-two}\ref{thm:pencil-two:a} if $\tilde d_1'=2$.

\emph{Step 2 (arm~1).} Starting from $\tL_2$ and the vertex at $z_1$, the recurrence above
expresses the multiplicity of each next vertex of arm~1 as an integer combination of the two
previous ones. Hence all multiplicities of $G$ along arm~1 are integer combinations of $\mu_{\tL_2}$ and
$\mu_{C_1}$. The end of arm~1, which is $\tL_1$ if $\tilde d_1'=1$ and $w_1$ if $\tilde d_1'=2$, has
multiplicity~$1$ (\cref{thm:pencil-one}\ref{thm:pencil-one:b} and
\cref{thm:pencil-two}\ref{thm:pencil-two:a}, respectively). Therefore $\gcd(\mu_{\tL_2},\mu_{C_1})=1$.

\emph{Step 3 (arm~2).} Let $t_1,\dots,t_r$ ($r\ge1$, as noted before the lemma) be the vertices of
$\tilde\gamma^0_2$, numbered from the side of $\tL_2$. As $t_r$ has no neighbor in the support of $G$
other than $t_{r-1}$, the equations $G\cdot t_i=0$ ($1\le i\le r$) are those of the proof of
\cref{lem:multiplicity}, with $\mu_{\tL_2}$ in place of the coefficient $1$ of $C$. Hence
$\mu_{t_i}=\mu_{\tL_2}\det[t_{i+1},\dots,t_r]/\tilde d_2=d_\Lambda\det[t_{i+1},\dots,t_r]$, and
\[
  \mu_{C_2}=\mu_{t_1}=d_\Lambda\,\tilde d^{\,0\prime}_2,\qquad \tilde d^{\,0\prime}_2=\det[t_2,\dots,t_r].
\]
By the vertex formula \cref{lem:det}\ref{lem:det:a} for the chains $[t_i,\dots,t_r]$, the greatest
common divisor of $\det[t_i,\dots,t_r]$ and $\det[t_{i+1},\dots,t_r]$ does not depend on $i$, so
$\gcd(\tilde d_2,\tilde d^{\,0\prime}_2)=\gcd(\det[t_r],1)=1$. Hence
$\gcd(\mu_{\tL_2},\mu_{C_2})=d_\Lambda\gcd(\tilde d_2,\tilde d^{\,0\prime}_2)=d_\Lambda$.

\emph{Step 4 (arm~3).} Let $d_\Lambda\ge2$. The end vertex of arm~3 meets $\tD$, which is not in the support of $G$,
and it is the only component of $G$ meeting $\tD$. Hence its multiplicity is
$G\cdot\tD=\tilde d_2$ (\cref{thm:pencil-one}\ref{thm:pencil-one:b},
\cref{thm:pencil-two}\ref{thm:pencil-two:a}), and beyond it there is no component of $G$.
Following the recurrence from this end toward $\tL_2$, every multiplicity along arm~3 is a
multiple of $\tilde d_2$. Thus $\tilde d_2\mid \mu_{C_3}$.

\emph{Step 5.} If $d_\Lambda=1$, then $d_\Lambda$ and $\tilde d_2$ are coprime, and nothing is left to
prove. Let $d_\Lambda\ge2$. From $G\cdot\tL_2=0$, the sum $\mu_{C_1}+\mu_{C_2}+\mu_{C_3}$ is a multiple
of $\mu_{\tL_2}$. A common divisor of $d_\Lambda$ and $\mu_{C_3}$ divides $\mu_{\tL_2}$, $\mu_{C_2}$
(Step~3) and $\mu_{C_3}$, hence $\mu_{C_1}$, so it is $1$ by Step~2. As $\tilde d_2\mid\mu_{C_3}$
(Step~4), $d_\Lambda$ and $\tilde d_2$ are coprime, and
$\gcd(\mu_{\tL_2},\mu_{C_3})=\tilde d_2\gcd(d_\Lambda,\mu_{C_3}/\tilde d_2)=\tilde d_2$.
\end{proof}

\subsection{Semistable reduction of a fiber with normal crossings}\label{sec:limit:ssr}

We use three standard facts. In the first one, $\mathcal X$ is a smooth complex surface, not
necessarily compact, $\mathbb D\subset\C$ is a disc centered at $0$ with coordinate $t$, and
$\rho_{\mathbb D}\colon\mathcal X\to\mathbb D$ is a proper surjective holomorphic map.
We write $G=\rho_{\mathbb D}^*(0)=\sum_C\mu_C\,C$ for the central fiber. In the application in
\cref{sec:limit:curve}, it is the divisor $G$ of \cref{sec:pencil}. For an integer $\nu\ge1$ let $\mathbb D'$ be a disc
with coordinate $\tau$, mapped to $\mathbb D$ by $\tau\mapsto t=\tau^\nu$.

\begin{proposition}\label{fact:base-change}
Assume that the support of $G$ has simple normal crossings and that $\nu$ is a common
multiple of all $\mu_C$. Let $\mathcal Y$ be the normalization of
$\mathcal X\times_{\mathbb D}\mathbb D'$, let $\rho_{\mathbb D'}\colon\mathcal Y\to\mathbb D'$ be the projection and
$\mathcal Y_0=\rho_{\mathbb D'}^*(0)$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{fact:base-change:a} The map $\rho_{\mathbb D'}$ is proper, and over $\mathbb D'\setminus\{0\}$ the
surface $\mathcal Y$ is $\mathcal X\times_{\mathbb D}(\mathbb D'\setminus\{0\})$. In particular, the fiber
of $\rho_{\mathbb D'}$ over $\tau\neq0$ is the fiber of $\rho_{\mathbb D}$ over $\tau^\nu$.
\item\label{fact:base-change:b} $\mathcal Y_0$ is reduced and its only singularities are nodes. Over a
point of the support of $G$ that lies on one component only, $\mathcal Y$ is smooth. Over
a point $z\in C\cap C'$ \textup{(}$C\ne C'$\textup{)} there are exactly
$\gcd(\mu_C,\mu_{C'})$ points of $\mathcal Y$; at each of them the pair $(\mathcal Y,\mathcal Y_0)$ is
analytically isomorphic to
\[
  \bigl(\{y_1y_2=\tau^c\},\ \{y_1y_2=0,\ \tau=0\}\bigr)\subset\C^3,\qquad c=\nu/\operatorname{lcm}(\mu_C,\mu_{C'}),
\]
at the origin, the local branches $\{y_1=0\}$ and $\{y_2=0\}$ lying over $C$ and over $C'$. In
particular, the singular points of $\mathcal Y$ are singularities of type $A_{c-1}$ at nodes of
$\mathcal Y_0$.
\item\label{fact:base-change:c} Let $\mathcal Y'\to\mathcal Y$ be the minimal resolution. The
fiber of $\mathcal Y'\to\mathbb D'$ over $0$ is reduced and its only singularities are nodes.
\item\label{fact:base-change:d} Let $C$ be a component of $G$ and $C^\circ$ the
complement in $C$ of the other components. Over $C^\circ$, the map $\mathcal Y_0\to C$ is an unramified
Galois covering \textup{(}not necessarily connected\textup{)} with group $\Z/\mu_C$. The
closure of its total space in $\mathcal Y_0$ is the union of the components of $\mathcal Y_0$ lying over $C$. It
is a disjoint union of smooth curves. If another component $C'$ meets $C$ at $z$, the monodromy
of this covering along a small positive loop in $C^\circ$ around $z$ is the class of $\mu_{C'}$
in $\Z/\mu_C$.
\end{enumerate}
\end{proposition}

In \cref{fact:base-change}\ref{fact:base-change:d}, the group $\Z/\mu_C$ is identified with the
group of $\mu_C$-th roots of unity by $j\mapsto e^{2\pi\mathrm i j/\mu_C}$, and it acts on the
covering through the deck transformations $\tau\mapsto\zeta \tau$ of $\mathbb D'$ over $\mathbb D$, as made
precise in the proof. \Cref{fact:base-change} is the semistable reduction of a fiber with normal
crossings. That the central fiber of $\mathcal Y'$ is reduced with normal crossings is in
\cite[Chapter~III, Propositions~9.1--9.2 and Theorem~10.1]{BHPV} \textup{(}compare
\cite[Proposition~10.4.6]{Liu} for the algebraic counterpart\textup{)}. The local computation
below gives the rest of the statement.

\begin{proof}
The $\nu$-th roots of unity act on $\mathcal X\times_{\mathbb D}\mathbb D'$ by
$(z,\tau)\mapsto(z,\zeta \tau)$ over $\mathcal X$, and hence on $\mathcal Y$. Normalization is local,
so it suffices to describe $\mathcal Y$ over small neighborhoods $V$ of points of
$\mathcal X$.

\ref{fact:base-change:a} The map $\mathcal Y\to\mathcal X\times_{\mathbb D}\mathbb D'$ is finite and
$\mathcal X\times_{\mathbb D}\mathbb D'\to\mathbb D'$ is proper. Over $\mathbb D'\setminus\{0\}$, the projection
$\mathcal X\times_{\mathbb D}\mathbb D'\to\mathcal X$ is a base change of the unramified map
$\mathbb D'\setminus\{0\}\to\mathbb D\setminus\{0\}$, so $\mathcal X\times_{\mathbb D}(\mathbb D'\setminus\{0\})$
is smooth, hence normal.

\emph{A point on one component.} Let $z\in C$ lie on no other component. Choose coordinates
$(\tilde\xi,\tilde\eta)$ on a polydisc $V$ around $z$ with
$C\cap V=\{\tilde\xi=0\}$. Then $t=\varepsilon\tilde\xi^{\mu_C}$ with a unit $\varepsilon$. Replacing $\tilde\xi$ by
$\varepsilon^{1/\mu_C}\tilde\xi$, we may assume $t=\tilde\xi^{\mu_C}$. Over $V$,
\[
  \mathcal X\times_{\mathbb D}\mathbb D'=\{\tau^\nu=\tilde\xi^{\mu_C}\}=\bigcup_{\zeta^{\mu_C}=1}Z_\zeta,\qquad
  Z_\zeta=\{\tau^{\nu/\mu_C}=\zeta\tilde\xi\}.
\]
Each $Z_\zeta$ is smooth, with coordinates $(\tau,\tilde\eta)$, and two of them meet only over
$\{\tau=0\}$. So over $V$ the normalization is the disjoint union of the $\mu_C$ surfaces $Z_\zeta$.
On each of them, $\tau$ is a coordinate, so $\mathcal Y_0$ is reduced and smooth there and maps isomorphically
onto $C\cap V$. The function $\omega=\tau^{\nu/\mu_C}/\tilde\xi$ equals $\zeta$ on $Z_\zeta$, and a $\nu$-th
root of unity $\zeta_0$ maps $Z_\zeta$ to $Z_{\zeta_0^{\nu/\mu_C}\zeta}$. Hence over $C^\circ$ the map
$\mathcal Y_0\to C^\circ$ is a covering of degree $\mu_C$. The $\nu$-th roots of unity act on its
fibers through $\zeta_0\mapsto\zeta_0^{\nu/\mu_C}$, and their images, the $\mu_C$-th roots of unity, act
simply transitively. This is the Galois covering of \ref{fact:base-change:d}, with the group
$\Z/\mu_C$, identified with the $\mu_C$-th roots of unity as after the statement.

\emph{A point on two components.} Let $z\in C\cap C'$. Choose
coordinates $(\tilde\xi,\tilde\eta)$ on a polydisc $V$ around $z$ with $C=\{\tilde\xi=0\}$, $C'=\{\tilde\eta=0\}$. Then
$t=\varepsilon\tilde\xi^{\mu_C}\tilde\eta^{\mu_{C'}}$ with a unit $\varepsilon$, and replacing $\tilde\xi$ by
$\varepsilon^{1/\mu_C}\tilde\xi$, we may assume $t=\tilde\xi^{\mu_C}\tilde\eta^{\mu_{C'}}$. Put $\delta=\gcd(\mu_C,\mu_{C'})$, $\mu_C=\delta a$ and
$\mu_{C'}=\delta a'$, so
that $\operatorname{lcm}(\mu_C,\mu_{C'})=\delta aa'$, and $c=\nu/(\delta aa')$, an integer. Then
$\nu=\delta aa'c$ and
\[
  \tau^\nu-\tilde\xi^{\mu_C}\tilde\eta^{\mu_{C'}}=\prod_{\zeta^\delta=1}\bigl(\tau^{aa'c}-\zeta\,\tilde\xi^{a}\tilde\eta^{a'}\bigr).
\]
Let $A_c=\{(y_1,y_2,\tau)\in\C^3: y_1y_2=\tau^c\}$. For each $\delta$-th root of unity $\zeta$, choose $\zeta'$
with
$\zeta'^{a}=\zeta^{-1}$ and let
\[
  \psi_\zeta\colon A_c\to\C^3,\qquad (y_1,y_2,\tau)\mapsto(\tilde\xi,\tilde\eta,\tau)=(\zeta' y_1^{a'},\,y_2^{a},\,\tau).
\]
Then $\zeta(\zeta'
y_1^{a'})^{a}(y_2^{a})^{a'}=(y_1y_2)^{aa'}=\tau^{aa'c}$, so
$\psi_\zeta$ maps $A_c$
into the hypersurface $Z_\zeta=\{\tau^{aa'c}=\zeta\tilde\xi^{a}\tilde\eta^{a'}\}$, and it is
finite, being the
restriction of a finite map $\C^3\to\C^3$. Let $\psi\colon\coprod_\zeta A_c\to
Z=\{\tau^\nu=\tilde\xi^{\mu_C}\tilde\eta^{\mu_{C'}}\}$
be the map given by all $\psi_\zeta$ (restricted to the preimage of $V\times\mathbb D'$). The open
set $Z^\circ=Z\cap\{\tilde\xi\tilde\eta \tau\ne0\}$ is smooth and dense in $Z$ (its complement in $Z$ is the
curve $\{\tau=0,\ \tilde\xi\tilde\eta=0\}$, and $Z$ is a hypersurface). Over $Z^\circ$, the map $\psi$ is
bijective. Indeed, a point of $Z^\circ$ lies on exactly one $Z_\zeta$, and there $y_1$ and $y_2$
are determined by $y_1^{a'}=\zeta'^{-1}\tilde\xi$, $y_1^{a}=\tau^{ca}/\tilde\eta$ (because
$y_2^{a}=\tilde\eta$ and
$y_1y_2=\tau^c$) and $y_2=\tau^c/y_1$. Explicitly, if $ia+ja'=1$, then
$y_1=(\tau^{ca}/\tilde\eta)^{i}(\zeta'^{-1}\tilde\xi)^{j}$. Conversely, a direct computation with
$\tau^{aa'c}=\zeta\tilde\xi^{a}\tilde\eta^{a'}$ shows that this $y_1$ and $y_2=\tau^c/y_1$ satisfy
$y_1^{a'}=\zeta'^{-1}\tilde\xi$ and $y_2^{a}=\tilde\eta$. A bijective holomorphic map between complex
manifolds is biholomorphic, so $\psi$ is finite and bimeromorphic. Since $A_c$ is normal, $\psi$
is the normalization of $Z$ over $V$.

The preimage of $z$ consists of the $\delta$ origins of the copies of $A_c$.
On $A_c$, the fiber $\{\tau=0\}$ is
$\operatorname{Spec}\C[y_1,y_2,\tau]/(y_1y_2-\tau^c,\tau)\cong\operatorname{Spec}\C[y_1,y_2]/(y_1y_2)$, a
reduced curve with a node at the origin. Its local branches are the $y_2$-axis $\{y_1=\tau=0\}$,
which lies over $\{\tilde\xi=0\}=C$, and the $y_1$-axis, which lies over $C'$. The surface $A_c$ is smooth if $c=1$ and
has an $A_{c-1}$ singularity at the origin if $c\ge2$. Together with the case of a point on one
component, this proves \ref{fact:base-change:b}. It also proves the statement of
\ref{fact:base-change:d} about the closure. The closure of the part of $\mathcal Y_0$ over $C^\circ$ is
smooth at the points over $C\cap C'$, where it is the $y_2$-axis. Two of its components do
not meet, because at each point of $\mathcal Y_0$ over a node of the support the two local branches lie over
different components.

\emph{Monodromy.} Keep the coordinates at $z\in C\cap C'$. Over $C^\circ\cap V$, consider the
function $\omega=\tau^{\nu/\mu_C}/\tilde\xi$ on the part of $\mathcal Y_0$ lying over $C$. As $\nu/\mu_C=a'c$, on the
copy of
$A_c$ indexed by $\zeta$ we have
\[
  \omega=\frac{\tau^{a'c}}{\zeta' y_1^{a'}}=\frac{(\tau^c/y_1)^{a'}}{\zeta'}=\frac{y_2^{a'}}{\zeta'},
\]
so $\omega$ extends holomorphically to the local branch over $C$, where $\tilde\eta=y_2^{a}$, and there
$\omega^{\mu_C}=y_2^{aa'\delta}/\zeta'^{a\delta}=\tilde\eta^{\mu_{C'}}$ (as $\zeta'^{a\delta}=\zeta^{-\delta}=1$). The
function $\omega$
separates the $\mu_C$ points of $\mathcal Y_0$ over a point of $C^\circ\cap V$, and along the loop
$\theta\mapsto(0,re^{\mathrm i\theta})$, $0\le\theta\le2\pi$, in $C^\circ$, a continuous branch
of $\omega$ with $\omega^{\mu_C}=\tilde\eta^{\mu_{C'}}$ is multiplied by $e^{2\pi\mathrm i\mu_{C'}/\mu_C}$. On the other hand, a
$\nu$-th root of unity $\zeta_0$ multiplies $\omega$ by $\zeta_0^{\nu/\mu_C}$. Hence the monodromy along the loop is the
deck transformation given by any $\zeta_0$ with $\zeta_0^{\nu/\mu_C}=e^{2\pi\mathrm i\mu_{C'}/\mu_C}$, that
is, the class of $\mu_{C'}$ in $\Z/\mu_C$. This proves
\ref{fact:base-change:d}.

\ref{fact:base-change:c} The surface $\mathcal Y$ is smooth except at the points of
\ref{fact:base-change:b} with $c\ge2$, and there it suffices to resolve $A_c$. Its minimal
resolution is covered by the charts $\C^2$ with coordinates $(s_i,s_i')$, $0\le i\le c-1$, on which
\[
  y_1=s_i^{i+1}s_i'^{i},\qquad y_2=s_i^{c-1-i}s_i'^{c-i},\qquad \tau=s_is_i' .
\]
The exceptional curve is a chain of $c-1$ smooth rational $(-2)$-curves. In each chart the fiber
$\{\tau=0\}=\{s_is_i'=0\}$ is reduced with normal crossings, so the central fiber of
$\mathcal Y'\to\mathbb D'$ is reduced and has only nodes.
\end{proof}

\begin{proposition}[Semicontinuity]\label{fact:semicontinuity}
Let $\rho_B\colon\mathcal Y\to B$ be a smooth proper family of curves and $\mathcal L$ a line bundle
on $\mathcal Y$, and write $\mathcal Y_b$ for the fiber over $b\in B$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{fact:semicontinuity:a} If $\rho_B$ is a projective morphism of algebraic varieties,
then for every integer $r$ the set $\{b\in B: h^0(\mathcal Y_b,\mathcal L|_{\mathcal Y_b})\ge r\}$ is
Zariski closed in $B$.
\item\label{fact:semicontinuity:b} If $\rho_B$ is a proper holomorphic submersion of complex
manifolds, then the function $b\mapsto h^0(\mathcal Y_b,\mathcal L|_{\mathcal Y_b})$ is upper
semicontinuous on $B$.
\end{enumerate}
\end{proposition}

This is \cite[Theorem~III.12.8]{Hartshorne1977} in the algebraic case and Grauert's semicontinuity
theorem \cite[Theorem~I.8.5\,(ii)]{BHPV} in the analytic case \textup{(}originally
\cite[\S7, Satz~3]{Grauert1960}\textup{)}.

\begin{lemma}\label{fact:genus-nodal}
Let $C$ be a connected compact reduced curve whose only singularities are nodes. Then its
arithmetic genus is the sum of the genera of the normalizations of its components and the
first Betti number of its dual graph. The dual graph has one vertex for each component and one
edge for each node, joining the components of its two local branches, so a node of a component on
itself gives a loop.
\end{lemma}

\begin{proof}
Let $\nu\colon\bar C\to C$ be the normalization. Then $\bar C$ is the disjoint union of the
normalizations $\bar C_1,\dots,\bar C_r$ of the components, of genera $g_i$. The exact
sequence $0\to\cO_C\to\nu_*\cO_{\bar C}\to\bigoplus_{\text{nodes}}\C\to0$ gives
$\chi(\cO_C)=\sum_i(1-g_i)-\#\{\text{nodes}\}$. Hence the arithmetic genus of $C$ is
$1-\chi(\cO_C)=\sum_ig_i+(\#\{\text{nodes}\}-r+1)$, and $\#\{\text{nodes}\}-r+1$ is the first Betti
number of the dual graph, which is connected with $r$ vertices and one edge for each node. See also
\cite[Proposition~7.5.4]{Liu}.
\end{proof}

\subsection{The limit curve}\label{sec:limit:curve}

We determine the limit of the fibers of the pencil at its fiber over infinity, after a base
change, and compare the functions with poles at one point on the general fiber with those on the
limit.

Let $\Gamma$ denote the smooth projective model of the affine curve $y_\Gamma^{\tilde d_2}=x_\Gamma^{d_\Lambda}+1$ in
the plane with coordinates $(x_\Gamma,y_\Gamma)$. When
$d_\Lambda$ and $\tilde d_2$ are coprime and at least $2$, this affine curve is smooth, and $\Gamma$ has
exactly one point outside it, which we call the point at infinity $\infty_\Gamma$. Both facts
are shown in Step~6 of the proof of \cref{thm:limit-family}. For a numerical semigroup, we use
the notation
$\sg{d_\Lambda,\tilde d_2}=\{id_\Lambda+j\tilde d_2: i,j\in\Z_{\ge0}\}$.

\begin{theorem}\label{thm:limit-family}
Let $\tilde d_1'\in\{1,2\}$. Assume the hypotheses of \cref{thm:pencil-one} if $\tilde d_1'=1$ and those of
\cref{thm:pencil-two} if $\tilde d_1'=2$, and assume $g\ge1$, that is, $d_\Lambda\ge2$ and $\tilde d_2\ge2$.
Let $\rho\colon \tX_0\to\PP^1$ be the pencil with $\rho^*(\infty)=G$
\textup{(}\cref{thm:pencil-one}\ref{thm:pencil-one:e}, resp.\
\cref{thm:pencil-two}\ref{thm:pencil-two:d}\textup{)}, and for a smooth fiber $\Phi_t$ of
$\rho$ put $\infty_{\Phi_t}=\Phi_t\cap U$.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{thm:limit-family:a} Let $\mathbb D\subset\PP^1$ be a disc around $\infty$, with
coordinate $t$ vanishing at $\infty$, over which all fibers $\Phi_t$, $t\ne0$, are smooth. There
are an integer $\nu\ge1$, a smooth complex surface $\mathcal Y''$ and a smooth proper holomorphic
map $\rho'\colon\mathcal Y''\to\mathbb D'$ to a disc $\mathbb D'$ with coordinate $\tau$ with the
following properties. The fiber of $\rho'$ over $\tau\ne0$ is $\Phi_t$ with $t=\tau^\nu$, and the
fiber over $0$ is isomorphic to $\Gamma$. The points $\infty_{\Phi_{\tau^\nu}}$, $\tau\ne0$, extend to a section
$U'$ of $\rho'$ with $U'(0)=\infty_\Gamma$.
\item\label{thm:limit-family:b} For all smooth fibers $\Phi$ of $\rho$ outside a finite set and
all integers $j\ge0$,
\[
  h^0\bigl(\Phi,\cO(j\,\infty_\Phi)\bigr)\le\#\bigl(\sg{d_\Lambda,\tilde d_2}\cap[0,j]\bigr).
\]
\item\label{thm:limit-family:c} For all integers $j\ge1$,
\[
  \#\bigl(\sg{\tilde d_1'k_R,\tilde d_1'k_D}\cap[1,j]\bigr)\le\#\bigl(\sg{d_\Lambda,\tilde d_2}\cap[1,j]\bigr).
\]
\end{enumerate}
\end{theorem}

In \cref{thm:limit-family}, $g=\frac12(d_\Lambda-1)(\tilde d_2-1)$ (\cref{thm:pencil-one}\ref{thm:pencil-one:d},~\ref{thm:pencil-one:e} and
\cref{thm:pencil-two}\ref{thm:pencil-two:b},~\ref{thm:pencil-two:d}). If $g\ge1$, then $d_\Lambda,\tilde d_2\ge2$. Conversely, if
$d_\Lambda,\tilde d_2\ge2$, then $g>0$, and $g$ is an integer, the genus of the general fiber.

\begin{proof}
In both cases, the general fiber of $\rho$ is a smooth connected curve of
genus $g$, and $U$ is a section of $\rho$ (\cref{thm:pencil-one}\ref{thm:pencil-one:e},
\cref{thm:pencil-two}\ref{thm:pencil-two:d}). Only finitely many fibers are singular, so a disc
$\mathbb D$ as in \ref{thm:limit-family:a} exists. Let $\mathcal X=\rho^{-1}(\mathbb D)$ and
$\rho_{\mathbb D}=t\circ\rho\colon\mathcal X\to\mathbb D$. Then $\rho_{\mathbb D}$ is proper and $\rho_{\mathbb D}^*(0)=G$, whose support
has simple normal crossings and consists of smooth rational curves (beginning of this section).

\ref{thm:limit-family:a}
\emph{Step 1 (base change).} Let $\nu$ be a common multiple of the multiplicities of $G$, and let
$\mathcal Y$, $\rho_{\mathbb D'}\colon\mathcal Y\to\mathbb D'$ and $\mathcal Y_0$ be as in \cref{fact:base-change}. By
\cref{fact:base-change}\ref{fact:base-change:a}, the fiber of $\rho_{\mathbb D'}$ over $\tau\ne0$ is
$\Phi_{\tau^\nu}$, a smooth connected curve of genus $g$.
The curve $\mathcal Y_0$ is connected. Indeed, the map $\mathcal Y\to\mathcal X$ is finite, as a
normalization followed by a base change of $\tau\mapsto\tau^\nu$, so each component of $\mathcal Y_0$
maps onto a component of $G$. If two components $C$, $C'$ of $G$ meet at $z$, a component of
$\mathcal Y_0$ over $C$ passes through a point over $z$, and there the other local branch of
$\mathcal Y_0$ lies on a component over $C'$ (\cref{fact:base-change}\ref{fact:base-change:b}). Let
$e_1$ be the end vertex of arm~1, that is, $e_1=\tL_1$ if $\tilde d_1'=1$ and $e_1=w_1$ if
$\tilde d_1'=2$. Its multiplicity in $G$ is $1$ (\cref{thm:pencil-one}\ref{thm:pencil-one:b},
\cref{thm:pencil-two}\ref{thm:pencil-two:a}), so by \cref{fact:base-change}\ref{fact:base-change:d}
exactly one component of $\mathcal Y_0$ lies over $e_1$. The support of $G$ is connected, so following
a path from any component of $G$ to $e_1$ joins every component of $\mathcal Y_0$ to this one.
Since $\rho_{\mathbb D'}$ is proper and flat ($\mathcal Y$ is reduced and
no component of $\mathcal Y$ lies in $\mathcal Y_0$), the Euler characteristic $\chi(\cO)$ of its fibers is
locally constant on $\mathbb D'$ \cite[Theorem~I.8.5\,(i)]{BHPV}. As $\mathbb D'$ is
connected, it is constant, so the arithmetic genus of $\mathcal Y_0$ is $g$.

\emph{Step 2 (the component over $\tL_2$).} Let $\tL_2^\circ$ be $\tL_2$ minus the three points
$z_1,z_2,z_3$ where the arms meet it. No other component of $G$ meets $\tL_2$. By
\cref{fact:base-change}\ref{fact:base-change:d}, the part of $\mathcal Y_0$ over $\tL_2^\circ$ is a Galois
covering of $\tL_2^\circ$ with group $\Z/\mu_{\tL_2}$ whose monodromy around $z_i$ is the class of $\mu_{C_i}$.
By \cref{lem:multiplicities}, $\gcd(\mu_{\tL_2},\mu_{C_1})=1$, so the monodromy group is all of
$\Z/\mu_{\tL_2}$, and the covering is connected. Let $\Gamma_2$
be the closure of this covering in $\mathcal Y_0$. By \cref{fact:base-change}\ref{fact:base-change:d}, it
is a smooth complete curve, the only component of $\mathcal Y_0$ over $\tL_2$. The number of points of
$\Gamma_2$ over $z_i$ is the number of orbits of the subgroup generated by $\mu_{C_i}$ on $\Z/\mu_{\tL_2}$, that
is, $\gcd(\mu_{\tL_2},\mu_{C_i})$. By \cref{lem:multiplicities}, there is one point over $z_1$, and there are
$d_\Lambda$ points over $z_2$ and $\tilde d_2$ points over $z_3$. By the Riemann--Hurwitz formula for $\Gamma_2\to\tL_2\cong\PP^1$,
\[
  2g(\Gamma_2)-2=-2\mu_{\tL_2}+(\mu_{\tL_2}-1)+(\mu_{\tL_2}-d_\Lambda)+(\mu_{\tL_2}-\tilde d_2)=d_\Lambda\tilde d_2-d_\Lambda-\tilde d_2-1=2g-2
\]
(\cref{thm:pencil-one}\ref{thm:pencil-one:d},~\ref{thm:pencil-one:e},
\cref{thm:pencil-two}\ref{thm:pencil-two:b}). So $\Gamma_2$ has genus $g$. We
denote by $\infty_\Gamma$ the unique point of $\Gamma_2$ over $z_1$.

\emph{Step 3 (the other components).} By \cref{fact:base-change}\ref{fact:base-change:c}, the fiber
$\mathcal Y_0'$ of $\mathcal Y'\to\mathbb D'$ over $0$ is reduced with only nodes. It is connected,
because $\mathcal Y_0$ is connected and the fibers of $\mathcal Y'\to\mathcal Y$ are points or the chains
of curves in the proof of \cref{fact:base-change}\ref{fact:base-change:c}. It has arithmetic genus
$g$ by the argument of Step~1. It contains the strict transform of $\Gamma_2$, which is isomorphic
to $\Gamma_2$ and has genus $g$. By \cref{fact:genus-nodal}, all other components are rational and
the dual graph is a tree, so it has no loops. Hence $\mathcal Y_0'$ consists of $\Gamma_2$ and smooth
rational curves, and $\mathcal Y_0'$ minus $\Gamma_2$ is a disjoint union of trees of smooth rational
curves, each attached to $\Gamma_2$ at one point.

\emph{Step 4 (contracting the trees).} Since $\mathcal Y_0'$ is reduced, a component $J\ne\Gamma_2$ that is
a leaf of the dual graph is a smooth rational curve meeting the other components in one point,
transversally. From $J\cdot \mathcal Y_0'=0$, we get $J^2=-J\cdot(\mathcal Y_0'-J)=-1$. By Grauert's criterion and
Castelnuovo's
theorem \cite[Theorems~III.2.1, III.4.1 and~III.4.2]{BHPV}, $J$ can be contracted to a smooth point
of a smooth surface. The
image of the component meeting $J$ is smooth at that point, since it met $J$ transversally in
one point. So the new central fiber is again reduced with only nodes, its dual graph is the old
one minus a leaf, and $\Gamma_2$ is unchanged.
A tree with at least two vertices has at least two leaves, so we may repeat this until all
rational curves are contracted. We obtain a smooth surface $\mathcal Y''$ with a proper map
$\rho'\colon\mathcal Y''\to\mathbb D'$ whose fiber over $0$ is $\Gamma_2$, with multiplicity one.
Since this fiber is smooth and reduced, $d\tau$ does not vanish along it, so $\rho'$ is smooth over
a neighborhood of $0$. Over $\tau\ne0$, it is smooth by the choice of $\mathbb D$. The modifications
in Steps~1--4 do not change the family over $\mathbb D'\setminus\{0\}$.

\emph{Step 5 (the section).} The component $U$ meets the support of $G$ only at the point
$z_0=U\cap e_1$, transversally, because its other neighbor in $\partial\tX_0$, if any, is a vertex of
$\tilde\gamma^0_D$ outside the support of $G$ (\cref{thm:pencil-one}\ref{thm:pencil-one:b},
\cref{thm:pencil-two}\ref{thm:pencil-two:a}). The point $z_0$
lies on no other component of $G$, and $e_1$ has multiplicity $1$, so near $z_0$ we have $t=\tilde\xi$
for a local equation $\tilde\xi$ of $e_1$. Hence the map $\rho_{\mathbb D}$ is smooth near
$z_0$, and so is the base change $\tau^\nu=\tilde\xi$. Since $U$ is a section of $\rho$, the preimage of
$U\cap\mathcal X$ in $\mathcal X\times_{\mathbb D}\mathbb D'$ is a section of the projection to
$\mathbb D'$. It passes through the smooth point over $z_0$, where neither the normalization nor
the resolution changes anything. Its image in $\mathcal Y''$ is a section $U'$ of $\rho'$
with $U'(\tau)=\infty_{\Phi_{\tau^\nu}}$ for $\tau\ne0$, and $U'(0)$ is the image of a point over
$z_0$ of the component $J_1$ of $\mathcal Y_0'$ over $e_1$.

Let $\Upsilon$ be the connected component of $\mathcal Y_0'$ minus $\Gamma_2$ that contains $J_1$. In Step~4, it
is contracted to the point where it is attached to $\Gamma_2$, and we show that this point is
$\infty_\Gamma$.
The image of $\Upsilon$ in the support of $G$ under $\mathcal Y'\to\mathcal Y\to\mathcal X$ is connected
and contains $z_0$. It does not meet $\tL_2^\circ$ (Step~2), because the only component of
$\mathcal Y_0'$ over $\tL_2$ is $\Gamma_2$ and the curves contracted by $\mathcal Y'\to\mathcal Y$ lie
over nodes of the support of $G$. The support of $G$ minus $\tL_2^\circ$ is the disjoint union of
the three closed arms, so the image lies in arm~1. The point where $\Upsilon$ meets $\Gamma_2$ maps both into arm~1 and into $\tL_2$, hence to
$z_1$, and the only point of $\Gamma_2$ over $z_1$ is $\infty_\Gamma$. Hence, after the
contractions of Step~4, $U'(0)=\infty_\Gamma$.

\emph{Step 6 (the equation of $\Gamma_2$).} The map $\Gamma_2\to\tL_2\cong\PP^1$ is a Galois
covering with group $\Z/\mu_{\tL_2}$, and $\Z/\mu_{\tL_2}\cong\Z/d_\Lambda\times\Z/\tilde d_2$ because $\mu_{\tL_2}=d_\Lambda\tilde d_2$ and
$\gcd(d_\Lambda,\tilde d_2)=1$ (\cref{lem:multiplicities}). The inertia group at a point over $z_i$ is the
subgroup generated by $\mu_{C_i}$. It is all of $\Z/\mu_{\tL_2}$ over $z_1$, the subgroup of order $\mu_{\tL_2}/d_\Lambda=\tilde d_2$
over $z_2$, and the subgroup of order $\mu_{\tL_2}/\tilde d_2=d_\Lambda$ over $z_3$. We write $\Z/d_\Lambda$ and
$\Z/\tilde d_2$ for the subgroups of order $d_\Lambda$ and $\tilde d_2$.

The quotient $\Gamma_2/(\Z/\tilde d_2)\to\tL_2$ is a cyclic covering of degree $d_\Lambda$. Its ramification
at a point is the image of the inertia group in $(\Z/\mu_{\tL_2})/(\Z/\tilde d_2)$. Hence it is totally ramified
over $z_1$ and over $z_3$ (as $(\Z/d_\Lambda)\cap(\Z/\tilde d_2)=0$) and unramified elsewhere, in particular
over $z_2$. By the Riemann--Hurwitz formula, its genus is $0$. Choose the coordinate $\lambda$ on $\tL_2$ with
$\lambda(z_1)=\infty$, $\lambda(z_3)=0$, $\lambda(z_2)=-1$. On $\Gamma_2/(\Z/\tilde d_2)\cong\PP^1$, the function $\lambda$ has a
single zero and a single pole, each of order $d_\Lambda$, so there is a coordinate $x_\Gamma$ on
$\Gamma_2/(\Z/\tilde d_2)$ with $\lambda=x_\Gamma^{d_\Lambda}$. In the same way $\Gamma_2/(\Z/d_\Lambda)\to\tL_2$ is cyclic of
degree $\tilde d_2$, totally ramified over $z_1$ and $z_2$ only, and there is a coordinate $y_\Gamma$ on
$\Gamma_2/(\Z/d_\Lambda)$ with $\lambda+1=y_\Gamma^{\tilde d_2}$. Pulled back to $\Gamma_2$,
\[
  y_\Gamma^{\tilde d_2}=x_\Gamma^{d_\Lambda}+1 .
\]
The function field $\C(\Gamma_2)$ contains $\C(x_\Gamma)$ and $\C(y_\Gamma)$, of degrees $d_\Lambda$ and
$\tilde d_2$ over $\C(\lambda)$. As $d_\Lambda$ and $\tilde d_2$ are coprime, $\C(x_\Gamma,y_\Gamma)$ has degree divisible by
$d_\Lambda\tilde d_2=[\C(\Gamma_2):\C(\lambda)]$ over $\C(\lambda)$, so $\C(\Gamma_2)=\C(x_\Gamma,y_\Gamma)$. Hence $\Gamma_2$
is the smooth projective model $\Gamma$ of $y_\Gamma^{\tilde d_2}=x_\Gamma^{d_\Lambda}+1$.

The functions $x_\Gamma$ and $y_\Gamma$ have poles only over $\lambda=\infty$, that is, only at
$\infty_\Gamma$. As $\lambda$ has a simple pole at $z_1$ and $\infty_\Gamma$ is totally ramified of
index $\mu_{\tL_2}$, the pole orders are $\mu_{\tL_2}/d_\Lambda=\tilde d_2$ for $x_\Gamma$ and $\mu_{\tL_2}/\tilde d_2=d_\Lambda$ for $y_\Gamma$.
Therefore $(x_\Gamma,y_\Gamma)$ maps $\Gamma_2\setminus\{\infty_\Gamma\}$ finitely and birationally onto
the affine curve $y_\Gamma^{\tilde d_2}=x_\Gamma^{d_\Lambda}+1$. The affine curve is smooth. Indeed, at a singular
point, $\tilde d_2 y_\Gamma^{\tilde d_2-1}=d_\Lambda x_\Gamma^{d_\Lambda-1}=0$, so $x_\Gamma=y_\Gamma=0$, which is not on the curve.
Hence this map is an isomorphism, and $\infty_\Gamma$ is the unique point at infinity of
$\Gamma$. This proves \ref{thm:limit-family:a}.

\ref{thm:limit-family:b} We first compute the right-hand side. By Step~6, the functions $x_\Gamma$
and $y_\Gamma$ on $\Gamma$ have poles of orders $\tilde d_2$ and $d_\Lambda$ at $\infty_\Gamma$ and no other
poles, so every element of $\sg{d_\Lambda,\tilde d_2}$ is a non-gap at $\infty_\Gamma$.
As $d_\Lambda$ and $\tilde d_2$ are coprime, the number of positive integers not in
$\sg{d_\Lambda,\tilde d_2}$ is $\frac12(d_\Lambda-1)(\tilde d_2-1)=g$ (Sylvester). By the Weierstrass gap
theorem, a consequence of the Riemann--Roch theorem, a point of a curve of genus $g$ has exactly $g$
gaps, all at most $2g-1$, and $h^0(\cO(j\,\infty_\Gamma))$ is the number of non-gaps in $[0,j]$.
Hence the set of non-gaps at $\infty_\Gamma$ is exactly $\sg{d_\Lambda,\tilde d_2}$, and
\[
  h^0\bigl(\Gamma,\cO(j\,\infty_\Gamma)\bigr)=\#\bigl(\sg{d_\Lambda,\tilde d_2}\cap[0,j]\bigr)\qquad(j\ge0);
\]
for $j\ge2g-1$ this is $j+1-g$.

Apply \cref{fact:semicontinuity}\ref{fact:semicontinuity:b} to $\rho'$ and the line bundle
$\cO(jU')$ on $\mathcal Y''$. Its restriction to the fiber over $\tau$ is
$\cO(j\,U'(\tau))$, so for $\tau\ne0$ close to $0$ and $t=\tau^\nu$,
\[
  h^0\bigl(\Phi_t,\cO(j\,\infty_{\Phi_t})\bigr)\le h^0\bigl(\Gamma,\cO(j\,\infty_\Gamma)\bigr).
\]
Next, let $B\subset\PP^1$ be the Zariski open set over which the fibers of $\rho$ are smooth. It
contains $\mathbb D\setminus\{\infty\}$. Apply
\cref{fact:semicontinuity}\ref{fact:semicontinuity:a} to $\rho\colon\rho^{-1}(B)\to B$ and the
line bundle $\cO(jU)$. The set of $t\in B$ at which $h^0(\Phi_t,\cO(j\,\infty_{\Phi_t}))$ takes its minimal
value is a non-empty Zariski open set, so its complement in $B$ is finite. The minimal value is
at most the value at a point $t$ close to $\infty$, hence at most
$h^0(\Gamma,\cO(j\,\infty_\Gamma))$. So for each $j$ the inequality of \ref{thm:limit-family:b}
holds for all smooth fibers outside a finite set. For $j\ge2g-1$, on every smooth fiber
$h^0(\Phi,\cO(j\,\infty_\Phi))=j+1-g$ by the Riemann--Roch theorem, which equals the right-hand side. Hence
only the finitely many values $j\le2g-2$ have to be considered, and a finite set of fibers
suffices for all $j$.

\ref{thm:limit-family:c} By \cref{thm:pencil-one}\ref{thm:pencil-one:f} (for $\tilde d_1'=1$),
resp.\ \cref{thm:pencil-two}\ref{thm:pencil-two:d} (for $\tilde d_1'=2$), for all fibers $\Phi$ outside
a finite set, the restrictions $P|_\Phi$ and $Q|_\Phi$ have poles only at $\infty_\Phi$, of orders $\tilde d_1'k_R$
and $\tilde d_1'k_D$. Choose a smooth fiber $\Phi$ outside this finite set and outside the finite set of
\ref{thm:limit-family:b}. For
$i,i'\ge0$, the restriction of $P^iQ^{i'}$ to $\Phi$ is regular outside $\infty_\Phi$ and has a pole of order
$i\tilde d_1'k_R+i'\tilde d_1'k_D$ at $\infty_\Phi$. So every element of $\sg{\tilde d_1'k_R,\tilde d_1'k_D}$ is a non-gap at
$\infty_\Phi$, and
\[
  \#\bigl(\sg{\tilde d_1'k_R,\tilde d_1'k_D}\cap[0,j]\bigr)\le h^0\bigl(\Phi,\cO(j\,\infty_\Phi)\bigr)
  \le\#\bigl(\sg{d_\Lambda,\tilde d_2}\cap[0,j]\bigr)
\]
by \ref{thm:limit-family:b}. Both sets contain $0$, and removing it gives \ref{thm:limit-family:c}.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:limit} and Corollary~\ref{cor:exclusion}}{Theorem 1.3 and Corollary 1.4}}\label{sec:limit:proofs}

We first draw a numerical consequence of \cref{thm:limit-family}, and then prove
\cref{thm:limit} and \cref{cor:exclusion}.

\begin{corollary}\label{cor:limit-min}
Let $\tilde d_1'\in\{1,2\}$ and assume the hypotheses of \cref{thm:pencil-one} if $\tilde d_1'=1$ and those
of \cref{thm:pencil-two} if $\tilde d_1'=2$. If $\tilde d_2\ge2$ and $d_\Lambda\ge2$, then
\[
  \tilde d_1'\cdot\min(k_R,k_D)\ \ge\ \min(\tilde d_2,d_\Lambda).
\]
\end{corollary}

\begin{proof}
Under these hypotheses, $g\ge1$. Put $j=\tilde d_1'\min(k_R,k_D)$. Then $j\ge1$, because $k_R$ and
$k_D$ are positive (\cref{lem:positive}). We apply \cref{thm:limit-family}\ref{thm:limit-family:c}
with this $j$. The left-hand side is at least $1$, since $j$ itself lies in
$\sg{\tilde d_1'k_R,\tilde d_1'k_D}\cap[1,j]$.
Hence $\sg{d_\Lambda,\tilde d_2}$ has a positive element at most $j$. The smallest positive element of
$\sg{d_\Lambda,\tilde d_2}$ is $\min(d_\Lambda,\tilde d_2)$, so $\min(\tilde d_2,d_\Lambda)\le j$.
\end{proof}

\begin{proof}[Proof of \cref{thm:limit}]
Let $F$ be as in \cref{thm:pencil}. By the proof of \cref{thm:pencil}, the hypotheses of
\cref{thm:pencil-one} hold if $\tilde d_1'=1$ and those of \cref{thm:pencil-two} if $\tilde d_1'=2$. By
the same proof, the polynomial $\rho$ of \cref{thm:pencil} is the restriction to $\Cd$ of the pencil
$\rho\colon \tX_0\to\PP^1$ of these theorems. A general fiber $\Phi\subset\tX_0$ of this pencil is
the smooth projective model of the corresponding fiber of the polynomial. The genus of $\Phi$ is
$g=\frac12(d_\Lambda-1)(\tilde d_2-1)$, so $g\ge1$ if and only if $d_\Lambda\ge2$ and $\tilde d_2\ge2$ (see the
remark after \cref{thm:limit-family}).

By \cref{lem:multiplicities}, $d_\Lambda$ and $\tilde d_2$ are coprime. Statement~(a) of \cref{thm:limit}
is \cref{thm:limit-family}\ref{thm:limit-family:a}, in which, over $\mathbb D\setminus\{\infty\}$,
the fibers are the curves $\Phi$ once $\mathbb D$ is small, the family $\rho'$ is the extension after the base
change $t=\tau^\nu$, and the section $U'$ extends the points $\infty_\Phi$. Statements (b) and (c) are
\cref{thm:limit-family}\ref{thm:limit-family:b} and \ref{thm:limit-family:c}, and the final
inequality is \cref{cor:limit-min}.
\end{proof}

\begin{proof}[Proof of \cref{cor:exclusion}]
For an Orevkov map whose numerical data satisfy \eqref{eq:hyp} and $d_\Lambda\ge2$, \cref{thm:limit},
whose hypothesis is $d_\Lambda\ge2$, gives $\tilde d_1'\cdot\min(k_R,k_D)\ge\min(\tilde d_2,d_\Lambda)$. In
the special case $\tilde d_1'=1$, $d_H+n<\tilde d_D$ and $k_D=1$, \eqref{eq:hyp} holds and
$\tilde d_1'\cdot\min(k_R,k_D)\le1$, whereas $\min(\tilde d_2,d_\Lambda)\ge2$ if $d_\Lambda\ge2$, since
$\tilde d_2\ge2$ (\cref{prop:relations}\ref{prop:relations:D2}). Hence $d_\Lambda=1$.
\end{proof}

\section{Consequences and examples}\label{sec:examples}

This section proves \cref{cor:family,cor:orevkov}, works out the pencil of one case of \cref{cor:family}, and applies the results to a known family and to the small solutions of the relations.

\subsection{A two-parameter family}\label{subsec:family}

In this subsection, we prove \cref{cor:family}. We first compute the data that the relations of
\cref{prop:relations} attach to the numbers of this corollary.

\begin{lemma}\label{lem:family-data}
Let $d_2\ge2$ and $d_R\ge2$, and let $F$ be an Orevkov map with
\begin{gather*}
  N=(2d_2+1)d_R,\quad n=4,\quad m=1,\quad n_1=1,\quad n_2=2,\quad d_D=N-1,\quad d_H=2d_2-3 .
\end{gather*}
Then
\begin{gather*}
  k_R=-d_\infty=2d_2+1,\quad k_D=\iota_D=1,\quad \tilde d_D=N-1,\quad k_2=\iota_2=1,\quad \tilde d_2=d_2,\\
  \tilde d_1'=1,\quad d_\Lambda=2,\quad \tilde d_Q=2d_2d_R-1,\quad d^{\,0}_A=2-d_2 .
\end{gather*}
\end{lemma}

\begin{proof}
By \ref{ass:F2}, $m_1=N/n_1=(2d_2+1)d_R$. By \eqref{eq:O12}, $k_R=m_1/d_R=2d_2+1$, and by
\eqref{eq:O15}, $-d_\infty=d_H+n=2d_2+1$. Again by \eqref{eq:O12}, $\iota_D+k_D(N-1)=m_1=N$ with $\iota_D\ge1$
and $k_D\ge1$ (\cref{lem:positive}). Hence $k_D=\iota_D=1$, and
$\tilde d_D=d_D/\iota_D=N-1$ by \eqref{eq:O11}. By
\eqref{eq:O11}, $d_\Lambda=n_2/m=2$ and $\iota_\Lambda=n/d_\Lambda=2$, so $k_2=1$ by \eqref{eq:O13}. By
\eqref{eq:O13}, $\iota_Q=k_R+k_D=2d_2+2$, and by \eqref{eq:O11}, $m_2=n_1\iota_Q/n_2=d_2+1$. Then
\eqref{eq:O12} gives $\iota_2+k_2d_2=\iota_2+d_2=d_2+1$, so $\iota_2=1$ and $\tilde d_2=d_2/\iota_2=d_2$. The first relation
of \eqref{eq:O14} gives
\[
  \tilde d_1'=\frac{-d_\infty\,n_1d_Rd_D}{m_1\tilde d_D}=\frac{(2d_2+1)\,d_R\,(N-1)}{(2d_2+1)d_R\,(N-1)}=1 .
\]
By \eqref{eq:O10}, $-d_\infty\tilde d_Q=d_\Lambda\tilde d_D\tilde d_2-\tilde d_1'=2d_2(N-1)-1=(2d_2+1)(2d_2d_R-1)$, so $\tilde d_Q=2d_2d_R-1$.
Finally, by \eqref{eq:weights},
$d^{\,0}_A=(d_\Lambda-d_H\tilde d_2)/(-d_\infty)=\bigl(2-(2d_2-3)d_2\bigr)/(2d_2+1)=2-d_2$.
\end{proof}

\begin{proof}[Proof of \cref{cor:family}]
By \cref{lem:family-data}, a map with these data has $\tilde d_1'=1$, $k_D=1$, $d_\Lambda=2$, and
$d_H+n=2d_2+1<(2d_2+1)d_R-1=\tilde d_D$ because $d_R\ge2$. This contradicts the last statement of
\cref{cor:exclusion}, which gives $d_\Lambda=1$.
\end{proof}

For all $d_2,d_R\ge2$, the numbers of \cref{cor:family} are the data of a solution of
\eqref{eq:O8}--\eqref{eq:O15}. The data not given in \cref{lem:family-data} are $m_1=N$,
$\iota_Q=2d_2+2$, $k_Q=N-2d_2-2$, $m_2=d_2+1$, $\iota_\Lambda=2$, $d_Q=(2d_2d_R-1)(d_2+1)$ and
$d_2'=d_Rd_Dd_2-d_Q$. They are positive integers that satisfy \cref{lem:positive}, and each of
\eqref{eq:O9}--\eqref{eq:O15} is an identity in $d_2$ and $d_R$. \eqref{eq:O8} holds because $d_R$
divides $d_D+1$ and $d_2'\equiv1\pmod{d_2}$.
By \cref{lem:family-data}, $\gcd(\tilde d_2,d^{\,0}_A)=\gcd(d_2,2-d_2)=\gcd(d_2,2)$. So for even
$d_2$, \cref{thm:coprime} already excludes these data, and \cref{cor:family} adds those with
$d_2$ odd, among them the data of Orevkov's example.

\begin{remark}\label{rem:family}
We record the degrees of a map in the family of \cref{cor:family}. By \cref{rem:degrees} \textup{(}with $m=1$, where it is
\cite[(16)]{Orevkov2001}\textup{)}, in polynomial coordinates in which $P$ has two points at
infinity a map with these data would have
\begin{align*}
  \deg P&=k_R\tilde d_D\tilde d_2+d_Hd_Dd_2=2d_2(2d_2-1)(N-1),\\
  \deg Q&=k_D\tilde d_D\tilde d_2+\tilde d_2+d_Hd_Rd_2=2d_2(2d_2-1)d_R .
\end{align*}
For $d_2=3$, the family is $N=7d_R$, $d_D=7d_R-1$, $d_H=3$, and the degrees are
$\bigl(30(7d_R-1),30d_R\bigr)$. For $d_2=3$ and $d_R=3$, one gets $N=21$, $(d_R,d_D)=(3,20)$, $d_2=3$, $d_H=3$
and the degrees $(600,90)$. These are the numerical data of Orevkov's example
\cite[\S3, (24)]{Orevkov2001}, whose branch curve is parametrized by polynomials of degrees
$d_Rd_2=9$ and $d_Dd_2=60$ \cite[\S4.1]{Orevkov2001}.
\end{remark}

\subsection{The family \texorpdfstring{$d_H=3$}{dH = 3}}\label{subsec:a3}

In this subsection, we describe the contracted compactification and the pencil that an Orevkov map of
the family of \cref{cor:family} would have when $d_2=3$. Then the numerical data are
\begin{gather*}
  N=7d_R,\quad n=4,\quad m=1,\quad n_1=1,\quad n_2=2,\\
  d_D=7d_R-1,\quad d_2=3,\quad d_H=3
\end{gather*}
with $d_R\ge2$, and, by \cref{lem:family-data},
\begin{gather*}
  k_R=-d_\infty=7,\quad k_D=1,\quad \tilde d_D=7d_R-1,\quad \tilde d_2=3,\\
  \tilde d_Q=6d_R-1,\quad \tilde d_1'=1,\quad d_\Lambda=2,\quad d^{\,0}_A=-1 .
\end{gather*}
By \eqref{eq:weights}, $\tilde d^{\,0}_1=\tilde d_D\tilde d_2d^{\,0}_A-\tilde d_Q=4-27d_R$. By \cref{cor:family}, there is no
Orevkov map with these data. The following proposition describes the contracted compactification
that such a map would have. Its proof uses only the numerical data, the shape of $\partial \tX_0$ given by
\cref{def:reduced} and the rules of \cref{lem:det}. We write the chains of
$\partial \tX_0$ in the notation $[b_1,\dots,b_r]$ of \cref{subsec:determinants}, and $2^{[j]}$ for
$j$ consecutive entries $2$.

\begin{proposition}\label{prop:a3}
Let $F$ be an Orevkov map with the numerical data above, and let $\tX_0$ be its contracted
compactification \textup{(}\cref{def:reduced}\textup{)}.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{prop:a3:tree} The boundary $\partial \tX_0$ is the tree with
\[
  \tL_1^2=-1,\qquad \tL_2^2=-2,\qquad \tD^2=-1,
\]
and the chains
\begin{gather*}
  \tilde\gamma^0_D=[d_R,7],\quad \tilde\gamma^0_Q=[2^{[d_R-2]},3,2,2,2,2]\quad\text{\textup{(}both from the side of
  $\tL_1$\textup{)}},\\
  \tilde\gamma^0_2=[2,2],\quad \Lambda^0=[2],\quad H^0=[2,2].
\end{gather*}
It has $d_R+13$ components.
\item\label{prop:a3:G} The divisor $G=w_1^*+3\,\tD^*$ of \cref{thm:pencil-one} has the
multiplicity $1$ at $\tL_1$. Its multiplicities are $1,\dots,1$ at the $d_R-2$ curves $(-2)$ of
$\tilde\gamma^0_Q$ next to $\tL_1$ and $1$ at the curve $(-3)$ of $\tilde\gamma^0_Q$, followed by $2,3,4,5$. They are $6$
at $\tL_2$, $4,2$ along $\tilde\gamma^0_2$, and $3$ at the curve of $\Lambda^0$. The curve $\tL_1$ and the $d_R-2$
curves $(-2)$ of $\tilde\gamma^0_Q$ next to it can be contracted successively, since each of them is a
$(-1)$-curve when its turn comes. This contraction maps $G$ to a divisor whose support is a tree
of $(-2)$-curves with the dual graph of a fiber of Kodaira type $\mathrm{II}^*$, and whose
multiplicities are $1,2,3,4,5,6,4,2$ and $3$, those of such a fiber. Thus $G$ is a configuration
of type $\mathrm{II}^*$ blown up $d_R-1$ times.
\item\label{prop:a3:PQ} $(Q)_\infty=d_R\,G+w_1$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{prop:a3:tree} By \cref{def:reduced}, $\partial \tX_0$ has the shape
$\tilde\gamma^0_D-\tL_1-\tilde\gamma^0_Q-\tL_2-\Lambda^0-\tD-H^0$, $\tL_2-\tilde\gamma^0_2$, and the components of the chains
have self-intersection at most $-2$. The same definition gives $\det\tilde\gamma^0_D=\tilde d_D=7d_R-1$,
$\det\tilde\gamma^0_Q=\tilde d_Q=6d_R-1$, $\det\tilde\gamma^0_2=\tilde d_2=3$, $\det\Lambda^0=d_\Lambda=2$, $\det H^0=d_H=3$ and
$\det\partial \tX_0=-1$. It also gives the determinants of three branches. The branch of
$\partial \tX_0$ at $\tL_2$ that contains $\tL_1$ has determinant $1$, the branch at $\tL_2$ that
contains $\tD$ has determinant $d^{\,0}_A=-1$, and the branch at $\tD$ that contains $\tL_2$ has
determinant $d_\infty=-7$. A chain is determined by its determinant and the determinant of
the chain without its first vertex (\cref{lem:det}\ref{lem:det:e}). Thus $\tilde d^{\,0\prime}_Q$, $\tilde d^{\,0\prime}_2$ and $d^{\,0\prime}_H$ belong to
$\tilde\gamma^0_Q$ at $\tL_1$, to $\tilde\gamma^0_2$ at $\tL_2$ and to $H^0$ at $\tD$.

\emph{Step 1 (the chains $\tilde\gamma^0_D$, $\tilde\gamma^0_2$, $H^0$, $\Lambda^0$).} Since $\tilde d_1'=1$ and $-d_\infty=7<7d_R-1=\tilde d_D$,
\cref{thm:pencil-one}\ref{thm:pencil-one:a} gives $\tilde d^{\,0\prime}_D=-d_\infty=7$ and $\tL_1^2=-1$. As
$(7d_R-1)/7=d_R-1/7$, $\tilde\gamma^0_D=[d_R,7]$ from the side of $\tL_1$. \Cref{lem:det}\ref{lem:det:b} applied
to the edge joining $\tL_2$ to $\tilde\gamma^0_2$, whose side $\tilde\gamma^0_2$ has determinant $3$, gives
$-1\equiv-\tilde d^{\,0\prime}_2\cdot(1\cdot d^{\,0}_A)=\tilde d^{\,0\prime}_2\pmod3$, so $\tilde d^{\,0\prime}_2\equiv2\pmod3$. As $1\le \tilde d^{\,0\prime}_2<\det\tilde\gamma^0_2=3$ by \cref{lem:det}\ref{lem:det:e},
we get $\tilde d^{\,0\prime}_2=2$ and $\tilde\gamma^0_2=[2,2]$. Applied to the edge joining $\tD$
to $H^0$ it gives $-1\equiv-d^{\,0\prime}_H\,d_\infty=7d^{\,0\prime}_H\pmod3$, so $d^{\,0\prime}_H\equiv2\pmod3$, and in the same way
$d^{\,0\prime}_H=2$ and $H^0=[2,2]$.
The only chain of determinant $2$ is $[2]$, so $\Lambda^0=[2]$.

\emph{Step 2 ($\tilde\gamma^0_Q$).} By the identity $b_1\tilde d_Q=d_\Lambda\tilde d_2+\tilde d^{\,0\prime}_Q$ of the
proof of \cref{thm:pencil-one}\ref{thm:pencil-one:a}, with $b_1=1$, we get
$\tilde d^{\,0\prime}_Q=(6d_R-1)-6=6d_R-7$. Since $11/5=[3,2,2,2,2]$ and $(6j+5)/(6j-1)=2-(6j-7)/(6j-1)$ for $j\ge2$, the chain
with these two determinants $6d_R-1$ and $6d_R-7$ is $[2^{[d_R-2]},3,2,2,2,2]$.

\emph{Step 3 ($\tD$).} Let $\tD^2=-b_D$. The branch at $\tL_2$ that contains $\tD$ is the chain
$\Lambda^0\cup\tD\cup H^0=[2,b_D,2,2]$, of determinant $d^{\,0}_A=-1$. Expanding along the first vertex,
$\det[2,b_D,2,2]=2(3b_D-2)-3=6b_D-7$. Hence $b_D=1$.

\emph{Step 4 ($\tL_2$).} Let $\tL_2^2=-b_2$, let $t$ be the vertex of $\tilde\gamma^0_Q$
meeting $\tL_2$, and $d^{\,0\prime}_T=\det\bigl(\tilde\gamma^0_D\cup\tL_1\cup(\tilde\gamma^0_Q\setminus t)\bigr)$, the determinant of the branch at $\tL_2$ that contains $\tL_1$, without its vertex next to $\tL_2$. Then
$\det(\tilde\gamma^0_Q\setminus t)=\det[2^{[d_R-2]},3,2,2,2]=5d_R-1$, the same chain without its first vertex has determinant
$5d_R-6$, and \cref{lem:det}\ref{lem:det:a} at $\tL_1$ gives
$d^{\,0\prime}_T=(7d_R-1)(5d_R-1)-7(5d_R-1)-(5d_R-6)(7d_R-1)=2$. The branches of $\partial \tX_0$ at $\tL_2$ have the
determinants $1$, $3$ and $-1$. Without their vertices meeting $\tL_2$, they have the determinants
$d^{\,0\prime}_T=2$, $\tilde d^{\,0\prime}_2=2$ and $\det(\tD\cup H^0)=\det[1,2,2]=1$. \Cref{lem:det}\ref{lem:det:a} at $\tL_2$
gives
\[
  -1=\det\partial \tX_0=-3\,b_2+2\cdot3+2\cdot1-1\cdot3 ,
\]
so $b_2=2$. The numbers of components are $2$, $d_R+3$, $2$, $1$, $2$ for the chains and $3$ for
the named curves.

\ref{prop:a3:G} By \cref{thm:pencil-one}\ref{thm:pencil-one:b}, $G$ is supported on
$\mathsf S=\tL_1\cup\tilde\gamma^0_Q\cup\tL_2\cup\tilde\gamma^0_2\cup\Lambda^0$, its multiplicity at $\tL_1$ is $1$,
$G\cdot C=0$ for every component $C$ of $\mathsf S$, $G\cdot w_1=1$ and $G\cdot\tD=\tilde d_2=3$. Starting
from the multiplicity $1$ at $\tL_1$, the conditions $G\cdot C=0$ at $\tL_1$ and along $\tilde\gamma^0_Q$ give
the multiplicities along $\tilde\gamma^0_Q$ and at $\tL_2$. The condition $G\cdot\tD=3$ gives the
multiplicity at the curve of $\Lambda^0$, the only component of $\mathsf S$ that meets $\tD$. Finally,
$G\cdot\tL_2=0$ and $G\cdot C=0$ along $\tilde\gamma^0_2$ give the rest.
When a $(-1)$-curve $J$ with $G\cdot J=0$ is
contracted, the image of $G$ has the same multiplicities at the remaining components.
Contracting $\tL_1$ and then the $(-2)$-curves of $\tilde\gamma^0_Q$ next to it turns the curve $(-3)$ of
$\tilde\gamma^0_Q$ into a $(-2)$-curve. The other components of $G$ are $(-2)$-curves by
\ref{prop:a3:tree}. The result is the tree described in the statement.

\ref{prop:a3:PQ} By \cref{thm:pencil-one}\ref{thm:pencil-one:c}, $(Q)_\infty=n_1d_RG+\mathcal T_Q=d_RG+\mathcal T_Q$ with
$\mathcal T_Q$ supported on $\tilde\gamma^0_D=\{w_1,w_2\}$, and $\mult_{w_1}(Q)_\infty=k_D=1$. As $G$ vanishes
on $\tilde\gamma^0_D$, the coefficient of $\mathcal T_Q$ at $w_1$ is $1$. By \cref{lem:places}\ref{lem:places:a}, $Z_Q$
meets the end $w_2$ of $\tilde\gamma^0_D$ in one point, with $Z_Q\cdot w_2=1$. Since $(Q)_\infty\sim Z_Q$ and
$G\cdot w_2=0$, $1=(Q)_\infty\cdot w_2=\mult_{w_1}(Q)_\infty-7\,\mult_{w_2}(Q)_\infty=1-7\,\mult_{w_2}(Q)_\infty$, so $\mult_{w_2}(Q)_\infty=0$ and $\mathcal T_Q=w_1$.
\end{proof}

The uniqueness of the tree of \cref{prop:a3}\ref{prop:a3:tree} rests on the values $d_\infty=-7$, $d_\Lambda=2$ and $\tilde d_Q=6d_R-1$, which come
from \eqref{eq:O10}, \eqref{eq:O11}, \eqref{eq:O14} and \eqref{eq:O15}. By
\cref{lem:places}\ref{lem:places:a}, the closure $Z_Q$ of a general fiber of $Q$ meets
$\partial \tX_0$ transversally in one point of the end $w_2$ of $\tilde\gamma^0_D$, in $k_D=1$ point of $\tL_1$
and in $md_Rd_2=3d_R$ points of $\tD$, and nowhere else.

\emph{The pencil.} If such a map existed, \cref{thm:pencil-one} would give the pencil
$\rho\colon \tX_0\to\PP^1$ with $\rho^*(\infty)=G$, of degree $\tilde d_2(2d_H+n)=30$ in polynomial
coordinates in which $P$ has two points at infinity, independently of $d_R$. Since $G\cdot K=(\tilde d_2-1)(d_\Lambda-1)-2=0$
(\cref{thm:pencil-one}\ref{thm:pencil-one:d}), its general fiber $\Phi$ would have genus
$g=1=\frac12(\tilde d_2-1)(d_\Lambda-1)$. The curve $\Phi$ would meet $\partial \tX_0$ in the point $\infty_\Phi$ of
$w_1$ and in three points of $\tD$, and $P|_\Phi$ and $Q|_\Phi$ would have their only poles at $\infty_\Phi$,
of orders $7$ and $1$. With $d_\Lambda=2$ and $\tilde d_2=3$, \cref{thm:limit-family}
identifies the limit of the curves $\Phi$ at $\rho=\infty$, after base change, as the
smooth projective model of
\[
  y_\Gamma^3=x_\Gamma^2+1 ,
\]
a curve of genus $1$. On this curve, $x_\Gamma$ and $y_\Gamma$ have their only poles at the point at
infinity, of orders $3$ and $2$. By \cref{thm:limit-family}\ref{thm:limit-family:b},
$h^0\bigl(\Phi,\cO(\infty_\Phi)\bigr)\le\#\bigl(\sg{2,3}\cap[0,1]\bigr)=1$ for all but finitely many $\Phi$,
whereas $1$ and $Q|_\Phi$ would be linearly independent sections of $\cO(\infty_\Phi)$.

\subsection{Orevkov's example}\label{subsec:orevkov}

In this subsection, we prove \cref{cor:orevkov}. Its main step is the following statement on
rational functions on a surface, which uses neither the Jacobian condition nor coordinates.

\begin{proposition}\label{prop:no-function}
Let $W$ be a smooth connected projective surface over $\C$ such that $H^1(W,\cO_W)=0$
\textup{(}for instance a smooth projective rational surface\textup{)}. Let $G$ be an effective divisor on $W$,
$U\subset W$ an irreducible curve and $\lambda\ge1$ an integer such that:
\begin{enumerate}[label=\textup{(\roman*)}, ref=\textup{(\roman*)}]
\item\label{prop:no-function:tree} the support of $G$ is connected and is a tree of smooth rational
curves \textup{(}any two components meet in at most one point, transversally, no three pass
through one point, and the dual graph is a tree\textup{)}, and $G\cdot C'=0$ for every component
$C'$ of $G$;
\item\label{prop:no-function:canonical} $G\cdot K_W\ge0$;
\item\label{prop:no-function:meet} $U$ is not a component of $G$, and $G\cdot U=1$;
\item\label{prop:no-function:minus-one} the component $C$ of $G$ that meets $U$ is a $(-1)$-curve.
\end{enumerate}
Then there is no rational function on $W$ whose polar divisor is $\lambda G+U$.
\end{proposition}

By \ref{prop:no-function:tree}, $G$ is a divisor of fiber type (\cref{def:fiber-type}). By
\ref{prop:no-function:meet}, $1=G\cdot U=\sum_{C'}\mu_{C'}\,(C'\cdot U)$, where $\mu_{C'}\ge1$ is the
multiplicity of the component $C'$ in $G$ and $C'\cdot U\ge0$. So exactly one component $C$ of $G$
meets $U$, $\mu_C=1$ and $C\cdot U=1$. This gives a meaning to \ref{prop:no-function:minus-one}.

\begin{proof}
Let $\varphi$ be a rational function whose polar divisor is $\lambda G+U$, and let $Z$ be its divisor of
zeros. Then $Z$ is effective, has no component in common with $G$ or $U$, and
$Z\sim \lambda G+U$.

\emph{Step 1 (where $Z$ and $U$ meet $G$).} For a component $C'$ of $G$,
$Z\cdot C'=(\lambda G+U)\cdot C'=U\cdot C'$, which is $1$ for $C'=C$ and $0$ otherwise. Hence $Z$ meets the
support of $G$ in a single point $z\in C$, transversally, and $z$ lies on no other component of
$G$. In the same way, $U$ meets the support of $G$ in a single point $z'\in C$, transversally, and
$z'$ lies on no other component of $G$.

\emph{Step 2 (the $\lambda$-th power of the normal bundle).} Since $\cO_W(Z-\lambda G-U)\cong\cO_W$, we have
$\cO_G(\lambda G)\cong\cO_W(Z-U)|_G$. The hypotheses of \cref{lem:restrict-one} hold for $J=C$,
$\mathcal D_1=Z$, $\mathcal D_2=U$. Indeed, the divisor $G$ is of fiber type, and $C$ is a $(-1)$-curve of
multiplicity $1$ in $G$. The divisors $Z$ and $U$ have no component in common with $G$, and they
meet its support only in the points $z$, $z'$ of $C$, which do not lie on the other component $J'$
of $G$ meeting $C$. Finally, $Z\cdot C=U\cdot C=1$. Hence $\cO_G(\lambda G)\cong\cO_G$.

\emph{Step 3 (the normal bundle).} The line bundle $\cO_G(G)$ has degree $G\cdot C'=0$ on every
component $C'$ of $G$, and its $\lambda$-th power is trivial by step~2. By \cref{lem:normal-trivial},
$\cO_G(G)\cong\cO_G$.

\emph{Steps 4 and 5 (the pencil).} Since $H^1(\cO_W)=0$ and $\cO_G(G)\cong\cO_G$, the first
paragraph of the proof of \cref{lem:pencil-construction}, which does not involve $U$, gives a
morphism $\rho\colon W\to\PP^1$ with $\rho^*(\infty)=G$. Its restriction to $U$ has degree
$G\cdot U=1$. A finite morphism of degree $1$ from an irreducible curve onto the smooth curve
$\PP^1$ is an isomorphism, so $U$ is a smooth rational curve. Hence \cref{lem:pencil-construction}
applies. By this lemma, the fibers of $\rho$ are connected, $U$ is a section, and the general
fiber $\Phi$ is a
smooth connected curve of genus $g$ with $2g-2=G\cdot K_W$. By \ref{prop:no-function:canonical},
$g\ge1$.

\emph{Step 6 (the contradiction).} A general fiber $\Phi$ is disjoint from $G$, is not a component
of $Z$, and meets the section $U$ transversally in one point $\infty_\Phi$. As $Z$ and $U$ have no common
component, $Z\cap U$ is finite, and for general $\Phi$ the point $\infty_\Phi$ is not on $Z$. Near $\infty_\Phi$, the
divisor of $\varphi$ is $-U$, so $\varphi|_\Phi$ has a simple pole at $\infty_\Phi$. The curve $\Phi$ meets
the support $G\cup U$ of the polar divisor only at $\infty_\Phi$, so $\varphi|_\Phi$ has no other pole.
Thus $\varphi|_\Phi$ is a rational function of degree $1$ on $\Phi$, and $\Phi\cong\PP^1$,
contradicting $g\ge1$.
\end{proof}

\begin{remark}\label{rem:no-function}
\Cref{prop:no-function} assumes neither the existence of the pencil $|G|$ nor the Jacobian
condition. Its proof constructs the pencil from $\varphi$ in steps 2--5. The hypothesis
\ref{prop:no-function:minus-one} is used in step~2. The hypothesis \ref{prop:no-function:canonical} cannot be
omitted, as the following example shows. On $\PP^1\times\PP^1$ with affine coordinates $(x_1,x_2)$, let $\varphi=x_2+x_1^\lambda$, and blow up a point of the fiber
$\{x_1=\infty\}$ at which $x_2$ is finite. With $G$ the sum of the proper transform $C$ of this
fiber and the exceptional curve, and $U=\{x_2=\infty\}$, the polar divisor of $\varphi$ is
$\lambda G+U$, and \ref{prop:no-function:tree}, \ref{prop:no-function:meet}, \ref{prop:no-function:minus-one} and
$H^1(\cO_W)=0$ hold, while $G\cdot K_W=-2$.
\end{remark}

The numbers of Orevkov's immersion are those of \cref{rem:family} for
$d_R=3$. Orevkov states the two inputs below in \cite[\S4.1]{Orevkov2001} with a short
justification (the restrictions to the preimages of two curves are one-to-one). We do not prove
them, and \cref{cor:orevkov} assumes them.

\emph{The inputs of \cref{cor:orevkov}.} Suppose that $P,Q\in\C[x_1,x_2]$ have Jacobian
determinant $1$ and that the map $(P,Q)$ is at infinity as described in \cite[\S3]{Orevkov2001}.
\begin{enumerate}[label=\textup{(In\arabic*)}, ref=\textup{(In\arabic*)}]
\item\label{inp:orevkov-tree} \emph{The boundary} \cite[\S4.1, Fig.~17]{Orevkov2001}. Blowing down
the superfluous $(-1)$-curves in \cite[Fig.~7]{Orevkov2001} yields a common resolution at infinity
of the curves $P=\mathrm{const}$ and $Q=\mathrm{const}$, depicted in \cite[Fig.~17]{Orevkov2001}.
It is a smooth projective surface $X_{19}\supset\Cd$, obtained from $\PPd$ by $19$ blow-ups.
Its boundary consists of the proper transform $C_0=\tl$ of the line at infinity and the
exceptional curves $C_1,\dots,C_{19}$, and it is the weighted tree described below.
\item\label{inp:orevkov-fiber} \emph{The closure of a general fiber}
\cite[\S4.1, Figs.~17 and~19]{Orevkov2001}. For general $c$, the closure $Z_Q$ of the fiber
$\{Q=c\}$ in $X_{19}$ satisfies $Z_Q\cdot C_{11}=Z_Q\cdot C_{19}=1$, $Z_Q\cdot C_6=9$, and
$Z_Q\cdot C_j=0$ for the other boundary components $C_j$.
\end{enumerate}
With the indices of \cite[Fig.~20]{Orevkov2001} and
with the self-intersection numbers of \cite[Fig.~17]{Orevkov2001}, the boundary in
\ref{inp:orevkov-tree} is the chain $C_{11}-C_{17}-\dots-C_5-C_4$ of the curves
\[
  \begin{array}{c|ccccccccc}
  C & C_{11} & C_{17} & C_{19} & C_{18} & C_{16} & C_{15} & C_{14} & C_{13} & C_{12}\\
  C^2 & -7 & -3 & -1 & -2 & -3 & -2 & -2 & -2 & -2\\
  \hline
  C & C_{10} & C_7 & C_0 & C_1 & C_2 & C_3 & C_6 & C_5 & C_4\\
  C^2 & -3 & -4 & -1 & -2 & -2 & -4 & -1 & -2 & -2
  \end{array}
\]
in this order, together with the chain $C_{10}-C_9-C_8$, where $C_9^2=C_8^2=-2$. Orevkov
writes $E_j$ for $C_j$. In \cite[Fig.~17]{Orevkov2001} he also labels $C_{19}$, $C_{10}$ and $C_6$
as $\tilde v_1$, $\tilde v_2$ and $\tD$, and in \cite[Fig.~20]{Orevkov2001} he labels $C_{10}$ as
$\tilde v_1$. This tree is that of \cref{prop:a3}\ref{prop:a3:tree} for $d_R=3$ with the line at infinity inserted, with $\tL_1=C_{19}$, $\tilde\gamma^0_D=(C_{17},C_{11})$,
$\tilde\gamma^0_Q=(C_{18},C_{16},C_{15},C_{14},C_{13},C_{12})$, $\tL_2=C_{10}$, $\tilde\gamma^0_2=(C_9,C_8)$, $\Lambda^l_{\tL_2}=C_7$,
$\tl=C_0$, $\Lambda^l_{\tD}=(C_1,C_2,C_3)$ and $H^0=(C_5,C_4)$. Contracting $C_0$, $C_1$, $C_2$ and $C_7$,
in this order, removes the line at infinity and leaves $\Lambda^0=(C_3)$. According
to the arrows of \cite[Fig.~17]{Orevkov2001} and the splice diagram \cite[Fig.~19]{Orevkov2001},
the closure $Z_Q$ of a general fiber $\{Q=c\}$ meets the boundary transversally in one point of
$C_{11}$, one point of $C_{19}$ and nine points of $C_6$. It does not meet the other boundary
components, and these points lie on no other boundary component. This gives
\ref{inp:orevkov-fiber}. (In the text of \cite[\S4.1]{Orevkov2001}, the roles of $P$ and $Q$ are
interchanged with respect to Figs.~17--19 and to \cite[(24)]{Orevkov2001}. For instance, the text
says that the curves $P=\mathrm{const}$ and $Q=\mathrm{const}$ meet $\tD$ in $9$ and $60$ points. We
use the figures and \cite[(24)]{Orevkov2001}.)

\begin{proof}[Proof of \cref{cor:orevkov}]
Suppose that a polynomial map $(P,Q)$ realizes the meromorphic immersion of
\cite[\S3]{Orevkov2001}, and let $X_{19}$ and $C_0,\dots,C_{19}$ be as in \ref{inp:orevkov-tree}.

As on $\tX_0$ \textup{(}\cref{subsec:reduced}, Notation on $\tX_0$\textup{)}, for all but finitely many
$c$ the divisor of $Q-c$ on $X_{19}$ is $Z_Q-(Q)_\infty$, where the polar divisor $(Q)_\infty$ is
supported on the boundary and does not depend on $c$. Intersecting with $C_i$ gives
$(Q)_\infty\cdot C_i=Z_Q\cdot C_i$ for every $i$. The intersection matrix of the
boundary has determinant $\pm1$ (\cref{prop:O-proclaim}\ref{prop:O-proclaim:a}), so $(Q)_\infty$ is
determined by the numbers $Z_Q\cdot C_i$, which are $1$ for $C_{11}$ and $C_{19}$, $9$ for $C_6$ and
$0$ otherwise by \ref{inp:orevkov-fiber}. Let
\begin{multline*}
  G_3=C_{19}+C_{18}+C_{16}+2C_{15}+3C_{14}+4C_{13}+5C_{12}+6C_{10}\\
  +4C_9+2C_8+9C_7+30C_0+21C_1+12C_2+3C_3 .
\end{multline*}
A direct check with the
self-intersection numbers above shows that $G_3\cdot C=0$ for every component $C$ of $G_3$,
$G_3\cdot C_{17}=1$, $G_3\cdot C_6=3$, $G_3\cdot C_{11}=G_3\cdot C_5=G_3\cdot C_4=0$, and, by the
adjunction formula $K\cdot C=-2-C^2$,
\[
  G_3\cdot K=1\cdot(-1)+1\cdot1+6\cdot1+9\cdot2+30\cdot(-1)+3\cdot2=0 ,
\]
the other components of $G_3$ being $(-2)$-curves. Hence $3G_3+C_{17}$ has intersection number $1$
with $C_{11}$ and $C_{19}$, $9$ with $C_6$, $3-3=0$ with $C_{17}$ and $0$ with the other boundary
components. Therefore $(Q)_\infty=3G_3+C_{17}$.
(Its coefficient $90$ at $C_0=\tl$ is $\deg Q$, in agreement with
\cite[(24)]{Orevkov2001}.)

The surface $X_{19}$ is rational, so $H^1(\cO_{X_{19}})=0$. The divisor $G=G_3$, the curve
$U=C_{17}$ and $\lambda=3$ satisfy the hypotheses
\ref{prop:no-function:tree}--\ref{prop:no-function:minus-one} of \cref{prop:no-function}. Indeed, the
support of $G_3$ is a connected subtree of the boundary, and $G_3\cdot C=0$ for its components.
Moreover, $G_3\cdot K=0$, $C_{17}$ is not a component of $G_3$, and $G_3\cdot C_{17}=1$. Finally,
the component of $G_3$ meeting $C_{17}$ is $C_{19}$, a $(-1)$-curve. This proposition applied to
$Q-c$ gives a contradiction.
\end{proof}

\begin{remark}\label{rem:orevkov}
We compare the proof of \cref{cor:orevkov} with Orevkov's argument in \cite[\S4]{Orevkov2001}.
\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item The coefficients of $3G_3+C_{17}$ agree with the numbers printed in
\cite[Fig.~20]{Orevkov2001} at all components except $C_5$ and $C_4$, where
\cite[Fig.~20]{Orevkov2001} prints $-3$ and $-6$. The numbers of that figure are defined in
\cite[\S4.1]{Orevkov2001} by the divisor of the function $Q$ itself. This divisor is the closure of
the affine curve $\{Q=0\}$ plus a combination of boundary components, and the number at $C_j$ is
minus its coefficient at $C_j$. By contrast,
$3G_3+C_{17}$ is the polar divisor of $Q-c$ for general $c$. So the two entries say that $Q$
vanishes to the orders $3$ and $6$ along $C_5$ and $C_4$. They are not coefficients of the polar
divisor of $Q-c$ for general $c$, whose coefficients at $C_5$ and $C_4$ are $0$. The proof of
\cref{cor:orevkov} does not use the numbers of that figure.
\item We write $\rho_{\mathrm O}=\sigma^2\tau^3$ for the auxiliary polynomial of
\cite[\S4.2]{Orevkov2001}, where $\sigma$ and $\tau$ are the polynomials there. They depend on two constants $\alpha_2$, $\alpha_3$, which
fix the centers of the third and fourth blow-ups \cite[\S4.1]{Orevkov2001}. We use Orevkov's three
charts on $X_{19}$, namely the coordinates $(x,y)$ of $\Cd$ and his coordinates $(t,u)$ and
$(x,z)$ \cite[\S4.2]{Orevkov2001}.

For all values of $\alpha_2$ and $\alpha_3$, the polar divisor of $\rho_{\mathrm O}$ on $X_{19}$ is
$G_3$. The proof is a computation in charts. Every boundary component $C_j$, $0\le j\le19$, is the divisor of a monomial valuation
in one of the three charts. Its weights follow from the order of the blow-ups and the chains of
\cite[Fig.~20]{Orevkov2001}. For instance, $C_{17}$ has the weights $(7,6)$ in the chart $(x,z)$. A
finite computation shows the following. For each of the fifteen components $C_j$ of $G_3$, the
minimum of the weights of $C_j$ over the Newton polygon of $\rho_{\mathrm O}$ in its chart is minus
the coefficient of $G_3$ at $C_j$. For the other five components, this minimum is non-negative. In the chart $(x,z)$, the Newton polygon of $(1+z)^9\rho_{\mathrm O}$
has the vertex $(-6,7)$. It is the sum of the vertices $(-6,4)$ of $(1+z)^6\sigma^2$ and $(0,3)$ of
$(1+z)^3\tau^3$, whereas \cite[Fig.~23]{Orevkov2001} gives $(-6,4)$ as the vertex of
$(1+z)^9\rho_{\mathrm O}$.

For general $c$, the divisor of $\rho_{\mathrm O}-c$ is the closure of the fiber
$\{\rho_{\mathrm O}=c\}$ minus $G_3$, so this closure is linearly equivalent to $G_3$. As $G_3$ is of
fiber type \textup{(}\cref{def:fiber-type}\textup{)}, the closure has intersection number
$G_3\cdot C=0$ with each component $C$ of $G_3$, so it does not meet the support of $G_3$.
Hence $\rho_{\mathrm O}$ is a morphism $X_{19}\to\PP^1$ with $\rho_{\mathrm O}^*(\infty)=G_3$. As
$G_3\cdot C_{17}=1$, the second paragraph of the proof of \cref{lem:pencil-construction} applies
with $U=C_{17}$, so the fibers of $\rho_{\mathrm O}$ are connected and $h^0(\cO_{X_{19}}(G_3))=2$. So
the fibers of $\rho_{\mathrm O}$ are the members of the pencil $|G_3|$. This pencil exists on
the surface obtained by the blow-ups of \cite[\S4.1]{Orevkov2001} for all values of $\alpha_2$ and
$\alpha_3$, whether or not a map $(P,Q)$ exists. Since $G_3\cdot K_{X_{19}}=0$, its general member
has genus $1$, as in Steps~4 and~5 of the proof of \cref{prop:no-function}. Steps~2--5 of that proof construct this pencil from $Q-c$, whereas Orevkov
writes it down. The two contradictions also come from the same place. Orevkov shows that $Q$ would
be a polynomial in $\rho_{\mathrm O}$. He then reaches a contradiction with the monomial $x^{-1}z$
of $Q$ in the chart $(x,z)$ \cite[Lemma~4.1, Fig.~22]{Orevkov2001}. Its weight for $C_{17}$ is
$-1$, so this monomial gives the pole of $Q$ along $U=C_{17}$, which no polynomial in
$\rho_{\mathrm O}$ has. Step~6 of the proof of \cref{prop:no-function} uses the same pole, on the
fibers of the pencil.
\end{enumerate}
\end{remark}

\subsection{Genus zero}\label{subsec:genus-zero}

In this subsection, we compare the numbers that \cref{thm:pencil} gives for a pencil of genus zero
with a known case. In the situation of \cref{thm:pencil}, $\tilde d_2\ge2$, so the pencil has genus
$0$ if and only if $d_\Lambda=1$. Since $d_\Lambda=n_2/m$ by \eqref{eq:O11}, this happens exactly when
$n_2=m$. Then $\rho$ is a pencil of rational curves, and \cref{thm:limit} gives no condition.

The known case is the \emph{family of $\gcd 16$}. It consists of the solutions of the relations
with
\begin{gather*}
  N=6j+3,\quad n=2,\quad d_H=1,\quad n_1=n_2=1,\quad m=1,\\
  (d_R,d_D)=(2j+1,3j+1),\quad d_2=4\qquad(j\ge1),
\end{gather*}
for which $\iota_D=\iota_2=1$, $\tilde d_D=3j+1$, $\tilde d_2=4$, $k_R=3$ and $k_D=2$. By \cref{rem:degrees}, the
degrees in polynomial coordinates in which $P$ has two points at infinity are
$\bigl(16(3j+1),16(2j+1)\bigr)$. For $j=1$, this is $N=9$ with the degrees $(64,48)$. Here,
$\tilde d_1'=n_1/(m\iota_2)=1$ \eqref{eq:S1-n1} and $d_H+n=3<3j+1=\tilde d_D$, so
\eqref{eq:hyp} holds. By \cref{thm:pencil,thm:pencil-one}, the genus is $0$, and $\Phi$ meets
$\tD$ in $\tilde d_2=4$ points. For the degrees,
\cite[Theorem~8.12]{GGV} assumes that the smallest value of $\gcd(\deg P,\deg Q)$ over all
counterexamples $(P,Q)$ is $16$. It shows that a counterexample with this $\gcd$ can be brought, in
the normal form used there, by operations in a ring
of Laurent polynomials, to a pair $(P_6,Q_6)$ with the degrees
listed in \cref{tab:gcd16}. These entries follow from \cite[\S8]{GGV}, in the notation there, as
follows. The polynomials $P_6,Q_6$ lie in the polynomial ring $L=K[x,y]$. The leading forms
$\ell_{1,0}(P_6)=x^3y$ and $\ell_{1,0}(Q_6)=x^2y$ at the beginning of \cite[\S8]{GGV} give the
degrees in $x$. \cite[Theorem~8.12]{GGV} gives $\mathrm{en}_{j,1}(P_6)=(0,3j+1)$,
$\mathrm{en}_{j,1}(Q_6)=(0,2j+1)$ and
$\mathrm{Dir}(P_6)\cap\mathfrak V_{>0}=\mathrm{Dir}(Q_6)\cap\mathfrak V_{>0}=\{(j,1)\}$, which give
the degrees in $y$. It also gives that $[P_6,Q_6]$ is $x^4y$ plus a polynomial in $x$ of degree at most
$3$ with non-zero constant term, so it is not a constant and has degree $4$ in $x$.

\begin{table}[ht]
\centering
\begin{tabular}{lcl}
\toprule
\cref{thm:pencil,thm:pencil-one} & value & \cite[Theorem~8.12]{GGV} \\
\midrule
$(k_R,k_D)$ & $(3,2)$ & $(\deg_xP_6,\deg_xQ_6)$ \\
$(n_1d_D,n_1d_R)$ & $(3j+1,2j+1)$ & $(\deg_yP_6,\deg_yQ_6)$ \\
$G\cdot\tD=\tilde d_2$ & $4$ & $\deg_x[P_6,Q_6]$ \\
\bottomrule
\end{tabular}
\medskip
\caption{Numbers given by \cref{thm:pencil} and by \cite{GGV} for the family of $\gcd 16$. Here,
$k_R$, $k_D$ are the orders of the poles of $P|_\Phi$, $Q|_\Phi$ at $\infty_\Phi$. The numbers $n_1d_D$,
$n_1d_R$ are the multiples of $G$ in $(P)_\infty$, $(Q)_\infty$, and $G\cdot\tD$ is the number of points of
$\Phi$ on $\tD$.}
\label{tab:gcd16}
\end{table}

The table compares numbers only. The operations of \cite{GGV} are algebraic changes of variables,
and no fibration or genus appears there. For $j=1$, the proposition below identifies the
pencil with a coordinate of a plane model. Whether it is the variable $y$ of
\cite[Theorem~8.12]{GGV} is an open question (\cref{sec:open}).

The paper \cite{PaperII} treats the numerical data $\mathfrak S(e)$, $e\ge1$ prime to $3$
\cite[Definition~\PEseries]{PaperII}. They have $N=9e$, $n=2$, $d_H=1$, $m=1$, $\tilde d_D=4$,
$\tilde d_2=3e+1$ and $\tilde d_1'=d_\Lambda=1$, and $\mathfrak S(1)$ is the member of the family of $\gcd 16$ with $j=1$. For an Orevkov
map with the data $\mathfrak S(e)$, the pencil $|G|$ of \cref{thm:pencil} is the pencil of the lines
through a point of a plane model. By \cite[Theorem~\PEmain]{PaperII}, no Orevkov map has these data
if $e\equiv1\pmod3$, in particular if $N=9$. For these $e$, the proposition below describes the
pencil that such a map would have. By \cite[Proposition~\PEcollapse, Theorem~\PEelliptic, Proposition~\PEplane]{PaperII}, the boundary of $\hX$ can be
contracted to curves $\check\Theta_0$, $\check\Theta_i''$, $\check\Theta_i'$, $\check\Sigma_i$ \textup{(}$i=1,2,3$\textup{)}
and $\check R_0$, the image of $\tD$. The resulting surface is the blow-up of a rational elliptic surface
$S_0$ at a point $s_0$ of the image $O$ of $\check\Sigma_3$. In turn, $S_0$ is a blow-up of $\PP^2$
at three points $r_1,r_2,r_3$ of a line and at infinitely near points.
The curve $\Theta_0$ maps onto this line, and the curves $\Theta_3''$, $\Theta_3'$ and $O$ are the curves
of the three blow-ups over $r_3$, in this order.
Let $s_2$ be an affine coordinate on the
complement of this line in $\PP^2$ whose level lines pass through $r_3$. For instance, \S\PEcoords{} there gives
affine coordinates whose second coordinate has this property, and we write them $(s_1,s_2)$.

\begin{proposition}[The plane model]\label{prop:plane-model}
Let $F$ be an Orevkov map with the data $\mathfrak S(e)$, and let $s_2$ be as above. Then $s_2$ is a
polynomial on the domain, and its polar divisor on $\tX_0$ is $G$. Hence the pencil $\rho$ of
\cref{thm:pencil} is $cs_2+c'$ with constants $c\ne0$ and $c'$, and the general member of $|G|$ is
the closure of a line $s_2=\mathrm{const}$ of the plane model.
\end{proposition}

\begin{proof}
The level lines of $s_2$ are the lines through $r_3$ other than the image of $\Theta_0$. After the first
blow-up over $r_3$, they meet $\Theta_3''$ in distinct points. Only one of them passes through the
center of the second blow-up, which lies off $\Theta_0$.
On $S_0$, the images of $\check\Sigma_1$, $\check\Sigma_2$ and $\check R_0$ are the sections
$\Sigma_1$, $\Sigma_2$ and the curve $R_0$ of \cite[Definition~\PEconditions]{PaperII}. The curves over $r_i$ are $\Theta_i''$, $\Theta_i'$ and $\Sigma_i$ for $i=1,2$, so the
polar divisor of $s_2$ on $S_0$ is $\Theta_0+\sum_{i=1,2}(\Theta_i''+\Theta_i'+\Sigma_i)$, and $s_2$ is
regular on the domain, which meets none of these curves.
Let $\Omega$ be the closure in $S_0$ of a general level line. It meets the curves $\Theta_0$, $\Theta_i''$, $\Theta_i'$ \textup{(}$i=1,2,3$\textup{)},
$\Sigma_1$, $\Sigma_2$ and $O$ only in one point. This point lies on $\Theta_3''$, and $\Omega$ is
transversal to $\Theta_3''$ there. The curve $\Omega$ is linearly equivalent to the polar divisor
of $s_2$. The curve $R_0$ meets $\Theta_0$, $\Theta_i''$ and $\Theta_i'$ only in one point $r_0$
of $\Theta_0$ \cite[Definition~\PEconditions, (Cf5)]{PaperII}, and it does not meet $\Sigma_1$,
$\Sigma_2$ \cite[Lemma~\PEordersplane]{PaperII}. So $\Omega$ meets $R_0$ in
$R_0\cdot\Theta_0=3e+1=\tilde d_2$ points, counted with multiplicity.
These points lie on none of the other curves named above, because the only point of $\Omega$ on
those curves lies on $\Theta_3''$, which $R_0$ does not meet. The function $s_2$ is not constant on
the irreducible curve $R_0$. Otherwise, $R_0$ would be the closure of a level line, which does not
meet $\Theta_0$, because two distinct lines through $r_3$ meet only at $r_3$ and the first blow-up
over $r_3$ separates them. But $R_0$ meets $\Theta_0$ at $r_0$. So a general level line avoids the
finitely many singular points of $R_0$ and the images of the finitely many critical points of $s_2$
on the normalization of $R_0$. At each remaining point of $R_0\cap\Omega$, the function
$s_2-\mathrm{const}$ vanishes to order $1$ on $R_0$, so these intersections are transversal. Moreover, $\Omega$
passes neither through $r_0$ nor through $s_0$. The surface $\tX_0$ is obtained from $S_0$ by the
blow-up of $s_0$, by blow-ups over $r_0$ that undo Step~2 of the proof of
\cite[Proposition~\PEcollapse]{PaperII}, and by the contraction of the curves over $r_1$ and $r_2$
\textup{(}\cref{lem:reduced}\ref{lem:reduced:c}\textup{)}. So the proper transform of $\Omega$ in
$\tX_0$ is isomorphic to $\Omega$ near its points on the boundary.

Step~1 of the proof of \cite[Proposition~\PEcollapse]{PaperII} contracts unnamed $(-1)$-curves only.
It turns the branch of $\hL$ at $\tL_1$ of determinant $\tilde d_D=4$ into the chain
$\check\Theta_3''-\check\Theta_3'-\check\Sigma_3$ of $(-2)$-curves, which meets no boundary curve other than
$\tL_1$ \cite[Table~\PEcontraction{} and Figure~\PExprime]{PaperII}. By \cref{lem:reduced}\ref{lem:reduced:d}, $\tX_0$ is
obtained from the surface of Step~1 by further contractions of unnamed $(-1)$-curves, and none of
them meets this chain. So the chain is $\tilde\gamma^0_D$, with $w_1=\check\Theta_3''$. Since $\tilde d_1'=1$, this is the curve $U$ of
\cref{thm:pencil} \textup{(}\cref{thm:pencil-one}\textup{)}. Hence the closure in $\tX_0$ of a general level line meets $\partial \tX_0$ only in one
point of $U$ and in $\tilde d_2$ points of $\tD$, transversally. As in the proof of \cref{cor:orevkov},
$\det\partial \tX_0=-1$ shows that the polar divisor of $s_2$ is $U^*+\tilde d_2\tD^*=G$.
The hypotheses of \cref{thm:pencil-one} hold, as $\tilde d_1'=1$ and $d_H+n=3<4=\tilde d_D$. By
\cref{thm:pencil-one}\ref{thm:pencil-one:e}, $|G|$ is the pencil of the fibers of $\rho$, so the
rational functions with polar divisor at most $G$ are the functions $c\rho+c'$ with constants $c$,
$c'$. The function $s_2$ is one of them, with $c\ne0$ because $s_2$ is not constant.
\end{proof}

This agrees with the genus $0$ in \cref{thm:pencil}.
For $e=1$, in the coordinates $(s_1,s_2)$, the Jacobian determinant of the plane model has the
leading form $s_1^4s_2$ up to a constant factor \cite[(\PEJ) and Remark~\PEggv]{PaperII}, where
$s_1$ and $s_2$ are written $\alpha$ and $\rho$. In the same way, $[P_6,Q_6]$ has the leading form
$x^4y$ in \cite[Theorem~8.12]{GGV}.

\subsection{The solutions with \texorpdfstring{$N\le120$}{N <= 120}}\label{subsec:table}

In this subsection, we show how the results of this paper apply to the small solutions of the
relations. The relations \eqref{eq:O8}--\eqref{eq:O15} have $857$ solutions in positive integers
with $N\le120$ (\cref{tab:solutions}). For all of them, the
numbers $d^{\,0}_A$ and $\tilde d^{\,0}_1$ of \cref{thm:coprime} are integers, so the violations of
\cref{thm:coprime} in the table come from the three conditions on greatest common divisors. The
scripts of the repository \cite{LeanRepo} compute these numbers.

\begin{table}[ht]
\centering
\begin{tabular}{lrr}
\toprule
solutions of \eqref{eq:O8}--\eqref{eq:O15} with $N\le120$ & \multicolumn{2}{r}{$857$} \\
\quad violating the conditions of \cref{thm:coprime} & \multicolumn{2}{r}{$270$} \\
\qquad $\gcd(\tilde d_2,d^{\,0}_A)\ne1$ & \multicolumn{2}{r}{$156$} \\
\qquad $\gcd(\tilde d_D,\tilde d^{\,0}_1)\ne1$ & \multicolumn{2}{r}{$117$} \\
\qquad $\gcd(d_H,n)\ne1$ & \multicolumn{2}{r}{$7$} \\
\quad satisfying them & \multicolumn{2}{r}{$587$} \\
\midrule
 & $\tilde d_1'=1$ & $\tilde d_1'=2$ \\
\midrule
conditions of \cref{thm:coprime} & $445$ & $66$ \\
\quad hypotheses of \cref{thm:pencil} ($d_H+n<\tilde d_D$) & $235$ & $41$ \\
\qquad genus $0$ & $154$ & $32$ \\
\qquad genus $\ge1$ & $81$ & $9$ \\
\qquad\quad excluded by \cref{cor:exclusion} & $78$ & $8$ \\
\qquad\quad satisfying the condition of \cref{thm:limit} & $3$ & $1$ \\
\bottomrule
\end{tabular}
\medskip
\caption{How the results of this paper apply to the solutions with $N\le120$. Ten solutions
violate two of the three conditions of \cref{thm:coprime}. Of the $587$ solutions satisfying them,
$76$ have $\tilde d_1'\ge3$. The list contains $108$ solutions with $\tilde d_D=1$. They form $54$ pairs
under the exchange of the names of the two twigs at $L_1$,
$(d_R,d_D,k_R,k_D)\leftrightarrow(d_D,d_R,k_D+1,k_R-1)$, and the two solutions of a pair are the
data of the same maps \cite[Remark~\OBnaming]{PaperI}. All these solutions satisfy the
conditions of \cref{thm:coprime} \textup{(}$94$ with $\tilde d_1'=1$, $8$ with $\tilde d_1'=2$, $6$ with
$\tilde d_1'\ge3$\textup{)}, and none satisfies the hypothesis $d_H+n<\tilde d_D$ of \cref{thm:pencil}.}
\label{tab:solutions}
\end{table}

Of the $78$ solutions with $\tilde d_1'=1$ excluded by \cref{cor:exclusion}, $74$ have $k_D=1$. The
other four have $(n,n_1,n_2)=(8,1,4)$, $k_D=2$, and $N=66,90,110,114$, with
$(k_R,k_D)=(22,2),(30,2),(22,2),(38,2)$ and $(d_\Lambda,\tilde d_2)=(4,5),(4,7),(4,5),(4,9)$. The $8$
solutions with $\tilde d_1'=2$ excluded by \cref{cor:exclusion} all have $(n,n_1,n_2)=(8,2,4)$ and
$k_D=1$. Among the solutions with $N\le120$ that satisfy the hypotheses of \cref{thm:pencil} and
have genus $\ge1$, those that violate the inequality of \cref{thm:limit}\textup{(c)} are exactly
those excluded by \cref{cor:exclusion}. Four solutions
satisfy the hypotheses of \cref{thm:pencil}, have genus $\ge1$, and satisfy the condition of
\cref{thm:limit}\textup{(c)}:
\begin{center}
\setlength{\tabcolsep}{3pt}\small
\begin{tabular}{rcrccccc}
\toprule
$N$ & $(n,n_1,n_2)$ & $d_H$ & $(d_R,d_D,d_2)$ & $g$ & $(\tilde d_1'k_R,\tilde d_1'k_D)$ &
  $(d_\Lambda,\tilde d_2)$ & $(\deg P,\deg Q)$ \\
\midrule
$99$ & $(6,1,3)$ & $5$ & $(9,14,5)$ & $4$ & $(11,7)$ & $(3,5)$ & $(1120,720)$ \\
$100$ & $(4,1,2)$ & $1$ & $(20,9,7)$ & $3$ & $(5,11)$ & $(2,7)$ & $(378,840)$ \\
$110$ & $(4,1,2)$ & $1$ & $(11,18,7)$ & $3$ & $(10,6)$ & $(2,7)$ & $(756,462)$ \\
$80$ & $(4,2,2)$ & $1$ & $(8,13,7)$ & $3$ & $(10,6)$ & $(2,7)$ & $(546,336)$ \\
\bottomrule
\end{tabular}
\end{center}
The first three have $\tilde d_1'=1$, and the last one has $\tilde d_1'=2$. All four have $m=1$, and their
degrees are those of \cref{rem:degrees}, in polynomial coordinates in which $P$ has two points at
infinity. The solutions not covered by \cref{thm:pencil} are discussed in \cref{sec:open}.

\section{Open questions}\label{sec:open}

We list questions that the results leave open.

\begin{enumerate}[label=\textup{(\alph*)}, ref=\textup{(\alph*)}]
\item\label{open:assumption} \emph{The definition.} Besides the conditions on the branch curve, an Orevkov map is defined by
two conditions that do not involve polynomial coordinates of the domain (\cref{ass:class}), namely that there is
exactly one dicritical component and that $L_1$ is unsplit. Whether the second condition follows
from the first and the conditions on the branch curve, and the other questions on the definition,
are stated in \cite[\S\OBopen]{PaperI}. The results of this paper do not cover maps with several
dicritical components or with more than two characteristic pairs.

\item\label{open:S1} \emph{The case $\tilde d_1'\ge3$.} For some solutions with $\tilde d_1'\ge3$, the
tree $\partial \tX_0$ carries a divisor of the same kind as in \cref{thm:pencil}. Suppose that the
chain $\tilde\gamma^0_D$ has a vertex $w_j$ with $\det[w_1,\dots,w_{j-1}]=\tilde d_1'$ and
$\det[w_{j+1},\dots,w_s]=-d_\infty$. Then
$G=w_j^*+\tilde d_2\,\tD^*$ is supported on $\mathsf S\cup\{w_1,\dots,w_{j-1}\}$, its multiplicity at $\tL_1$
is $\tilde d_1'$, and $G\cdot K=(\tilde d_2-1)(d_\Lambda-1)-2$. Among the solutions with $N\le120$, $29$
with $\tilde d_1'\ge3$ have such a vertex (computed from the enumeration of
\cref{subsec:table}). Is $|G|$ a pencil? The arguments of \cref{sec:pencil} break down here. The
part of $(Q)_\infty$ supported on the support of $G$ is not a multiple of $G$. The curve $Z_Q$ meets the
component $\tL_1$, which has multiplicity $\tilde d_1'$ in $G$. The image of $G$ after contracting
$\tL_1$ is not reduced at the image point. So neither \cref{lem:restrict-one} nor the argument of
\cref{lem:restrict-two} applies. (For $\tilde d_1'=2$, \cref{thm:pencil-two} circumvents this by the
rational function $\theta$.) For the solution with $N=117$, $(n,n_1,n_2)=(10,3,2)$, even if the pencil existed, the
orders of the poles $(39,3)$ and $(d_\Lambda,\tilde d_2)=(2,5)$ would satisfy the condition of
\cref{thm:limit}\textup{(c)}.

\item\label{open:D1} \emph{The case $d_H+n\ge\tilde d_D$.} Among the solutions with $N\le120$, $210$ have
$\tilde d_1'=1$ and $d_H+n\ge\tilde d_D$ (and satisfy the conditions of \cref{thm:coprime}). For them,
$\tilde d^{\,0\prime}_D\equiv-d_\infty\pmod{\tilde d_D}$, as in the proof of \cref{thm:pencil-one}\ref{thm:pencil-one:a}, so
$-d_\infty=\tilde d^{\,0\prime}_D+j\tilde d_D$ with $j\ge1$ (if $\tilde\gamma^0_D$ is empty, $\tilde d_D=1$ and $\tilde d^{\,0\prime}_D=0$). Blow up the point
$\tL_1\cap w_1$ (a general point of $\tL_1$ if $\tilde\gamma^0_D$ is empty), and then $j-1$ times the
intersection point of $\tL_1$ with the last exceptional curve. For the last exceptional curve
$e$, the divisor $G=e^*+\tilde d_2\,\tD^*$ is supported on $\mathsf S$ and has multiplicity $1$ at $\tL_1$. Of the
$210$ solutions, $64$ have $\tilde\gamma^0_D$ non-empty and $j=1$, $52$ have $\tilde\gamma^0_D$ non-empty and $j\ge2$, and
$94$ have $\tilde\gamma^0_D$ empty, with $3\le j\le8$ (computed from the enumeration of \cref{subsec:table}). In
every case, if $\tL_1^2=-b_1$ on $\tX_0$, then $\tL_1$ has self-intersection $-(b_1+j)\le-2$ after
the blow-ups. So it is not a $(-1)$-curve,
\cref{lem:restrict-one} does not apply, and the argument for the existence of the pencil breaks
down. Does $|G|$ move in a pencil in these cases? A further $25$ solutions with $N\le120$ have
$\tilde d_1'=2$ and $d_H+n\ge\tilde d_D$.

\item\label{open:remaining} \emph{The solutions that satisfy the condition of
\cref{thm:limit}.} Four solutions with $N\le120$ satisfy the hypotheses of
\cref{thm:pencil}, have genus $\ge1$ and satisfy the inequality of \cref{thm:limit}\textup{(c)}
(\cref{subsec:table}). No further condition is known for them. \Cref{thm:limit}\textup{(b)}
bounds the non-gaps at $\infty_\Phi$ of any family of functions on $\Phi$ with poles only at $\infty_\Phi$. The
restriction to $\Phi$ of a polynomial without pole along $\tD$ is such a function, but we know no
such polynomials other than the elements of $\C[P,Q,\rho]$. The map $(P,Q)$ sends
$\Phi\setminus\{\infty_\Phi\}$ properly to the plane of the range, onto a curve with one place at infinity.
Does the fact that $F$ is étale give further conditions?

\item\label{open:genus-zero} \emph{Genus zero.} When $d_\Lambda=1$, which means $n_2=m$,
the pencil of \cref{thm:pencil} has genus $0$, and \cref{thm:limit} gives no condition. Among the
solutions with $N\le120$, this is the case for $154$ solutions with $\tilde d_1'=1$ and $32$ with
$\tilde d_1'=2$ (\cref{tab:solutions}).
For the family of $\gcd 16$, the numbers of \cref{thm:pencil}
agree with those of the statement on the degrees in \cite[\S8]{GGV} (\cref{subsec:genus-zero}).
For $N=9$, the pencil would be the pencil of the lines $s_2=\mathrm{const}$ of the plane model of
\cite{PaperII}, with $s_2$ the affine coordinate of \cref{prop:plane-model}. Is $s_2$, up to an affine
change, the variable $y$ of \cite[Theorem~8.12]{GGV}, so that this plane model with $e=1$
is the pair $(P_6,Q_6)$ of that theorem? How can a pencil of
rational curves with these properties be excluded?
\end{enumerate}

\appendix
\crefalias{section}{appendix}
\section{Formalization}\label{sec:computations}

The arithmetic layer of the proofs is formalized in Lean~4 with Mathlib, in the file
\texttt{PlaneJacobian/Orevkov/Relations.lean} of the repository \cite{LeanRepo}. The geometry enters only as
hypotheses. The structure \texttt{OrevkovData} has the numerical data as fields, together with
the following hypotheses.
\begin{itemize}
\item Most of the numerical data are positive. For $k_D$, $k_Q$, $k_2$ the hypothesis is
non-negativity, and for $k_R$, $d_\infty$, $d_D$, $d_2$ there is no hypothesis of sign.
\item The relations \eqref{eq:O11}--\eqref{eq:O14} hold, with the denominators cleared.
\item The relations \eqref{eq:O10} and \eqref{eq:O15} hold in the form they have before the
determinant $d_T$ of the branch of $\hL$ at $\tL_2$ containing $\tL_1$ is known to be $1$.
\item The implication ``$\tilde d_2\ge2$ implies $d_T=1$'' holds. It holds for an Orevkov map because
$d_T=1$ \textup{(}\cref{prop:relations}\ref{prop:relations:T}\textup{)}.
\end{itemize}
The structure \texttt{Weights} adds $\tilde d^{\,0}_1$, $d^{\,0}_A$ and the first two identities of
\eqref{eq:weights}. The relations \eqref{eq:O8} and \eqref{eq:O9} are not used. All names below are in the namespace
\texttt{PlaneJacobian.Orevkov}. In them, \texttt{x} stands for $-d_\infty$ and \texttt{qA} for
$\tilde d^{\,0\prime}_D$. The theorems use no axioms beyond the standard ones
(\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The statements of the paper
correspond to the Lean theorems as follows.

\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{p{0.31\textwidth}p{0.36\textwidth}p{0.25\textwidth}}
\toprule
Statement & Lean theorem & Further hypotheses \\
\midrule
\cref{prop:relations}\ref{prop:relations:D2} (proved in \cite{PaperI}) &
  \texttt{OrevkovData.two\_le\_td\textsubscript{2}} & -- \\
\cref{prop:relations}\ref{prop:relations:T}, \eqref{eq:O10}, \eqref{eq:O15} from their forms
  with $d_T$ & \texttt{OrevkovData.dT\_eq\_one}, \texttt{OrevkovData.rel10\textquotesingle},
  \texttt{OrevkovData.x\_eq} & -- \\
$\tilde d_1'm\iota_2=n_1$ \eqref{eq:S1-n1} &
  \texttt{OrevkovData.td\textsubscript{1}\textquotesingle\_mul} & -- \\
$-d_\infty\,m\iota_D\iota_2=k_R$ (the first equality of \eqref{eq:k0-two}) & \texttt{OrevkovData.x\_mul} & -- \\
$n=d_\Lambda(k_2+1)$ \eqref{eq:n-and-k} & \texttt{OrevkovData.n\_eq} & -- \\
$k_D\ge1$ (proof of \cref{cor:limit-min}) & \texttt{OrevkovData.one\_le\_kD} & -- \\
$d_\infty\tilde d^{\,0}_1=d_H\tilde d_D\tilde d_2^2-\tilde d_1'$ in \eqref{eq:weights} & \texttt{Weights.x\_mul\_td\textsubscript{10}} & -- \\
\cref{lem:parity}: $d_\infty$ and $\tilde d_D$ are odd & \texttt{Weights.parity} &
  $\tilde d_1'=2$, $\gcd(d_H,d_\infty)=1$ (\cref{thm:coprime}), $\tilde d_D\mid \tilde d^{\,0\prime}_D\tilde d^{\,0}_1-1$
  \eqref{eq:edge-A} \\
\cref{lem:parity}: if $-d_\infty<\tilde d_D$, then $2\tilde d^{\,0\prime}_D=\tilde d_D-d_\infty$ & \texttt{Weights.two\_mul\_qA} &
  those of \texttt{parity}, and $0<\tilde d^{\,0\prime}_D<\tilde d_D$ \\
proof of \cref{cor:family}: the data satisfy the hypotheses of \cref{cor:exclusion} &
  \texttt{OrevkovData.family} & the data, with $N=m_1n_1$ \\
\cref{cor:limit-min} from \cref{thm:limit-family}\ref{thm:limit-family:c} &
  \texttt{min\_le\_min\_of\_card\_le} & $\tilde d_1'k_R,\tilde d_1'k_D\ge1$ \\
\bottomrule
\end{tabular}
\end{center}

\begin{sloppypar}
Nine other files of the same directory formalize the statements about the trees $\partial \tX_0$
and $\partial \tX_0^{l}$, namely \texttt{Reduced.lean}, \texttt{Pencil.lean}, \texttt{PencilSetting.lean},
\texttt{Multiplicities.lean}, \texttt{Semidefinite.lean}, \texttt{Canonical.lean},
\texttt{PencilDegree.lean}, \texttt{PencilGeometry.lean} and \texttt{SeriesPencil.lean}. The file \texttt{Canonical.lean}
computes the coefficient at $\tD$ of the canonical divisor given by adjunction.
\end{sloppypar}
\noindent A tree of the shape of \cref{def:reduced} is given by the self-intersection numbers of its components
(\texttt{ReducedTree}). The matrix \texttt{ReducedTree.mat} is minus its intersection matrix, and
the dual divisor $C^*$ is the column of the adjugate of this matrix at $C$
(\texttt{dualVec}). The structure \texttt{PencilSetting} collects the facts about $\tX_0$ that the
arithmetic part of the proof of \cref{thm:pencil} uses:
\begin{itemize}
\item the numerical data, as \texttt{OrevkovData};
\item the shape of $\partial \tX_0$, its determinant $-1$, the determinant $1$ of the branch at
$\tL_2$ that contains $\tL_1$, and the determinants of the chains and of the branch at $\tD$
\textup{(}\cref{def:reduced}, \cref{lem:weights}\textup{)};
\item adjunction, $K\cdot C=-2-C^2$ for every boundary component $C$;
\item $(P)_\infty\cdot C=Z_P\cdot C$ and $(Q)_\infty\cdot C=Z_Q\cdot C$ for every boundary component $C$, with
the intersection numbers of \cref{lem:places}.
\end{itemize}
\Cref{lem:orders} is not among these hypotheses, because it follows from them. Two instances,
built from the solutions with $N=9$ and $N=12$, satisfy these hypotheses and
\eqref{eq:hyp}, with $\tilde d_1'=1$ and $\tilde d_1'=2$.
For every integer $e\ge1$, the data of \cite[Definition~\PEseries]{PaperII}, without the condition
$3\nmid e$, give an instance \texttt{seriesSetting} of \texttt{PencilSetting}. Its tree is read off
\cite[Figure~\PExprime]{PaperII} after the contractions of \cref{lem:reduced}\ref{lem:reduced:c}. In
this tree, $\tilde\gamma^0_D$ consists of three $(-2)$-curves. The chain $\tilde\gamma^0_Q$
consists of $e-1$ curves of self-intersection $-2$, followed by one of self-intersection $-5$ next to
$\tL_1$. The chain $\tilde\gamma^0_2$ has the self-intersections $-(e+1),-2,-2$ from $\tL_2$. The chains $\Lambda^0$
and $H^0$ are empty, $\tL_1^2=\tL_2^2=-1$, and $\tD^2=-d^{\,0}_A=e$ by \cref{rem:named-curves}. That this tree is the boundary of $\tX_0$
for an Orevkov map with the data $\mathfrak S(e)$ is not formalized. The instance satisfies
\eqref{eq:hyp} with $\tilde d_1'=1$ \textup{(}\texttt{seriesSetting\_hyp}\textup{)}. The theorem
\texttt{seriesSetting\_G} computes the divisor $G=U^*+\tilde d_2\tD^*$ of \cref{thm:pencil}, with
$U=w_1$, at every component. Its coefficient is $1$ at $\tL_1$ and $0$ on $\tilde\gamma^0_D$ and at $\tD$, as
in the proof of \cref{prop:plane-model}, and $G\cdot K=-2$, the genus $0$ noted after that
proof.

For item (d) of \cref{thm:pencil} and for \cref{rem:degrees}, the structure
\texttt{LineSetting} collects the facts about the surface $\tX_0^{l}$ of \cref{rem:with-line} that
the computation of the degrees uses:
\begin{itemize}
\item the boundary $\partial \tX_0^{l}$ is a tree of the shape of \cref{def:reduced}, with $\Lambda^l_{\tL_2}\cup\tl\cup\Lambda^l_{\tD}$
in place of $\Lambda^0$ and with the chains $\tilde\gamma^0_D$, $\tilde\gamma^0_2$, $H^0$ of $\partial \tX_0$, and it has
determinant $-1$;
\item the two branches of $\partial \tX_0^{l}$ at $\tl$ have determinant $1$
\textup{(}\cref{prop:O-proclaim}\ref{prop:O-proclaim:b}\textup{)};
\item the coefficient at $\tl$ of the pull-back to $\tX_0^{l}$ is an additive map on the divisors
supported on $\partial \tX_0$. For $C=w_1,\dots,w_s$, $\tL_1$, $\tD$, it sends $C^*$ to
$\ell(C^{l},\tl)$, the coefficient at $\tl$ of the dual $(C^{l})^*$ of the proper transform
$C^{l}$ of $C$ in $\tX_0^{l}$ \textup{(}by the argument of \cref{lem:line}\ref{lem:line:a}\textup{)}.
\end{itemize}
These facts come from \cref{rem:with-line}, \cref{prop:O-proclaim}\ref{prop:O-proclaim:b} and
\cref{lem:line}\ref{lem:line:a}, which are not formalized. Neither is the identification of the
degrees with the coefficients at $\tl$ of the pull-backs of $G$, $(P)_\infty$ and $(Q)_\infty$, which the proof of
\cref{thm:pencil} and \cref{rem:degrees} give. Two instances of \texttt{LineSetting} lie over the instances of \texttt{PencilSetting} with
$N=9$ and $N=12$.

For the rest of the proof of \cref{thm:pencil}, the structure \texttt{PencilGeometry} takes as
hypotheses the facts about line bundles that the proofs of
\cref{thm:pencil-one}\ref{thm:pencil-one:e} and \cref{thm:pencil-two}\ref{thm:pencil-two:d} use:
\begin{itemize}
\item the Picard group of $\tX_0$, the classes of $Z_P$ and $Z_Q$, and $(P)_\infty\sim Z_P$, $(Q)_\infty\sim Z_Q$;
\item for an effective divisor $\mathcal D$ supported on $\partial \tX_0$, the restrictions to the
scheme $\mathcal D$ and to $\mathcal D_{\mathrm{red}}$, and the degrees on the components, which are
intersection numbers;
\item the two steps of the proof of \cref{lem:normal-trivial}: on a tree of smooth rational curves,
a line bundle is determined by its degrees, and the kernel of
$\Pic(\mathcal D)\to\Pic(\mathcal D_{\mathrm{red}})$ has no torsion;
\item a divisor that does not meet the support of $\mathcal D$ restricts to $\cO_{\mathcal D}$;
\item \cref{lem:restrict-one,lem:restrict-two,lem:pencil-construction}. The conclusion of the
last one is a proposition that Lean does not interpret;
\item the chain $\tilde\gamma^0_D$ is not empty, and the polar divisors $(P)_\infty$ and $(Q)_\infty$ are effective.
\end{itemize}
Lean checks the hypotheses of \cref{lem:restrict-one} \textup{(}if $\tilde d_1'=1$\textup{)} and
\cref{lem:restrict-two} \textup{(}if $\tilde d_1'=2$\textup{)} for $G$ and $J=\tL_1$, as far as they
are stated by intersection numbers. That $Z_P$, $Z_Q$ meet $\tL_1$ in points on no other boundary
component is \cref{lem:places}\ref{lem:places:c}. It deduces $\cO_G(n_1d_R\,G)\cong\cO_G$, respectively $\cO_G(-m\iota_D\iota_2\,G)\cong\cO_G$, and then
$\cO_G(G)\cong\cO_G$ by \cref{lem:normal-trivial}. Finally, it checks the hypotheses of
\cref{lem:pencil-construction} for $G$ and $U$. The Picard groups can be replaced by the vectors
of intersection numbers with the boundary components, and the conclusion of
\cref{lem:pencil-construction} by a true proposition. This gives an instance of
\texttt{PencilGeometry} over every instance of \texttt{PencilSetting} in which $\tilde\gamma^0_D$ is not
empty and the polar divisors are effective, among them the instances with $N=9$ and $N=12$. So these hypotheses are consistent.
The instance says nothing about the pencil itself.
\Cref{tab:lean-tree} gives the correspondence. In its Lean names, \texttt{A}, \texttt{B},
\texttt{C}, \texttt{H} stand for the chains $\tilde\gamma^0_D$, $\tilde\gamma^0_Q$, $\tilde\gamma^0_2$, $H^0$.

\begin{table}[htbp]
\centering
\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{p{0.31\textwidth}p{0.36\textwidth}p{0.25\textwidth}}
\toprule
Statement & Lean theorem & Hypotheses \\
\midrule
\cref{thm:coprime}, before the relations are used & \texttt{ReducedTree.isCoprime} &
  $\det\partial \tX_0=-1$ \\
the identities of \eqref{eq:weights} for $d_\infty d^{\,0}_A$ and $\tilde d^{\,0}_1$ & \texttt{ReducedTree.weights} &
  also the branch at $\tL_2$ containing $\tL_1$ has determinant $1$ \\
\cref{thm:pencil-one}\ref{thm:pencil-one:a} &
  \texttt{ReducedTree.qA\_eq\_and\_b\textsubscript{1}\_eq\_one} & that branch,
  $C^2\le-2$ in chains, \eqref{eq:O10}, \ref{hyp:one-a}, \ref{hyp:one-b} \\
\cref{thm:pencil-one}\ref{thm:pencil-one:b}: the coefficients of $G$ at every component, and
  their signs & \texttt{ReducedTree.pencilOne\_G}, \texttt{ReducedTree.pencilOne\_G\_support} &
  those of \ref{thm:pencil-one:a}, and $\det\partial \tX_0=-1$ \\
\cref{thm:pencil-two}\ref{thm:pencil-two:a}, and $b_1=1$ and $\tilde\gamma^0_Q\ne\emptyset$ in
  \ref{thm:pencil-two:c} & \texttt{ReducedTree.pencilTwo\_G},
  \texttt{ReducedTree.pencilTwo\_G\_support} & $\det\partial \tX_0=-1$, that branch,
  $C^2\le-2$ in chains, \eqref{eq:O10}, \ref{hyp:two-a}, \ref{hyp:two-b}, $\tilde d_2\ge2$ \\
\cref{lem:parity}: \ref{hyp:two-b} follows from $-d_\infty<\tilde d_D$ & \texttt{PencilSetting.A\_eq\_of\_two}
  & \texttt{PencilSetting}, \ref{hyp:two-a} \\
\cref{lem:orders} & \texttt{PencilSetting.orders} & \texttt{PencilSetting}, $\tilde\gamma^0_D\ne\emptyset$ \\
\cref{lem:semidefinite} for $\mathsf S$ and $\mathsf S^+$ & \texttt{ReducedTree.semidefinite\_one},
  \texttt{kernel\_one}, \texttt{semidefinite\_two}, \texttt{kernel\_two} & those of
  \cref{thm:pencil-one}\ref{thm:pencil-one:b}, resp.\ \cref{thm:pencil-two}\ref{thm:pencil-two:a} \\
\cref{thm:pencil-one}\ref{thm:pencil-one:c}, except $\mult_{w_1}(Q)_\infty=k_D$, $\mult_{w_1}(P)_\infty=k_R$ &
  \texttt{PencilSetting.polar\_one} & \texttt{PencilSetting}, \ref{hyp:one-a}, \ref{hyp:one-b} \\
$\mathcal R=-m\iota_D\iota_2\,G$ in the proof of \cref{thm:pencil-two}\ref{thm:pencil-two:d} &
  \texttt{PencilSetting.polar\_two} & \texttt{PencilSetting}, \ref{hyp:two-a}, $-d_\infty<\tilde d_D$ \\
\cref{lem:multiplicities} & \texttt{ReducedTree.multiplicities\_one},
  \texttt{ReducedTree.multiplicities\_two} & those of \cref{thm:pencil-one}\ref{thm:pencil-one:b},
  resp.\ \cref{thm:pencil-two}\ref{thm:pencil-two:a} \\
items (a)--(c) of \cref{thm:pencil}: $G\cdot U=1$, $G\cdot\tD=\tilde d_2$, $G\cdot C=0$ for
  the other $C$, $G\cdot K=(\tilde d_2-1)(d_\Lambda-1)-2$, $\mult_U(P)_\infty=\tilde d_1'k_R$, $\mult_U(Q)_\infty=\tilde d_1'k_D$ &
  \texttt{PencilSetting.pencil} & \texttt{PencilSetting}, \eqref{eq:hyp} \\
$G$ and $G\cdot K$ for $\mathfrak S(e)$ \textup{(}\cref{prop:plane-model}\textup{)} &
  \texttt{seriesSetting\_G} & the tree of $\mathfrak S(e)$ \\
\cref{lem:line}\ref{lem:line:b}, on $\partial \tX_0^{l}$: the numbers $\ell(\tD,\tl)$,
  $\ell(\tL_1,\tl)$, $\ell(w_j,\tl)$ as products of determinants &
  \texttt{ReducedTree.dual\_vD\_line}, \texttt{dual\_vL\textsubscript{1}\_line},
  \texttt{dual\_vA\_line} & -- \\
item (d) of \cref{thm:pencil}: the coefficient of the pull-back of $G$ at $\tl$ is $\tilde d_2(2d_H+n)$ &
  \texttt{LineSetting.degree\_rho} & \texttt{PencilSetting},
  \texttt{LineSetting}, \eqref{eq:hyp} \\
\cref{rem:degrees}: the coefficients of the pull-backs of $(P)_\infty$ and $(Q)_\infty$ at $\tl$ are
  $md_Dd_2(n+2d_H)$ and $md_Rd_2(n+2d_H)$ & \texttt{LineSetting.degree\_P},
  \texttt{LineSetting.degree\_Q} & \texttt{PencilSetting}, \texttt{LineSetting},
  $\tilde\gamma^0_D\ne\emptyset$ \\
\cref{thm:pencil-one}\ref{thm:pencil-one:e} and \cref{thm:pencil-two}\ref{thm:pencil-two:d}:
  $G$ is of fiber type, $\cO_G(G)\cong\cO_G$, and \cref{lem:pencil-construction} applies to $G$
  and $U$ & \texttt{PencilGeometry.pencil} & \texttt{PencilSetting},
  \texttt{PencilGeometry} \textup{(}the four lemmas as hypotheses\textup{)}, \eqref{eq:hyp} \\
$K$ given by adjunction: $K(\tD)=-d_\infty-d_H-1+d_H(d_T-1)(\tilde d_2-1)$, with $d_T$ the determinant of the
  branch at $\tL_2$ containing $\tL_1$; $K(\tD)=n-1$ under \eqref{eq:O15} &
  \texttt{ReducedTree.K\_vD}; \texttt{PencilSetting.K\_vD} & $\det\partial \tX_0=-1$;
  \texttt{PencilSetting} \\
\bottomrule
\end{tabular}
\caption{Statements about the trees $\partial \tX_0$ and $\partial \tX_0^{l}$, and the Lean theorems that prove them.}\label{tab:lean-tree}
\end{table}

\Cref{lem:arm-positive} is not formalized as such. The positivity that it gives is part of the
theorems \texttt{ReducedTree.pencilOne\_G\_support} and
\texttt{ReducedTree.pencilTwo\_G\_support}. The proofs of
\cref{lem:normal-trivial,lem:restrict-one,lem:restrict-two,lem:pencil-construction} are not
formalized. \texttt{PencilGeometry} takes these lemmas as hypotheses. The determinant rules for chains and trees (\cref{lem:det}), the
relations satisfied by the dual coefficients (\cref{lem:dual}) and \cref{prop:O-proclaim} are
formalized, for weighted trees, in other files of the same directory. They belong to
\cite{PaperI}, which gives the correspondence for them.


\clearpage

\begin{thebibliography}{99}
\bibitem{Abhyankar1977}
S.~S. Abhyankar, \emph{Lectures on expansion techniques in algebraic geometry}, Tata Institute
of Fundamental Research Lectures on Mathematics and Physics, vol.~57, Tata Institute of
Fundamental Research, Bombay, 1977.
\bibitem{AbhyankarMoh1973}
S.~S. Abhyankar and T.~T. Moh, \emph{Newton--Puiseux expansion and generalized Tschirnhausen
transformation. I, II}, J. Reine Angew. Math. \textbf{260} (1973), 47--83; \textbf{261} (1973),
29--54.
\bibitem{AlpogeX}
L.~Alp\"oge, \emph{Hello there the Jacobian conjecture is false}, post on X, July 2026,
\url{https://x.com/__alpoge__/status/2079028340955197566}.
\bibitem{BHPV}
W.~Barth, K.~Hulek, C.~Peters, and A.~Van de Ven, \emph{Compact complex surfaces}, 2nd ed.,
Ergebnisse der Mathematik und ihrer Grenzgebiete (3), vol.~4, Springer-Verlag, Berlin, 2004.
\bibitem{BCW1982}
H.~Bass, E.~H. Connell, and D.~Wright, \emph{The Jacobian conjecture: reduction of degree and
formal expansion of the inverse}, Bull. Amer. Math. Soc. (N.S.) \textbf{7} (1982), 287--330.
\bibitem{Borisov2019}
A.~Borisov, \emph{Frameworks for two-dimensional Keller maps}, Electron. J. Combin. \textbf{27}
(2020), no.~3, Paper No.~3.54.
\bibitem{EisenbudNeumann1985}
D.~Eisenbud and W.~Neumann, \emph{Three-dimensional link theory and invariants of plane curve
singularities}, Annals of Mathematics Studies, vol.~110, Princeton University Press, Princeton,
NJ, 1985.
\bibitem{vandenEssen2000}
A.~van den Essen, \emph{Polynomial automorphisms and the Jacobian conjecture}, Progress in
Mathematics, vol.~190, Birkh\"auser, Basel, 2000.
\bibitem{Fulton1993}
W.~Fulton, \emph{Introduction to toric varieties}, Annals of Mathematics Studies, vol.~131,
Princeton University Press, Princeton, NJ, 1993.
\bibitem{Grauert1960}
H.~Grauert, \emph{Ein Theorem der analytischen Garbentheorie und die Modulr\"aume komplexer
Strukturen}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{5} (1960), 5--64.
\bibitem{GGV}
J.~A. Guccione, J.~J. Guccione, and C.~Valqui, \emph{On the shape of possible counterexamples to
the Jacobian conjecture}, J. Algebra \textbf{471} (2017), 13--74; arXiv:1401.1784v3, whose numbering we cite.
\bibitem{Hartshorne1977}
R.~Hartshorne, \emph{Algebraic geometry}, Graduate Texts in Mathematics, vol.~52,
Springer-Verlag, New York, 1977.
\bibitem{Heitmann1990}
R.~C. Heitmann, \emph{On the Jacobian conjecture}, J. Pure Appl. Algebra \textbf{64} (1990),
35--72.
\bibitem{Keller1939}
O.-H. Keller, \emph{Ganze Cremona-Transformationen}, Monatsh. Math. Phys. \textbf{47} (1939),
299--306.
\bibitem{Liu}
Q.~Liu, \emph{Algebraic geometry and arithmetic curves}, Oxford Graduate Texts in Mathematics,
vol.~6, Oxford University Press, Oxford, 2002.
\bibitem{Moh1983}
T.-T. Moh, \emph{On the Jacobian conjecture and the configurations of roots}, J. Reine Angew.
Math. \textbf{340} (1983), 140--212.
\bibitem{Orevkov2001}
S.~Yu. Orevkov, \emph{Counterexamples to the ``Jacobian conjecture at infinity''},
Proc. Steklov Inst. Math. \textbf{235} (2001), 173--201.
\bibitem{PaperI}
R.~Adachi,
\emph{Orevkov maps: the boundary of a possible counterexample to the plane Jacobian conjecture},
preprint (2026), hexagon:2612.00809v2, \url{https://hexagonmath.org/2612.00809v2}.
\bibitem{PaperII}
R.~Adachi, \emph{An elliptic obstruction for Orevkov maps with the data $\mathfrak S(e)$,
$e\equiv1\pmod3$}, preprint (2026), hexagon:2612.01005v1, \url{https://hexagonmath.org/2612.01005v1}.
\bibitem{LeanRepo}
R.~Adachi, \emph{Lean formalization for ``Orevkov maps''}, version cda4eb4 (2026). Source code,
\url{https://github.com/callitanything/orevkov-maps-lean/tree/cda4eb48508361b903d689668916d2ded13e2eaf}.
\bibitem{Sathaye1983}
A.~Sathaye, \emph{Generalized Newton--Puiseux expansion and Abhyankar--Moh semigroup theorem},
Invent. Math. \textbf{74} (1983), 149--157.
\end{thebibliography}
\end{document}